\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[hmargin=3.75cm, vmargin=3.7cm]{geometry}

\usepackage[T1]{fontenc}
\usepackage{mathtools}
\usepackage{amssymb,amsthm}
\usepackage{enumitem}
\usepackage[backend=biber, style=alphabetic, maxbibnames=99]{biblatex}
\AtEveryBibitem{%
  \clearfield{issn}%
  \iffieldundef{doi}{}{\clearfield{url}\clearfield{urldate}}%
}
\makeatletter
\let\aliascnt@PackageWarning\PackageWarning
\def\PackageWarning#1#2{}
\usepackage{aliascnt}
\let\PackageWarning\aliascnt@PackageWarning
\makeatother
\usepackage[%
pdfusetitle,
colorlinks=true,
citecolor=blue,
linkcolor=blue,
urlcolor=blue]{hyperref}
\usepackage{cleveref}
\usepackage{microtype}
\usepackage{tikz}
\usepackage{interval}
\intervalconfig{soft open fences}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}

\newenvironment{stepproof}[1][\proofname]{%
  \begin{proof}[#1]%
  }{
\end{proof}}

\crefname{equation}{}{}
\crefname{figure}{figure}{figures}
\AtBeginDocument{}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\calB}{\mathcal{B}}
\newcommand{\calD}{\mathcal{D}}
\newcommand{\calH}{\mathcal{H}}
\newcommand{\calL}{\mathcal{L}}
\newcommand{\calR}{\mathcal{R}}

\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\trace}{tr}
\DeclareMathOperator{\dist}{dist}

\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}
\DeclarePairedDelimiter{\pointnorm}{\lvert}{\rvert}
\DeclarePairedDelimiterX{\inner}[2]{\langle}{\rangle}{#1,#2}

\newcommand{\wt}[1]{\widetilde{#1}}

\DeclarePairedDelimiterXPP{\Cc}[1]{C_c^\infty}{(}{)}{}{#1}

\newcommand{\calA}{\mathcal{A}}
\newcommand{\calE}{\mathcal{E}}
\newcommand{\calG}{\mathcal{G}}
\newcommand{\calM}{\mathcal{M}}
\newcommand{\calP}{\mathcal{P}}
\newcommand{\calS}{\mathcal{S}}
\newcommand{\calT}{\mathcal{T}}
\newcommand{\calU}{\mathcal{U}}

\DeclareMathOperator{\Met}{Met}
\DeclareMathOperator{\Diff}{Diff}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Tr}{Tr}

\newcommand{\calO}{\mathcal{O}}
\newcommand{\calQ}{\mathcal{Q}}
\newcommand{\calV}{\mathcal{V}}
\newcommand{\calZ}{\mathcal{Z}}
\DeclareMathOperator{\Op}{Op}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\Riem}{Riem}

\selectfont
\title[One can hear the shape of a generic closed manifold]{One can hear the shape\\ of a generic closed manifold}

\author{Lauri Oksanen}
\address{Department of Mathematics and Statistics, University of Helsinki, Finland}
\email{lauri.oksanen@helsinki.fi}

\author{Mikko Salo}
\address{Department of Mathematics and Statistics, University of Jyväskylä, Finland}
\email{mikko.j.salo@jyu.fi}

\author{Lauri Ylinen}
\address{Department of Mathematics and Statistics, University of Jyväskylä, Finland}
\email{lauri.a.ylinen@jyu.fi}

\date{23 December 2026}
\subjclass[2020]{58J50, 35R30, 53C20}
\keywords{Inverse spectral problem, Laplace--Beltrami operator, generic spectral determination, closed Riemannian manifolds}

\hypersetup{
  pdftitle={One can hear the shape of a generic closed manifold},
  pdfauthor={Lauri Oksanen, Mikko Salo, Lauri Ylinen},
  pdfkeywords={Inverse spectral problem, Laplace-Beltrami operator, generic spectral determination, closed Riemannian manifolds},
  bookmarksdepth=2,
}

\begin{document}

\begin{abstract}
  \noindent
  We prove that on any closed connected manifold of dimension at least three, the spectrum of the Laplace--Beltrami operator determines a generic smooth Riemannian metric up to isometry among all closed connected Riemannian manifolds. More precisely, the set of spectrally determined metrics is a dense $G_\delta$ set in the $C^\infty$ topology, even when both the conformal class and the volume are prescribed. The proof combines a Baire category argument with semiclassical analysis of higher-order variations of spectral traces under conformal perturbations. The resulting trace formulas allow us to compare the curvature of isospectral manifolds at corresponding points and recover the Riemannian geometry. The case of surfaces is treated in a companion article.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:introduction}

Kac~\cite{Kac66} asked whether one can hear the shape of a drum. The analogous question for a closed Riemannian manifold is whether the spectrum of the Laplace--Beltrami operator determines the manifold up to isometry. In general it does not, as Milnor~\cite{Mil64} showed with a pair of flat tori of dimension sixteen.

In this article we prove that on every closed connected manifold of dimension at least three, a generic metric is determined up to isometry by its spectrum. More precisely, the metrics with this property form a dense $G_\delta$ set in the $C^\infty$ topology, even when both the conformal class and the volume are prescribed. The case of surfaces is treated in the companion article~\cite{OSY-2026}.

\subsection{Main result}\label{sec:generic-determination}

Throughout, all manifolds and metrics are smooth, and \emph{closed} means compact without boundary. We allow nonorientable manifolds. For a closed Riemannian manifold $(X,g)$, let $\spec(\Delta_g)$ denote the spectrum of the nonnegative Laplace--Beltrami operator on functions, with eigenvalues counted with multiplicity. Two Riemannian manifolds with the same spectrum are called \emph{isospectral}, and each of them is called an \emph{isospectral partner} of the other.

Fix a closed connected manifold $X$ of dimension $n\geq3$. We say that a metric $g$ on $X$ is \emph{spectrally determined}, or simply \emph{determined}, if for every closed connected Riemannian manifold $(Y,b)$,
\begin{equation*}
  \spec(\Delta_g)=\spec(\Delta_b)
  \quad\Longrightarrow\quad (X,g)\text{ and }(Y,b)\text{ are isometric}.
\end{equation*}
Neither the dimension nor the diffeomorphism type of $Y$ is prescribed. By the leading term of the heat trace expansion in \cref{sec:comparison-classes}, any $(Y,b)$ isospectral to $(X,g)$ has dimension $n$ and the same volume as $(X,g)$.

We equip the space $\calM=\Met(X)$ of Riemannian metrics on $X$ with the $C^\infty$ topology. For $g_0\in\calM$ and $V>0$, write
\begin{equation*}
  [g_0]=\{e^{2u}g_0:u\in C^\infty(X,\R)\},
  \qquad
  \calM_V=\{g\in\calM:\vol_g(X)=V\}.
\end{equation*}
We give subsets of $\calM$ the relative topology. The group $\Diff(X)$ of diffeomorphisms acts on $\calM$ by pullback. We use the quotient topology on the spaces of isometry classes.

\begin{theorem}\label{prop:main}
  Let $X$ be a closed connected smooth manifold of dimension $n\geq3$, let $g_0\in\calM$, and let $V>0$. Denote by $\calD_X$ the set of spectrally determined metrics on $X$. Then $\calD_X\cap Z$ is a dense $G_\delta$ set in $Z$ for each of the following choices of $Z$.
  \begin{enumerate}
    \item\label{item:main-all} The space $\calM$ of all smooth Riemannian metrics on $X$.
    \item\label{item:main-conformal} The conformal class $[g_0]$.
    \item\label{item:main-volume} The space $\calM_V$ of metrics of volume $V$.
    \item\label{item:main-conformal-volume} The space $[g_0]\cap\calM_V$ of metrics of volume $V$ conformal to $g_0$.
  \end{enumerate}

  Moreover, the isometry classes of determined metrics form a dense $G_\delta$ set in each of the following quotient spaces.
  \begin{enumerate}[resume]
    \item\label{item:main-quotient} $\calM/\Diff(X)$.
    \item\label{item:main-quotient-volume} $\calM_V/\Diff(X)$.
  \end{enumerate}
\end{theorem}

\subsection{Earlier work}\label{sec:earlier-work}

A more thorough overview of the literature is given in the companion article~\cite[Section~1.2]{OSY-2026}. Here we mention only the results closest to ours.

In dimension three and higher, determination by the spectrum is known for several special metrics. Round spheres are determined in dimensions up to six~\cite{Tan73}. Round, flat, and hyperbolic metrics are determined among nearby metrics~\cite{Tan80, Kuw80, Sha09}. On the other hand, nonisometric isospectral metrics exist even within a single conformal class. Brooks and Gordon~\cite{BG90} constructed continuous families of such metrics, and Gordon and Schueth~\cite[Example~4.10 and Section~5.3]{GS-2003} gave examples on $S^7$. The construction in~\cite[Theorem~4.18]{Y26} yields such metrics on $S^1\times S^{n-1}$ in every dimension $n\geq2$.

On a closed surface, the metrics with a given spectrum form a compact set up to isometry~\cite{OPS88}. Li, Wu, and Zhou~\cite[Theorem~1.2]{LWZ26} recently proved the analogous result in dimension three.

In 1992, Zelditch~\cite[(Q2), p.~689]{Zel92} asked whether a generic metric is spectrally determined. Panine and Kempf~\cite[Section~5]{PK-2017} discuss the expectation that metrics admitting a nonisometric isospectral partner form a meager set. As they point out, even if the set of metrics with any given spectrum is nowhere dense, one still has to take a union over uncountably many spectra.

\subsection{Provenance statement}

This article was motivated by questions that arose in the work of the third author on the inverse problem for wave equations with disjoint data \cite{Y26}. In that work, the counterexamples for disjoint data uniqueness were examples of nonisometric isospectral manifolds. The search of further counterexamples in different topologies eventually led also to spectral determination results. In discussions with GPT 6.2 and 6.3 Astra, the third author obtained a sequence of partial results eventually leading to the results in this article. The companion article \cite{OSY-2026} gives similar results for closed surfaces.

The first and second authors joined the project to verify and understand parts of the proofs in this article and its companion. They also contributed to the Lean formalization~\cite{OSY26Lean} of items~1 and~2 of Theorem~1.1 in the companion article~\cite{OSY-2026}. In the formalization, the isospectral competitors are restricted to closed connected surfaces. Claude Opus 5.5 and 5.6 were used for the comparator challenge to produce the Lean code that was used for this verification. The Lean comparator challenge file has been human curated.

\subsection{Acknowledgements}

L.O. was supported by the European Research Council of the European Union, grant 101086697 (LoCal), and the Research Council of Finland, grant 347715. M.S.\ was partially supported by the European Research Council (ERC AdG 101266232, NETCaP). All authors are also supported by the Research Council of Finland, grants 359182, 359208 (Flagship of Advanced Mathematics for Sensing Imaging and Modelling). Views and opinions expressed are those of the authors only and do not necessarily reflect those of the European Union or the other funding organizations. Neither the European Union nor the granting authority can be held responsible for them.

\subsection{Organization of the paper}\label{sec:organization}

\Cref{sec:overview} gives an overview of the proof. In \cref{sec:reduction} we deduce \cref{prop:main} from pointwise matching (\cref{prop:pointwise-matching}) and a geometric isometry criterion (\cref{prop:isometry-criterion}). In \crefrange{sec:concentration}{sec:curvature} we prove pointwise matching, using the simultaneous spectral comparison stated in \cref{sec:comparison} (\cref{prop:comparison}). The isometry criterion is proved in \cref{sec:global-isometry}. The analysis in \crefrange{sec:traces}{sec:waves} supplies the heat bounds used in the reduction and proves the spectral comparison.

\section{Overview of the proof}\label{sec:overview}

The proof shares several ideas with the one for surfaces, and a more thorough overview of these is given in the companion article~\cite[Section~2]{OSY-2026}. Here we recall them briefly and concentrate on what changes in dimensions $n\geq3$. The proof itself does not rely on the companion article.

The main step is to prove density in each conformal class. Density in the full space then follows by approximating each metric within its own conformal class. Since constant rescaling preserves spectral determination, we can also prescribe the volume.

\subsection*{Comparison with surfaces.}
In both proofs, we use a single conformal perturbation in each trial to mark geometric data on the given manifold. We apply several tests to the same perturbed spectrum to locate the corresponding data on an unknown isospectral partner. There are two main differences.

First, each metric close to a fixed metric on a surface can be pulled back by a diffeomorphism to a conformal multiple of a metric in a fixed compact family. The construction in~\cite[Section~12]{OSY-2026} uses the trace-free Lie derivative. At each nonzero covector its principal symbol is an isomorphism from tangent vectors to trace-free symmetric two-tensors. For $n\geq3$ the target has dimension $n(n+1)/2-1>n$, so we impose a divergence condition instead and estimate the unknown change of metric as a symmetric two-tensor. A family of quadratic measurements then allows us to extract a scalar function from this tensor.

Second, on a surface we mark points and compare the perimeters of the geodesic triangles with vertices at these points. In higher dimensions we mark several tangent lines at a single point and compare the curvature in their directions. One of the two measurements used for this has a coefficient with the factor $n-2$ and gives no information on a surface.

\subsection*{One limiting partner.}
In \cref{sec:exceptional-sets} we write the set of undetermined metrics as a countable union of closed sets invariant under pullback by diffeomorphisms. This gives the $G_\delta$ assertions, and the invariance ensures that they also hold in the quotient spaces. Suppose that density fails in some conformal class. Every metric in a nonempty relatively open subset of this class then has a nonisometric isospectral partner. We use the Baire category theorem twice. First, after shrinking the open set, we can fix the comparison manifold $Y$, a class of metrics on $Y$, and a positive lower bound on the Gromov--Hausdorff distance between the two manifolds in each pair.

The second application gives a metric $g$ in this open set and a partner $b$ with the following property. For every neighborhood of $b$, all sufficiently small conformal changes of $g$ have partners in that neighborhood satisfying the same bounds. We can also require $g$ to belong to a prescribed residual subset of its conformal class.

We can therefore choose a different sequence of perturbations for each $x\in X$ while keeping the same limiting metric $b$ on $Y$. The individual partners may depend irregularly on the perturbations. We must locate the geometric data marked at $x$ without any given correspondence between the points of $X$ and $Y$.

\subsection*{Marking one point.}
As on surfaces, we mark a point by maximizing a cubic functional under a constraint on $L^2$ norms. The functional comes from the cubic term in the expansion of a spectral trace. Here it is applied to a pair of functions with frequencies in prescribed intervals, where frequencies are measured by $h\sqrt{\Delta_g}$ for a small parameter $h>0$. As $h\to0$, its supremum tends to a positive limit $L$ given by a variational problem on $\R^n$. Suppose that a sequence of normalized pairs splits into two parts far apart on the scale $h$, with limiting norms $a_1,a_2>0$ satisfying $a_1^2+a_2^2=1$. The two parts contribute at most $a_1^3 L$ and $a_2^3 L$, respectively, up to $o(1)$. Since
\begin{equation*}
  a_1^3+a_2^3<(a_1^2+a_2^2)^{3/2}=1,
\end{equation*}
such a sequence cannot be maximizing.

We place a rescaled maximizing pair at $x$. The key is to find a pair on $Y$ with the same norms up to $o(1)$ and with cubic value at least that of the original pair up to $o(1)$. The resulting pairs are nearly maximizing on $Y$. After passing to a subsequence, both functions concentrate at a common point.

\subsection*{Separating the measurements.}
To obtain these bounds from the eigenvalues, we use trial metrics
\begin{equation*}
  g_h=(1+h^M V_h)g,\qquad M\longrightarrow\infty,\qquad h\longrightarrow0.
\end{equation*}
We form $V_h$ as a weighted sum of trial functions with frequencies in disjoint intervals. For each trial metric $g_h$ we choose one isospectral partner $\gamma_h$ close to $b$. On $Y$ we smooth $\gamma_h$ and expand spectral traces about the resulting background metric. On $X$ we expand the same traces about $g$. We compare the expansions using equality of the traces at $g_h$ and $\gamma_h$. This requires no regularity in the choice of the partner.

The quadratic terms measure the components of the unknown change of metric transverse to a given momentum. From them we extract a scalar function on $Y$. We localize this function to slightly enlarged frequency intervals and divide out the corresponding weights. The resulting functions, which include the pair that we need, have the same $L^2$ norms as the original trial functions up to $o(1)$. To isolate a cubic interaction, we need a spectral test that suppresses the quadratic term on all the prescribed frequency intervals. As on surfaces, the choice of such a test is suggested by the following observation. In the cotangent space, two opposite changes of momentum of length one trace a segment whose smallest enclosing disk has radius $1/2$. Three unit changes adding up to zero trace an equilateral triangle whose smallest enclosing disk has radius $1/\sqrt{3}$ (see \cref{fig:momentum-disks}). By \cref{prop:variance}, the test is evaluated at weighted variances of the successive momenta, and the largest of these is the squared radius of the smallest enclosing disk. A test that vanishes on configurations fitting in a disk of radius $0.54$ can therefore detect the triangle while excluding the segment.

\begin{figure}[tbp]
  \centering
  \begingroup
\begin{tikzpicture}[
    x=3.1cm,
    y=3.1cm,
    line cap=round,
    line join=round,
    every node/.style={font=\small}
  ]
  \tikzset{
    momentum change/.style={draw=black, line width=0.8pt},
    disk/.style={draw=blue!70!black, fill=blue!6, line width=0.5pt},
    disk radius/.style={draw=blue!70!black, line width=0.8pt, -latex}
  }

  \begin{scope}[shift={(-2.97cm,0)}]
    \draw[disk] (0,0) circle[radius=0.5];
    \draw[momentum change] (-0.5,0) -- (0.5,0);
    \draw[disk radius] (0,0) -- (0,0.5);
    \fill[blue!70!black] (0,0) circle[radius=1.3pt];
    \fill (-0.5,0) circle[radius=1.6pt];
    \fill (0.5,0) circle[radius=1.6pt];
    \node[blue!70!black, anchor=west] at (0.02,0.25) {$R=\frac{1}{2}$};
    \node[anchor=north] at (0,-0.04) {$1$};
    \node[anchor=base] at (0,-0.76) {Two momentum changes};
  \end{scope}

  \begin{scope}[shift={(2.97cm,0)}]
    \draw[disk] (0,0) circle[radius=0.57735];
    \draw[momentum change] (0:0.57735) -- (120:0.57735) -- (240:0.57735) -- cycle;
    \draw[disk radius, shorten >=1.6pt] (0,0) -- (0:0.57735);
    \fill[blue!70!black] (0,0) circle[radius=1.3pt];
    \foreach \angle in {0,120,240} \fill (\angle:0.57735) circle[radius=1.6pt];
    \node[blue!70!black, anchor=south] at (-0.02,0.02) {$R=\frac{1}{\sqrt{3}}$};
    \node[anchor=east] at (-0.30,0) {$1$};
    \node[anchor=base] at (0,-0.76) {Three momentum changes};
  \end{scope}
\end{tikzpicture}
\endgroup
  \caption{A unit segment and a unit equilateral triangle with their smallest enclosing disks.}
  \label{fig:momentum-disks}
\end{figure}

On $Y$ the unknown change of metric may also have frequencies above all the prescribed intervals, where the quadratic response can dominate the cubic term. We choose the test so that the leading quadratic form is nonnegative and estimate the negative part of the full quadratic form. This gives the lower bound for the cubic functional needed in the concentration argument.

\subsection*{Propagation along a segment.}
To compare curvature we also use oscillatory tests, which give wave traces at short times. A sufficiently short closed path consisting of two geodesic arcs must traverse a single geodesic segment back and forth. The quadratic term of the wave trace therefore pairs a marked function with its propagation along geodesics, weighted by the inverse square root of the volume density of the exponential map. The expansion of this weight at short times contains the Ricci curvature in the direction of propagation. On surfaces we use the cubic term instead, where the wave travels around a triangle.

\subsection*{Marking lines and matching curvature.}
To mark a line, we use a cubic interaction with two frequencies close to one and a third close to zero. We choose the intervals so that the momenta form a thin acute triangle. As in \cref{fig:momentum-disks}, its circumradius exceeds half the longest side, but the gap tends to zero with the shortest side. In \cref{sec:arranging-intervals} we show how to choose the intervals narrow enough to exploit this gap.

Since the three momenta sum to zero, the two high momenta are nearly opposite. Maximization forces them to concentrate near a single line. By using several maximizing pairs, we mark finitely many lines at $x$. Mixed cubic interactions allow us to recover the angles between nearby lines at a common point of $Y$. Passing to a dense set of lines, we obtain from these angles a single linear isometry between the tangent spaces that carries each marked line to the corresponding line. Since the lines are unoriented, this isometry is unique up to an overall sign.

Let $S$ denote scalar curvature. For corresponding unit directions $v$ at $x$ and $\bar{v}$ at $y$, a local quadratic measurement and the propagation measurement give, respectively,
\begin{align*}
  S_b(y)-\Ric_b(\bar{v},\bar{v})&\le S_g(x)-\Ric_g(v,v),\\
  \Ric_b(\bar{v},\bar{v})&\ge \Ric_g(v,v).
\end{align*}
The spherical mean of the Ricci curvature is $S/n$. Averaging the two inequalities therefore gives $S_b(y)\le S_g(x)$ and $S_b(y)\ge S_g(x)$. Equality of the scalar curvatures then forces equality of the Ricci tensors. The next terms in the expansion of the weight and the local measurement at nearby points of the geodesic give two more inequalities. A second averaging argument then gives the two identities for curvature derivatives in \cref{eq:matching}.

We have no a priori control over how the matching point in $Y$ or the linear isometry of tangent spaces depends on $x$. Only at this stage do we need generic conditions on the derivatives of $g$. The second application of the Baire category theorem allows us to impose them without any genericity assumption on $b$. These conditions give local isometries on a dense open subset of $X$. Curvature invariants then show that the local inverses agree on overlaps, and equality of the volumes allows us to obtain a global isometry. This contradicts the positive lower bound on the Gromov--Hausdorff distance between $(X,g)$ and $(Y,b)$, which proves density in each conformal class.

\subsection*{Order of limits.}
The order of the limits in the proof of \cref{prop:pointwise-matching} is important. We first fix finitely many directions and short positive propagation times. At each fixed angular scale $\alpha>0$, we choose the frequency intervals and let $h$ tend to zero along the sequence of trials. We then let $\alpha$ tend to zero. By increasing the finite sets and using compactness, we obtain a single identification of tangent spaces for a dense set of directions and a sequence of times. Only then do we let the propagation times tend to zero.

\section{Reduction to pointwise matching}\label{sec:reduction}

We reduce \cref{prop:main} to two propositions. The first gives pointwise identities for curvature tensors on two isospectral manifolds under a hypothesis on the spectra of nearby metrics. The second shows that for a generic metric in each conformal class these identities imply an isometry, provided the two volumes agree.

Suppose density fails in a fixed conformal class. Every metric in some nonempty relatively open subset of this class then has a nonisometric isospectral partner. We cover the possible partners, up to isometry, by countably many classes in which the heat invariants give compactness. In \cref{sec:exceptional-sets,sec:limiting-partner}, this cover and the Baire category theorem allow us to select a single pair to which both propositions apply.

\subsection{Comparison classes and heat bounds}\label{sec:comparison-classes}

For a metric $g$ on $X$, we define the \emph{heat invariants} $I_j(g)$ by the small-time expansion
\begin{equation*}
  (4\pi t)^{n/2}\Tr e^{-t\Delta_g}
  \sim \sum_{j\ge0} t^j I_j(g),\qquad
  I_0(g)=\vol_g(X).
\end{equation*}
For a closed manifold of dimension $m$, the corresponding exponent on the left is $m/2$. In dimension zero the heat trace is constant. Thus the spectrum determines the dimension and the volume. See Gilkey~\cite[Section~3, in particular Theorem~3.2(1)]{MR2389636}. In \cref{sec:proof-variance}, we also derive the expansion and show that each coefficient depends continuously on finitely many derivatives of the metric.

Let $Y$ be a closed connected $n$-manifold. Fix a background metric $b_0$ on $Y$ and a positive integer $j$. Denote by $\delta_0$ the negative divergence with respect to $b_0$ acting on symmetric covariant two-tensors. The \emph{comparison class} $\calG=\calG(b_0,j)$ consists of all metrics $\gamma$ on $Y$ satisfying
\begin{equation}\label{eq:comparison-class}
  \delta_0\gamma=0,\qquad j^{-1}b_0\le \gamma\le j b_0,\qquad
  \norm{\gamma}_{C^2(b_0)}\le j.
\end{equation}

\pagebreak[3]
\begin{lemma}\label{prop:countable-cover}
  There is a countable family of pairs $(Y_\nu,\calG_\nu)$, where $Y_\nu$ is a closed connected $n$-manifold and $\calG_\nu$ a comparison class on $Y_\nu$ as in \cref{eq:comparison-class}, such that every closed connected Riemannian $n$-manifold is isometric to some $(Y_\nu,\gamma)$ with $\gamma\in\calG_\nu$.
\end{lemma}

\begin{proof}
  We first show that there are at most countably many diffeomorphism types of closed connected $n$-manifolds. Then, on each fixed manifold, we use the implicit function theorem to impose the divergence condition in \cref{eq:comparison-class} locally in the space of metrics.

  \emph{The underlying manifolds.} Every closed smooth manifold embeds in some Euclidean space. To see this, take finitely many charts with coordinate maps $\varphi_i$ and smooth nonnegative cutoffs $\chi_i$ supported in the charts such that the sets $\{\chi_i>0\}$ cover the manifold. The map with components $(\chi_i,\chi_i\varphi_i)$, extended by zero outside each chart, is an injective immersion since the coordinates $\varphi_i$ can be recovered wherever $\chi_i>0$. Compactness makes it an embedding.

  For fixed ambient dimension $N$, associate to each embedded manifold $Y$ its induced volume and the compact set of pairs $(y,T_yY)$ in $\R^N\times\Gr_n(\R^N)$, where $\Gr_n(\R^N)$ is the space of unoriented $n$-planes. With the usual metric on volumes and the Hausdorff metric on compact sets, these data form a second countable space, since finite subsets of a countable dense set approximate compact sets in Hausdorff distance.

  If the data of $Y'$ are sufficiently close to those of $Y$, then $Y'$ lies in a tubular neighborhood of $Y$. By closeness of the tangent planes, the nearest point projection $\pi\colon Y'\to Y$ is a local diffeomorphism with volume Jacobian uniformly close to one. Since $Y'$ is compact and $Y$ is connected, $\pi$ is a finite covering. The integral of its Jacobian over $Y'$ is the number of sheets times the volume of $Y$. Since the two volumes are close, there is only one sheet. Thus each diffeomorphism type gives an open subset of the space of realized data. There are at most countably many such pairwise disjoint nonempty open sets and only countably many choices of $N$.

  \emph{Metrics on a fixed manifold.} Fix one such $Y$. The space $\Met(Y)$ with the smooth topology is metrizable and second countable. Indeed, recording the coefficients of a metric and all their derivatives on finitely many compact coordinate neighborhoods covering $Y$ embeds $\Met(Y)$ in a countable product of separable metric spaces.

  For each $b_0\in\Met(Y)$, we will find a neighborhood of $b_0$ whose metrics can all be pulled back to a single class~\labelcref{eq:comparison-class}. Fix an integer $s>n/2+3$. For a vector field $Z$ small in $H^{s+1}$, the map $F_Z\colon Y\to Y$ given by $F_Z(y)=\exp_y^{b_0} Z(y)$ is a $C^1$ diffeomorphism by $C^1$ closeness to the identity. For a metric $\gamma$ close to $b_0$ in $H^{s+1}$, we seek $Z$ solving
  \begin{equation*}
    \delta_0(F_Z^*\gamma)=0
  \end{equation*}
  in $H^{s-1}$. We identify one-forms and vector fields using $b_0$. The formal adjoint of $\delta_0$ is given by $\delta_0^*Z=\calL_Z b_0/2$, so the left-hand side is orthogonal to the Killing fields in $L^2(b_0)$. We impose the same orthogonality condition on $Z$.

  To apply the implicit function theorem, we check that the map $(Z,\gamma)\mapsto\delta_0(F_Z^*\gamma)$ is $C^1$ with values in $H^{s-1}$. In local coordinates, composition with $F_Z$ is bounded on $H^l$ for $0\le l\le s$, locally uniformly in $Z$. This follows by a change of variables for $l=0$ and then by the chain rule, since multiplication by $dF_Z\in H^s$ is bounded on $H^{l-1}$ for $1\le l\le s$. Approximation by smooth functions gives continuity in $Z$ for each fixed function in $H^l$.

  For a coefficient $v\in H^{s+1}$ of $\gamma$, the derivative of $v\circ F$ with respect to $F$ in the direction $H$ is $(dv\circ F)H$. Indeed, $dv\circ F$ depends continuously on $(v,F)$ in $H^s$. Integrating along line segments between nearby maps in coordinates gives differentiability into $H^s$ and continuity of the composition operator from $H^{s+1}$ to $H^s$ in operator norm. The remaining factors in the pullback are first derivatives of $F_Z$, so the pullback is $C^1$ into $H^s$. Applying $\delta_0$ gives the asserted regularity.

  The derivative with respect to $Z$ at $(0,b_0)$ is $2\delta_0\delta_0^*$, since the derivative of the pullback is the Lie derivative. The principal symbol at $\xi\ne0$ sends $Z$ to $\pointnorm{\xi}^2 Z+\xi(Z)\xi^\sharp$. The kernel of the operator consists precisely of the Killing fields by the adjoint identity. Ellipticity and self-adjointness therefore give an isomorphism between the indicated orthogonal complements in $H^{s+1}$ and $H^{s-1}$.

  The implicit function theorem now gives $F_Z$. For smooth $\gamma$, the equation for $F_Z$ is a quasilinear second-order system with coefficients smooth in the position, the map, and its first derivatives. Its linearization stays strongly elliptic near $(0,b_0)$. Sobolev embedding gives $F_Z\in C^{2,\alpha}$ for some $\alpha>0$, and elliptic regularity then gives smoothness. Since $F_Z^*\gamma$ is close to $b_0$ in $C^2$, a single $j$ suffices in \cref{eq:comparison-class} on a sufficiently small neighborhood. We take a countable subcover in the smooth topology and then the union over diffeomorphism types.
\end{proof}

\begin{lemma}\label{prop:heat-bounds}
  Let $Y$ be a closed connected $n$-manifold and fix a comparison class~\labelcref{eq:comparison-class} on $Y$. For each integer $m\geq3$, there are constants $c_m,C_m>0$ such that every $\gamma$ in this class satisfies
  \begin{equation}\label{eq:heat-bounds}
    c_m\norm{\gamma}_{H^m}^2-C_m\le (-1)^m I_m(\gamma)
    \le C_m(1+\norm{\gamma}_{H^m}^2).
  \end{equation}
  The upper bound holds also without the divergence condition in \cref{eq:comparison-class}. The Sobolev norms may be taken with respect to any fixed smooth metric.
\end{lemma}

We prove \cref{prop:heat-bounds} in \cref{sec:proof-heat-bounds} by computing the same quadratic form that we use to measure the frequency components of a change of metric. In \cref{sec:exceptional-sets}, the lower bound in \cref{eq:heat-bounds} gives compactness of the partners when the heat invariants are bounded. In \cref{sec:smoothing}, we apply the upper bound on $X$ and the lower bound on $Y$ to estimate a single high Sobolev norm of the partner.

\subsection{Two steps from spectral comparison to isometry}\label{sec:two-steps}

For $g\in\calM$, denote by $S_g$ the scalar curvature and define the quartic form $B_g$ on each tangent space by
\begin{equation*}
  B_g(v)=(\nabla^2_{v,v}\Ric_g)(v,v).
\end{equation*}
Here $\nabla$ is the Levi-Civita connection of $g$. For a metric $b$ on $Y$, we say that $g$ and $b$ \emph{match at $x\in X$} if there are a point $y\in Y$ and a linear isometry $O\colon (T_xX,g_x)\to(T_yY,b_y)$ such that
\begin{equation}\label{eq:matching}
  \Ric_g=O^*\Ric_b,\qquad
  \nabla^2 S_g=O^*\nabla^2 S_b,\qquad B_g=O^*B_b.
\end{equation}
The tensors on the left are evaluated at $x$ and those on the right at $y$. For the quartic form, pullback means composition with $O$.

\begin{proposition}\label{prop:pointwise-matching}
  Let $(X,g)$ and $(Y,b)$ be isospectral closed connected Riemannian $n$-manifolds. Fix a comparison class $\calG$ on $Y$ with $b\in\calG$. Suppose that for every $C^\infty$ neighborhood $\calV$ of $b$ in $\Met(Y)$ there is a neighborhood $\calU$ of $g$ in its conformal class $[g]$ such that
  \begin{equation}\label{eq:neighborhood}
    \text{for every }g'\in\calU\text{ there exists }\gamma\in\calV\cap\calG
    \text{ with }\spec(\Delta_\gamma)=\spec(\Delta_{g'}).
  \end{equation}
  Then $g$ and $b$ match at every $x\in X$.
\end{proposition}

We prove \cref{prop:pointwise-matching} in \crefrange{sec:comparison}{sec:curvature}, using the spectral estimates of \crefrange{sec:traces}{sec:waves}. In \cref{eq:neighborhood}, the neighborhood $\calU$ may depend on $\calV$, and we may choose $\gamma$ separately for each $g'$. In the conclusion, the same metric $b$ works at every $x$. The points $y$ and the linear maps $O$ need not depend regularly on $x$.

The next proposition gives a geometric criterion for passing from these pointwise identities to a global isometry.

\begin{proposition}\label{prop:isometry-criterion}
  In every conformal class $[g_0]$ on $X$, there is a residual set of metrics $g$ with the following property. Let $(Y,b)$ be a closed connected Riemannian $n$-manifold of the same volume as $(X,g)$. If $g$ and $b$ match at every $x\in X$, then $(X,g)$ and $(Y,b)$ are isometric.
\end{proposition}

The proof is given in \cref{sec:global-isometry}. The genericity assumption concerns only $g$. Thus, to apply the two propositions together, we must arrange the neighborhood property~\labelcref{eq:neighborhood} while retaining the freedom to choose $g$ in the residual set of \cref{prop:isometry-criterion}.

\subsection{Closed exceptional sets}\label{sec:exceptional-sets}

We will express the set of undetermined metrics as a countable union of closed sets. To prevent a nonisometric pair from becoming isometric in the limit, we impose a positive lower bound on the Gromov--Hausdorff distance $d_{\mathrm{GH}}$ between the compact metric spaces with their Riemannian distances.

Fix a closed connected $n$-manifold $Y$, a comparison class $\calG$ on $Y$, and a positive integer $k$. For $g\in\calM$, let
\begin{equation*}
  \calB(g)=\{\gamma\in\calG:
    \spec(\Delta_\gamma)=\spec(\Delta_g),
  \ d_{\mathrm{GH}}((X,g),(Y,\gamma))\geq 1/k\}.
\end{equation*}
For $A\subset\Met(Y)$, set
\begin{equation*}
  \calE(A)=\{g\in\calM:\calB(g)\cap A\ne\emptyset\},
  \qquad
  \calE_{Y,\calG,k}=\calE(\Met(Y)).
\end{equation*}

We call the sets $\calE_{Y,\calG,k}$ \emph{exceptional sets}. We claim that $\calE(A)$ is closed in $\calM$ whenever $A$ is closed in $\Met(Y)$ and that $\calE(A)$ is invariant under pullbacks by $\Diff(X)$ for every $A$. Moreover, for the countable cover in \cref{prop:countable-cover}, we have
\begin{equation*}
  \calM\setminus\calD_X
  =\bigcup_{\nu}\bigcup_{k=1}^\infty\calE_{Y_\nu,\calG_\nu,k}.
\end{equation*}

\begin{proof}
  Suppose $A$ is closed and $g_i\to g$ smoothly with $\gamma_i\in\calB(g_i)\cap A$. For each $m\geq3$, \cref{prop:heat-bounds} and isospectrality give
  \begin{equation*}
    c_m\norm{\gamma_i}_{H^m}^2\le C_m+(-1)^m I_m(\gamma_i)
    = C_m+(-1)^m I_m(g_i).
  \end{equation*}
  The right-hand side stays bounded since $g_i\to g$ smoothly. Compact Sobolev embeddings and a diagonal subsequence give smooth convergence of $\gamma_i$ to a metric $\gamma$. The bounds in \cref{eq:comparison-class} pass to the limit, and $\gamma\in A$. Each eigenvalue passes to the limit by the min--max principle. Uniform comparison of lengths gives uniform convergence of the distance functions on each manifold, hence convergence in Gromov--Hausdorff distance. Thus $\gamma\in\calB(g)$ and $g\in\calE(A)$.

  Pullback by a diffeomorphism gives an isometric metric and unitarily intertwines the Laplacians. Hence it preserves both the spectrum and the Gromov--Hausdorff distance to each partner. This proves the invariance of $\calE(A)$.

  For the union formula, recall that two compact metric spaces have zero Gromov--Hausdorff distance precisely when they are isometric. For Riemannian manifolds, a distance-preserving bijection $F\colon X\to Y$ is a Riemannian isometry. Indeed, near $F(x)$ the squared distances to $n$ sufficiently close points give smooth coordinates if the initial velocities of the minimizing geodesics to these points are linearly independent. Their pullbacks by $F$ are squared distances to the inverse images of the same points and hence are smooth near $x$. The same argument applies to the inverse. Preservation of distances then gives preservation of the speeds of smooth curves and hence of the lengths of tangent vectors.

  Every metric in the union therefore has a nonisometric isospectral partner. Conversely, if $g$ is undetermined, any such partner has dimension $n$ by the heat trace and belongs up to isometry to one of the classes in \cref{prop:countable-cover}. Its Gromov--Hausdorff distance from $(X,g)$ is positive and hence at least $1/k$ for some positive integer $k$.
\end{proof}

\subsection{Choosing a limiting partner}\label{sec:limiting-partner}

Suppose a nonempty relatively open subset of a conformal class is included in one of the exceptional sets of \cref{sec:exceptional-sets}. To obtain the neighborhood property~\labelcref{eq:neighborhood}, we must localize the choice of partner in $\Met(Y)$. We do this by taking $A$ to be a small closed ball in the definition of $\calE(A)$.

\begin{lemma}\label{prop:selection}
  Fix $Y$, $\calG$, and $k$ as in \cref{sec:exceptional-sets}. Let $\calO$ be a nonempty relatively open subset of a conformal class $[g_0]$ such that $\calO\subset\calE_{Y,\calG,k}$. For a residual set of $g$ in $\calO$, there exists $b\in\calB(g)$ satisfying the neighborhood hypothesis~\labelcref{eq:neighborhood}. The partners $\gamma$ in \cref{eq:neighborhood} may be taken in $\calB(g')$.
\end{lemma}

\begin{proof}
  Choose a distance inducing the smooth topology on $\Met(Y)$. Consider the countable family of closed balls with centers in a countable dense set and positive rational radii. For every ball $A$ in this family, the set $\calO\cap\calE(A)$ is relatively closed in $\calO$ by \cref{sec:exceptional-sets}. Its relative boundary is therefore nowhere dense in $\calO$. The complement of the union of these boundaries is residual in $\calO$.

  Fix $g$ in this complement and choose any $b\in\calB(g)$, which is possible since $g\in\calO$. Given a neighborhood $\calV$ of $b$, some ball $A$ in the family satisfies $b\in A\subset\calV$. Then $g\in\calO\cap\calE(A)$. Since $g$ avoids the boundary, it belongs to the relative interior of this set in $\calO$. Taking this interior for $\calU$ gives \cref{eq:neighborhood} with $\gamma\in\calB(g')$ for every $g'\in\calU$.
\end{proof}

\subsection{Genericity of spectral determination}\label{sec:proof-main}

\begin{proof}[Proof of \cref{prop:main}]
  By \cref{sec:exceptional-sets}, the complement of $\calD_X$ is a countable union of closed sets. Thus $\calD_X$ is a $G_\delta$ set in $\calM$, and its intersection with each space in \crefrange{item:main-all}{item:main-conformal-volume} is a relative $G_\delta$ set.

  \emph{Density in a conformal class.} Fix $g_0\in\calM$. The map $u\mapsto e^{2u}g_0$ is a homeomorphism of the Fréchet space $C^\infty(X,\R)$ onto $[g_0]$, with inverse $g\mapsto\tfrac{1}{2}\log(\trace_{g_0}(g)/n)$. Thus $[g_0]$ is a Baire space.

  Suppose that a nonempty relatively open subset $\calO$ of this class is included in $\calE_{Y,\calG,k}$ for some $Y,\calG,k$. The residual set of \cref{prop:isometry-criterion} restricts to a residual set in $\calO$. By the Baire category theorem, we may therefore choose $g\in\calO$ satisfying both \cref{prop:selection} and \cref{prop:isometry-criterion}. The partner $b$ furnished by \cref{prop:selection} is isospectral to $g$ and hence has the same volume. By \cref{prop:pointwise-matching}, the metrics match at every $x\in X$. Thus \cref{prop:isometry-criterion} gives an isometry, contradicting the separation by $1/k$.

  Consequently each $\calE_{Y_\nu,\calG_\nu,k}\cap [g_0]$ is closed with empty interior in $[g_0]$. By the Baire category theorem, the union of these sets has empty interior there. This proves density in \cref{item:main-conformal}.

  \emph{All metrics and prescribed volume.} Applying \cref{item:main-conformal} in the conformal class of any given metric gives \cref{item:main-all}. Constant rescaling preserves determination. Indeed, scaling a metric by $c>0$ divides its eigenvalues by $c$. If $(Y,\gamma)$ is isospectral to $(X,cg)$, then $(Y,c^{-1}\gamma)$ is isospectral to $(X,g)$, and an isometry of the rescaled pair is also an isometry of the original pair.

  Given $g\in\calM_V$, take determined metrics $g_i\to g$ in $[g]$ and set
  \begin{equation*}
    c_i=\left(\frac{V}{\vol_{g_i}(X)}\right)^{2/n}.
  \end{equation*}
  Since scaling a metric by $c$ multiplies its volume by $c^{n/2}$, the metrics $c_i g_i$ have volume $V$. They remain in $[g]$ and converge smoothly to $g$ since $c_i\to1$. This proves \cref{item:main-volume,item:main-conformal-volume}.

  \emph{Isometry classes.} Let $Z=\calM$ or $\calM_V$, and write $\pi\colon Z\to Z/\Diff(X)$ for the quotient map. For each closed exceptional set $E$, pullback invariance gives $\pi^{-1}(\pi(E\cap Z))=E\cap Z$. Thus $\pi(E\cap Z)$ is closed by the quotient topology. The complement of the countable union of these images consists exactly of the determined classes. Each nonempty open set in the quotient has nonempty open inverse image in $Z$, which meets $\calD_X$ by \cref{item:main-all} or \cref{item:main-volume}. This proves density and completes the proof of \cref{item:main-quotient,item:main-quotient-volume}.
\end{proof}

\section{Simultaneous spectral comparison}\label{sec:comparison}

Fix $(X,g)$, $(Y,b)$, and $\calG$ as in \cref{prop:pointwise-matching}. For each sufficiently small conformal perturbation of $g$, condition~\labelcref{eq:neighborhood} supplies an isospectral partner close to $b$. We compare several spectral measurements of this same pair of metrics. The Taylor expansions of the traces about the background metrics require no regularity in the choice of partner.

The local cubic measurement will allow us to mark a point and several directions. Two quadratic measurements, one involving propagation along a geodesic and the other involving curvature at a point, will give the identities in \cref{eq:matching}. We state the simultaneous comparison in \cref{sec:comparison-proposition}.

\subsection{Frequency intervals and trial functions}\label{sec:trial-functions}

For a metric $\beta$ on either manifold and $0<h<1$, put $P_\beta=h^2\Delta_\beta$ and $Q_\beta=\sqrt{P_\beta}$. We omit the subscript when the metric is clear. An eigenvalue $\lambda$ of $\Delta_\beta$ corresponds to the \emph{frequency} $h\sqrt{\lambda}$ and the \emph{energy} $h^2\lambda$. We say that a function $v$ has frequencies in $I$ if $\mathbf{1}_I(Q)v=v$. We use the same terminology for tensor fields with the rough Laplacian $\nabla^*\nabla$ in place of the scalar Laplacian.

A cutoff is smooth unless otherwise specified. By a \emph{buffer} of a frequency interval we mean a slightly larger interval that includes the given interval in its interior and remains fixed as $h\downarrow0$.

Choose finitely many pairwise disjoint closed intervals $I_i$ of positive length in $\ointerval{0}{1.005}$, ordered by increasing frequency. We call these intervals \emph{labels}. Let $s_i$ be the midpoint of $I_i$. For each $i$, take real functions $v_{i,h}$ with frequencies in $I_i$ for $Q_g$ and with $L^2$ norms bounded uniformly in $h$. We call these the \emph{trial functions} and put
\begin{equation}\label{eq:trial-metrics}
  \begin{split}
    \ell&=\log(1/h),\qquad c_i=\ell^{-s_i},\qquad
    V_h=\sum_i c_i v_{i,h},\\
    g_h&=(1+\tau V_h)g,\qquad \tau=h^M.
  \end{split}
\end{equation}
We let $M\to\infty$ through even integers and choose $h=h_M\downarrow0$ sufficiently fast. For each fixed derivative order, the spectral restrictions and Sobolev embedding bound the corresponding norm of $V_h$ by a fixed power of $h^{-1}$ times a constant. Hence $g_h\to g$ smoothly. The logarithmic weights $c_i$ distinguish terms in the expansion by their size, while their reciprocals grow more slowly than any positive power of $h^{-1}$.

\subsubsection*{The sign of the quadratic term.}
To explain the inequality in the cubic comparison, suppose for the moment that the partner of $g_h$ has the form $\beta+\tau W$, where $\beta$ is a smooth background metric and $W$ a symmetric two-tensor. Write $B_\phi$ for the quadratic Taylor coefficient of a spectral trace with test $\phi$ and $C_\phi$ for $-h^{n/2}$ times its cubic coefficient. Suppose the values at the two background metrics, the linear terms, and the quadratic term at $g$ are negligible. Equating the two traces and multiplying by $-h^{n/2}/\tau^3$ then gives, schematically,
\begin{equation*}
  C_\phi^\beta(W)-C_\phi^g(V_h g)
  \simeq \frac{h^{n/2}}{\tau}B_\phi^\beta(W,W).
\end{equation*}
Since $\tau=h^M$, even a small negative quadratic term could dominate the cubic after this division. For our application to maximizing sequences, a lower bound for the cubic on $Y$ suffices. In \cref{sec:perturbation}, we bound the negative part of the expression on the right, allowing also for an additional low-frequency change of the metric on $Y$ that can be much larger than $\tau$.

\subsection{The local cubic}\label{sec:local-cubic}

Let $\phi$ be a real smooth function on $\rinterval{0}{\infty}$ that vanishes near zero and agrees with a polynomial of degree at most two near infinity. For $\phi$ nonzero, we call $q_*=2\sqrt{\inf\supp\phi}$ its \emph{frequency threshold}. We will apply the local cubic to functions with frequencies in compact subintervals of $\ointerval{0}{q_*}$.

For a conformal change of $\beta$, the normalized cubic coefficient of \cref{sec:trial-functions} gives a real symmetric trilinear form $\calV_\phi^\beta$ by polarization, with
\begin{equation*}
  \calV_\phi^\beta(f,f,f)=C_\phi^\beta(f\beta).
\end{equation*}
The precise normalization is given in \cref{eq:cubic-form}. We record the properties needed in \cref{sec:concentration,sec:marking}. The kernel representation follows from \cref{sec:plane-waves}, and we compute the Euclidean multiplier in \cref{sec:computing-cubic}.

After applying smooth compactly supported frequency cutoffs to all three arguments, we can write the trilinear form as a sum over charts of expressions
\begin{equation}\label{eq:cubic-kernel}
  h^{n/2}\int f_3(x) k_h(x,Y,Z)
  f_1(x+hY) f_2(x+hZ)\,dx\,dY\,dZ
\end{equation}
up to errors of arbitrarily high order in $h$, measured in the trilinear norm on $L^2$. The volume factors are included in $k_h$. For smoothly converging metrics, the kernels decrease rapidly in both displacements $Y,Z$, uniformly with any fixed number of derivatives. The leading kernel at $x$ is the Euclidean kernel on the tangent space at $x$. In orthonormal normal coordinates about a moving center, the rescaled kernels thus converge on bounded sets to the Euclidean kernel at the center. We may work in any one chart by choosing a localization equal to one on a smaller patch.

The expression in \cref{eq:cubic-kernel} is bounded by a constant times $\norm{f_1}_2\norm{f_2}_2\norm{f_3}_2$, uniformly in $h$. Indeed, we can bound the absolute value of the kernel by a product of two weights, one in each displacement, both integrable and square integrable. The corresponding averaging operators map $L^2$ to $L^2$ with norm $O(1)$ by translation invariance and to $L^\infty$ with norm $O(h^{-n/2})$ by Cauchy--Schwarz. Applying the first bound to $f_1$ and the second to $f_2$, and pairing the product with $f_3$ in $L^2$, gives the estimate.

We use the Euclidean Fourier transform with phase $-x\cdot\xi$ and write $d\bar{\xi}=(2\pi)^{-n}d\xi$. At scale one, the Euclidean trilinear form is
\begin{equation}\label{eq:euclidean-cubic}
  \int m_\phi(\xi_1,\xi_2,\xi_3)
  \widehat{f}_1(\xi_1)\widehat{f}_2(\xi_2)\widehat{f}_3(\xi_3)
  \,d\bar{\xi}_1\,d\bar{\xi}_2,\qquad \xi_3=-\xi_1-\xi_2,
\end{equation}
where each Fourier transform is multiplied by its cutoff. Put $q_i=\pointnorm{\xi_i}$. Suppose that the $q_i$ are the side lengths of an acute triangle with squared circumradius $U$, and set
\begin{align*}
  \nu&=n/2,\qquad a=\nu-1,\qquad d=n-1,\\
  B_\triangle&=\pointnorm{\xi_1\wedge\xi_2},\qquad L(u)=\prod_{i=1}^3(u+a q_i^2/2).
\end{align*}
When $q_i<q_*$ for all three indices, the multiplier $m_\phi(\xi_1,\xi_2,\xi_3)$ is given by
\begin{equation}\label{eq:cubic-multiplier}
  \begin{split}
    \frac{\pi}{3B_\triangle}\biggl(
      &L(U)\phi''(U)-aL'(U)\phi'(U)\\
      &+\frac{\nu a}{2} L''(U)\phi(U)-\nu(\nu+1)a\int_0^U\phi(u)\,du
    \biggr).
  \end{split}
\end{equation}
To state the condition under which the cubic vanishes to every order, put
\begin{equation*}
  \calU(q_1,q_2,q_3)
  =\max_{\substack{t_i\ge0\\ \sum t_i=1}}
  \left(t_1t_2q_3^2+t_2t_3q_1^2+t_3t_1q_2^2\right).
\end{equation*}
The function $\calU$ is nondecreasing in each argument. For the side lengths of a triangle, it equals the squared radius of the smallest enclosing disk, as shown in \cref{sec:proof-variance}. In particular, it equals $U$ for an acute triangle. If $\calU<q_*^2/4$ with a fixed margin throughout the three frequency intervals, then the cubic is negligible to every order in $h$.

\subsection{Propagation along a segment and the curvature measurement}\label{sec:segment-curvature}

In \cref{sec:waves} we use a spectral sum with phase $e^{-iL\sqrt{\lambda}}$ and $r=h\sqrt{\lambda}$ near $1/2$. For $L$ below the common normal radius, a closed path with two changes of momentum must traverse a single geodesic segment of length $D=L/2$ in both directions. At each endpoint the momentum reverses. The jump has length $2r$, so the quadratic coefficient detects perturbations of frequency near one.

Write $t=D=L/2$ for the one-way travel time. The weight in the propagation measurement is the inverse square root of the volume density in normal coordinates. The local quadratic measurement involves the difference between scalar curvature and Ricci curvature in the direction of propagation. For a nonzero covector $\xi$ at $x$, put
\begin{equation}\label{eq:segment-symbols}
  \begin{split}
    U_t&=e^{-it\sqrt{\Delta}},\qquad v=\xi^\sharp/\pointnorm{\xi},\\
    a_t(x,\xi)&=\Theta_x(tv)^{-1/2},\qquad
    C(x,\xi)=S(x)-\Ric_x(v,v).
  \end{split}
\end{equation}
Here $\Theta_x(Z)\,dZ$ is the volume element in normal coordinates at $x$ in an orthonormal frame. The relevant band for the symbols in \cref{eq:segment-symbols} is that of the perturbation frequencies $2r$ near one. We use a smooth cutoff compactly supported in positive frequencies and equal to one near this band. For a symbol $A$, we define $(\Op_h(A)f)(x)$ by integrating
\begin{equation*}
  e^{-iY\cdot\xi} A(x,\xi) f(\exp_x(hY))\,dY\,d\bar{\xi}
\end{equation*}
over the tangent and cotangent spaces at $x$, with a smooth cutoff in $hY$ supported inside the normal radius and equal to one near zero. We use orthonormal frames in these integrals. For a real quadratic measurement, we take the self-adjoint part of the operator. In the product $U_t\Op_h(a_t)$, the symbol acts first. We use the inner product $\inner{f}{g}=\int\bar{f} g\,dV$, linear in its second argument.

\subsection{One comparison for all measurements}\label{sec:comparison-proposition}

The same functions on $Y$ must be used for all the measurements. In particular, once the local cubic has located the point of concentration of a function, we need to measure the propagation of that function from this point.

\begin{proposition}\label{prop:comparison}
  Assume the hypotheses of \cref{prop:pointwise-matching} and fix the labels and trial functions in \cref{eq:trial-metrics}. Prescribe any finite list of tests as in \crefrange{item:comparison-cubic}{item:comparison-curvature} below. Then there exist a sequence of even integers $M\to\infty$, numbers $h=h_M\downarrow0$, smooth background metrics $\beta=\beta_h\to b$ in $C^\infty$ on $Y$, and real functions $w_i=w_{i,h}$ on $Y$ with the following simultaneous properties. On $Y$, all frequencies, norms, and measurements are taken with respect to $\beta$.
  \begin{enumerate}
    \item\label{item:comparison-norms} \emph{Norms and localization.} We may require the frequencies of each $w_i$ to lie in an arbitrarily small fixed buffer of $I_i$. For each $i$, we have
      \begin{equation}\label{eq:norms-localization}
        \norm{w_i}_2^2=\norm{v_{i,h}}_2^2+o(1),\qquad
        \norm{\mathbf{1}_{\{\dist(Q_\beta,I_i)>\varepsilon\}}w_i}_2=o(1)
        \quad(\varepsilon>0).
      \end{equation}
    \item\label{item:comparison-cubic} \emph{Local cubic.} For an unordered triple $J$ of labels, allowing repetitions, put $s_J=\sum_{i\in J}s_i$, counting each index with its multiplicity. Take a test of the form
      \begin{equation}\label{eq:local-test}
        \phi(u)=\int (u-v)_+^2\chi(v)\,dv,\qquad
        0\le\chi\in \Cc[\big]{\ointerval{0}{\infty}},\qquad \int\chi=1.
      \end{equation}
      Assume that the threshold $q_*$ is strictly above every label. Suppose that for each other triple with exponent at most $s_J$, the value of $\calU$ at the upper endpoints of its intervals is strictly less than $q_*^2/4$. Then
      \begin{equation}\label{eq:cubic-inequality}
        \calV_\phi^\beta(w_i:i\in J)
        \ge \calV_\phi^g(v_{i,h}:i\in J)-o(1).
      \end{equation}
    \item\label{item:comparison-propagation} \emph{Propagation.} For $I_i\subset\ointerval{.995}{1.005}$ and each prescribed sufficiently short $t>0$,
      \begin{equation}\label{eq:propagation}
        \inner{w_i}{U_t^\beta\Op_h^\beta(a_t)w_i}
        =\inner{v_{i,h}}{U_t^g\Op_h^g(a_t)v_{i,h}}+o(1).
      \end{equation}
      The equality holds for the complex values of the measurements. The upper bound on the times can be chosen in terms of $g$ and $b$ alone.
    \item\label{item:comparison-curvature} \emph{Curvature.} For $I_i\subset\ointerval{.995}{1.005}$ with $I_i\subset\ointerval{1-\delta}{1+\delta}$, we have
      \begin{equation}\label{eq:curvature-inequality}
        \inner{w_i}{\Op_h^\beta(C)w_i}
        \le \inner{v_{i,h}}{\Op_h^g(C)v_{i,h}}
        +O(\delta)+o(1).
      \end{equation}
      In each term, $C$ is defined by \cref{eq:segment-symbols} for the indicated metric. For a common bound on the $L^2$ norms of the functions $v_{i,h}$, the constant in $O(\delta)$ is independent of the widths and separations of the intervals. The $o(1)$ term is taken as $h\downarrow0$ with the intervals fixed.
  \end{enumerate}
\end{proposition}

The proof uses the local kernel formulas of \cref{sec:traces,sec:measurements}. We establish \cref{item:comparison-norms,item:comparison-cubic,item:comparison-curvature} in \cref{sec:perturbation} and complete the proof in \cref{sec:waves} with \cref{item:comparison-propagation} and the choice of a common sequence.

To see the role of $s_J$ in \cref{item:comparison-cubic}, expand $\calV_\phi^g(V_h,V_h,V_h)$ using \cref{eq:trial-metrics}. Each ordering of the triple $J$ has weight $\ell^{-s_J}$. The strict inequalities for $\calU$ exclude all other triples with weights at least this large. After division by $\ell^{-s_J}$, the terms with smaller weights tend to zero. In \cref{sec:concentration,sec:marking}, we use \cref{item:comparison-cubic} first with two equal labels to select a point and a line, then with three different labels to relate two lines.

\section{Concentration of maximizing pairs}\label{sec:concentration}

To mark a point of $X$, we use the local cubic in \cref{item:comparison-cubic} of \cref{prop:comparison} with two equal labels. We seek a pair of functions that nearly maximizes the cubic and concentrates near the prescribed point. On $Y$, we need the converse assertion that a sequence of nearly maximizing pairs concentrates near a single point after passage to a subsequence. We use the same splitting argument as in the companion article. Here the two functions have different frequency restrictions, and we must retain their relative positions in the limit.

\subsection{Profiles and frequency intervals}\label{sec:profiles}

Let $\beta_h$ be metrics on a closed $n$-manifold converging smoothly to a Riemannian metric as $h\downarrow0$, possibly along a sequence. Write $Q=Q_{\beta_h}$ and use the volume measure of $\beta_h$ in all $L^2$ norms on the manifold. All functions in the maximization problems below are real.

Fix two compact intervals of positive length in $\ointerval{0}{\infty}$. On the manifold, we require $u$ and $z$ to have frequencies for $Q$ in the first and second intervals, respectively. On $\R^n$, we require their Fourier transforms to be supported in the corresponding closed annuli. With $\phi$ as in \cref{sec:local-cubic}, put
\begin{equation*}
  J_h(u,z)=\calV_\phi(u,u,z),\qquad
  \norm{(u,z)}^2=(2\norm{u}_2^2+\norm{z}_2^2)/3.
\end{equation*}
In the three arguments of $\calV_\phi=\calV_\phi^{\beta_h}$, we use smooth compactly supported frequency filters equal to one on buffers of the respective intervals. We also allow a fixed scalar multiple of the form. Write $J_{\mathrm{E}}$ for the corresponding Euclidean cubic given by \cref{eq:euclidean-cubic}.

On the unit sphere of pairs, the arithmetic--geometric mean inequality gives $\norm{u}_2^2\norm{z}_2\le1$, with equality only if $\norm{u}_2=\norm{z}_2=1$. Thus, whenever the supremum is positive, homogeneity shows that it is the same on this sphere as under the separate constraints $\norm{u}_2=\norm{z}_2=1$.

Choose points $x_h$ and orthonormal frames at $x_h$, identifying each tangent space with $\R^n$. By compactness and smooth convergence of the metrics, we may use a normal ball of fixed positive radius for all sufficiently small $h$. Fix a smooth radial cutoff $0\leq\zeta\leq1$ supported in this ball and equal to one near zero. We place a function $U\in L^2(\R^n)$ on the manifold by setting
\begin{equation}\label{eq:placed-profile}
  u_h(\exp_{x_h} Z)=h^{-n/2}\zeta(Z) U(Z/h),
\end{equation}
and extending by zero. Conversely, we rescale a function $f_h$ about $x_h$ by setting
\begin{equation*}
  (\calR_h f_h)(Y)=
  h^{n/2}\zeta(hY)\Theta_{x_h}(hY)^{1/2} f_h(\exp_{x_h}(hY)),
\end{equation*}
again extending by zero. The exponential map and the density $\Theta_{x_h}$ are those of $\beta_h$. A \emph{weak profile} of $f_h$ is a weak $L^2(\R^n)$ limit of $\calR_h f_h$. We call the profile \emph{strong} if the convergence is strong and the norm of $f_h$ tends to the norm of the profile. For a pair of functions, we use the same center and frame for both components. A change of variables and dominated convergence show that $u_h$ in \cref{eq:placed-profile} has strong profile $U$.

\subsection{Extraction of a profile and splitting of the cubic}\label{sec:splitting}

We compare the suprema of $J_h$ and $J_{\mathrm{E}}$ on unit pairs and allow small spectral tails to accommodate the functions on $Y$ in \cref{item:comparison-norms} of \cref{prop:comparison}.

\begin{lemma}\label{prop:concentration}
  Suppose that the supremum $L$ of $J_{\mathrm{E}}$ on the real unit sphere of pairs with the prescribed Fourier supports is positive. Then $L$ is attained. If the multiplier is nonnegative, one can choose a maximizing pair with both Fourier transforms nonnegative and even.

  For smoothly converging metrics on a closed $n$-manifold, the corresponding suprema of $J_h$ tend to $L$. For every sequence of unit pairs with $J_h(u_h,z_h)\to L$, there are a subsequence and centers $x_h$ at which the pairs have a strong profile maximizing $J_{\mathrm{E}}$. The upper bound $L$ on the limit superior and the concentration conclusion remain valid if the spectral restrictions are relaxed by allowing each component to have $L^2$ norm $o(1)$ outside every fixed enlargement of its interval.
\end{lemma}

\begin{proof}
  We extract a nonzero weak profile and split off its contribution to the cubic. Homogeneity then forces the profile to have norm one for a maximizing sequence.

  \smallskip
  \emph{Extraction of a profile.} Consider a sequence of unit pairs for which the values of the cubic are bounded below by a positive constant. Some filtered component has supremum norm at least $c h^{-n/2}$ for a fixed $c>0$. Indeed, we may insert slightly larger smooth filters equal to one on the existing frequency supports. In \cref{eq:cubic-kernel}, we bound one filtered argument in $L^\infty$ and the other two in $L^2$, using the rapid decay of the kernel in both displacements.

  Choose centers $x_h$ realizing this bound and pass to a subsequence on which both rescaled components converge weakly. By the estimates for compactly supported multipliers in \cref{sec:plane-waves}, the rescaled kernel of evaluation of the filtered function at $x_h$ converges strongly in $L^2$ to its Euclidean counterpart, since it converges on bounded sets and decays faster than any power of the rescaled displacement. Thus the lower bound on the filtered values after multiplication by $h^{n/2}$ gives a nonzero weak profile. On $\R^n$, the same argument uses translations and $h=1$.

  \smallskip
  \emph{Frequency restrictions.} The same kernel estimates show that applying a smooth compactly supported frequency filter to \cref{eq:placed-profile} gives a strong profile equal to the corresponding Euclidean multiplier applied to $U$. This follows first for smooth compactly supported $U$ and then for every $U\in L^2(\R^n)$ by uniform boundedness. Testing a weak profile against functions with smooth Fourier transforms compactly supported outside the prescribed annulus therefore shows that the profile has the required Fourier support.

  Conversely, suppose the Fourier transform of $U$ is supported in the closed annulus. We may approximate $U$ in norm by applying smooth filters supported in the interior of the annulus, since its boundary has measure zero. Applying the corresponding filters to \cref{eq:placed-profile} shows that the norm of $u_h$ outside the \emph{exact} spectral interval tends to zero, since the orthogonal spectral projection gives a best approximation among functions with frequencies in this interval. Projecting $u_h$ to the exact interval thus preserves its strong profile.

  \smallskip
  \emph{Splitting.} Let $A>0$ be the norm of the limiting pair. Subtract the pair placed by \cref{eq:placed-profile}, or the translated pair in the Euclidean case. Testing the weak convergence against compactly supported approximations to the limiting pair shows that the squared norm of the remainder tends to $1-A^2$. The remainder still satisfies the frequency restrictions up to errors tending to zero, and its rescaling converges weakly to zero.

  To split the cubic, first fix a smooth compactly supported profile in one argument of the trilinear form. The kernel in the two remaining variables is Hilbert--Schmidt. In the rescaled coordinates, it converges in that norm on bounded sets by \cref{eq:cubic-kernel}, and the rapid decay in both displacements gives uniformly small tails. This holds for any choice of the fixed argument. For a general fixed profile, we use approximation in norm and the uniform trilinear bound of \cref{sec:local-cubic}.

  The limiting Hilbert--Schmidt operator is compact, so it takes each weakly null remainder to a sequence converging to zero in norm. Pairing with the remaining bounded argument shows that every mixed term involving both a placed profile and a remainder tends to zero. Thus the cubic splits, up to $o(1)$, into the Euclidean cubic of the limiting pair and the cubic of the remainder. For three $L^2$-bounded sequences of functions, the same compactness argument gives the Euclidean limit of the trilinear form whenever one argument has a strong profile and the other two have weak profiles at the same centers and in the same frames. We use this observation for the additional high labels in \cref{sec:trial-fields,sec:recovered-lines}.

  \smallskip
  \emph{The Euclidean supremum.} Apply the splitting to a Euclidean maximizing sequence. By homogeneity, the limiting pair contributes at most $L A^3$, and the limit superior of the contribution of the remainder is at most $L(1-A^2)^{3/2}$. Dividing by $L$ gives
  \begin{equation*}
    1\le A^3+(1-A^2)^{3/2}.
  \end{equation*}
  For $0<A<1$, the right-hand side is strictly smaller than $A^2+(1-A^2)=1$. Thus $A=1$ and the limiting pair attains $L$. Since the functions are real, the absolute values of their Fourier transforms are even. Replacing the transforms by these absolute values preserves the norms and the Fourier supports and cannot decrease the cubic when the multiplier is nonnegative.

  \smallskip
  \emph{Comparison of the suprema.} Let $L'$ be the supremum of all subsequential limits of $J_h$ on unit pairs satisfying the relaxed spectral restrictions of the lemma. It is finite by the bound for \cref{eq:cubic-kernel}. We place a Euclidean maximizing pair on the manifold by \cref{eq:placed-profile}, project to the exact intervals, and normalize. The strong profile is unchanged, so the resulting cubic values tend to $L$. Thus the limit inferior of the suprema with the exact restrictions is at least $L$. In particular, $L'\ge L$.

  By a diagonal choice, we can take a sequence of unit pairs with values tending to $L'$ and satisfying the relaxed restrictions. For this, choose a decreasing sequence of buffers shrinking to each interval. At step $j$, take $h$ smaller than $1/j$ and require the exterior norms for the first $j$ buffers to be at most $1/j$ and the cubic value to be within $1/j$ of $L'$. Splitting off the nonzero weak profile and normalizing the remainder when its limiting norm is positive gives
  \begin{equation*}
    L'\le L A^3+L'(1-A^2)^{3/2}.
  \end{equation*}
  Since $L'\ge L>0$, the same strict inequality as in the Euclidean case forces $A=1$. It follows that $L'=L$ and the suprema with the exact restrictions converge to $L$. For any sequence of unit pairs with values tending to $L$, the same argument gives $A=1$ and shows that the limiting pair maximizes $J_{\mathrm{E}}$. The remainder tends to zero in norm, so the profile is strong.
\end{proof}

\section{Marking a point and several directions}\label{sec:marking}

In this \namecref{sec:marking} and the next we prove \cref{prop:pointwise-matching}. Fix $x\in X$. We seek a point $y\in Y$ and a linear isometry $O\colon T_xX\to T_yY$ satisfying \cref{eq:matching}. We first use the local cubic in \cref{prop:comparison} to mark finitely many lines at $x$ and recover lines at a common point of $Y$ with prescribed angles between them. In \cref{sec:curvature} we use the wave and curvature measurements in these directions and pass to a dense set of lines.

The choice of frequencies relies on a geometric observation. Suppose that two vectors in a thin annulus about the unit sphere have a sum of small length $\alpha$. Then the vectors are nearly opposite. If their lengths differ by $O(\alpha^2)$, their sum lies in a slab of thickness $O(\alpha^2)$ perpendicular to the line of either vector. For two lines making an angle bounded away from zero, the corresponding slabs have small overlap in the annulus of radii comparable to $\alpha$. We use this fact in \cref{sec:selecting-line} to show that maximizing a cubic with two high frequencies near one and one low frequency of order $\alpha$ forces the high frequencies to concentrate near a single line. This is the directional counterpart of \cref{prop:concentration}.

\begin{figure}[tbp]
  \centering
  \begingroup
\begin{tikzpicture}[
    line cap=round,
    line join=round,
    every node/.style={font=\small}
  ]
  \tikzset{
    annulus/.style={draw=black!45, fill=black!5, line width=0.5pt},
    line e/.style={draw=black!45, line width=0.6pt, densely dashed},
    selected cap/.style={draw=blue!70!black, fill=blue!28, line width=0.6pt},
    strip side/.style={draw=blue!70!black, line width=0.6pt, densely dashed},
    thickness/.style={draw=blue!70!black, line width=0.8pt, <->},
    high momentum/.style={draw=black, line width=0.8pt, -latex, shorten >=1pt},
    low momentum/.style={draw=orange!90!black, line width=1.3pt, -latex, shorten >=1.6pt}
  }

  \begin{scope}[shift={(-3.54cm,0)}, x=1.95cm, y=1.95cm]
    \coordinate (xi) at (14:1);
    \coordinate (minus eta) at (-14:1);
    \draw[annulus, even odd rule] (0,0) circle[radius=1.048] circle[radius=0.952];
    \foreach \angle in {0,180} {
      \draw[selected cap] (\angle-22:1.048) arc[start angle=\angle-22, end angle=\angle+22, radius=1.048]
      -- (\angle+22:0.952) arc[start angle=\angle+22, end angle=\angle-22, radius=0.952] -- cycle;
    }
    \draw[line e] (-1.25,0) -- (1.30,0);
    \draw[high momentum] (0,0) -- (xi);
    \draw[high momentum] (0,0) -- (minus eta);
    \draw[low momentum] (xi) -- (minus eta);
    \fill (0,0) circle[radius=1.6pt];
    \node[anchor=west] at (1.30,0) {$e$};
    \node[anchor=south] at (0.62,0.20) {$\xi$};
    \node[anchor=north] at (0.58,-0.20) {$-\eta$};
    \node[orange!90!black, anchor=west] at (1.05,0.12) {$z$};
    \node[anchor=base] at (0,-1.44) {High frequencies};
  \end{scope}

  \begin{scope}[shift={(3.54cm,0)}, x=1.56cm, y=1.56cm]
    \fill[blue!6] (-0.275,-1.4) rectangle (0.275,1.4);
    \draw[annulus, even odd rule] (0,0) circle[radius=1.3] circle[radius=1.1];
    \foreach \angle in {90,270} {
      \fill[blue!28] (\angle-12.213:1.3) arc[start angle=\angle-12.213, end angle=\angle+12.213, radius=1.3]
      -- (\angle+14.478:1.1) arc[start angle=\angle+14.478, end angle=\angle-14.478, radius=1.1] -- cycle;
      \draw[blue!70!black, line width=0.6pt] (\angle-12.213:1.3) arc[start angle=\angle-12.213, end angle=\angle+12.213, radius=1.3];
      \draw[blue!70!black, line width=0.6pt] (\angle-14.478:1.1) arc[start angle=\angle-14.478, end angle=\angle+14.478, radius=1.1];
    }
    \draw[strip side] (-0.275,-1.4) -- (-0.275,1.4);
    \draw[strip side] (0.275,-1.4) -- (0.275,1.4);
    \draw[line e] (-1.475,0) -- (1.61,0);
    \draw[low momentum] (0,0) -- (0,-1.2);
    \draw[thickness] (-0.275,0.356) -- (0.275,0.356);
    \fill (0,0) circle[radius=1.6pt];
    \node[anchor=west] at (1.61,0) {$e$};
    \node[orange!90!black, anchor=east] at (-0.01,-0.62) {$z$};
    \node[blue!70!black, anchor=west] at (0.275,0.356) {$O(\alpha^2)$};
    \node[anchor=base] at (0,-1.80) {Low frequencies, enlarged};
  \end{scope}
\end{tikzpicture}
\endgroup
  \caption{A pair of opposite caps in the high-frequency annulus and a perpendicular strip in the low-frequency annulus.}
  \label{fig:frequency-caps}
\end{figure}

\Cref{fig:frequency-caps} shows plane sections of the two annuli. On the left, the vectors $\xi$ and $-\eta$ are close. Their difference $z=-\eta-\xi$ is shown in the enlarged low-frequency annulus on the right. The strip is the plane section of the slab.

We take the limits in the following order. First, we fix a finite list of sufficiently short positive propagation times. For each small $\alpha>0$ we choose finitely many labels and let $h\to0$ as in \cref{prop:comparison}. We then let $\alpha\to0$. Thus the frequency intervals are fixed throughout the application of the symbol estimates. We let the propagation times tend to zero only in \cref{sec:reading-curvature}, after obtaining inequalities for the two limiting metrics.

\subsection{A maximizing pair that selects a line}\label{sec:selecting-line}

We work in Euclidean Fourier variables and take all norms with respect to $d\bar{\xi}$. The functions considered here are Fourier transforms of real functions, so they satisfy $f(-\xi)=\overline{f(\xi)}$. A cap about a line comprises both opposite caps. In this subsection we measure the distance between two lines by their smaller angle. For small fixed $u,w>0$, a number $1<b'<2$, and finitely many bounded offsets $t$, let
\begin{equation}\label{eq:annuli}
  \begin{split}
    \calH_t&=\{\xi:1+(t-w)\alpha^2\le\pointnorm{\xi}\le 1+(t+w)\alpha^2\},\\
    \calL&=\{z:(b'-u)\alpha\le\pointnorm{z}\le(b'+u)\alpha\},\qquad
    V_\alpha=\alpha^{n+1}.
  \end{split}
\end{equation}
For $f$ supported in $\calH_t$ and $g_1$ supported in $\calL$, consider the cubic
\begin{equation}\label{eq:pair-cubic}
  J_t(f,f,g_1)=\int m_t(\xi,\eta,z)f(\xi) f(\eta) g_1(z)
  \,d\bar{\xi}\,d\bar{\eta},\qquad z=-\xi-\eta.
\end{equation}
For fixed $\alpha$ assume that $m_t$ is a real smooth function of the three lengths, symmetric in the two high frequencies, and extends smoothly to slightly larger annuli. Suppose that $m_t=m_0(\pointnorm{z}/\alpha)+o(1)$ uniformly on the triples as $\alpha\to0$, with the same positive continuous function $m_0$ for all offsets $t$. We obtain such multipliers from \cref{eq:cubic-multiplier} in \cref{sec:arranging-intervals}. Denote by $L_t$ the supremum of \cref{eq:pair-cubic} over pairs with $\norm{f}_2=\norm{g_1}_2=1$.

Once we show that $L_t>0$, the Euclidean argument of \cref{prop:concentration} gives an exact maximizing pair at each fixed $\alpha$. Indeed, we can multiply the extended multiplier by smooth compactly supported frequency cutoffs equal to one on the annuli. Its inverse Fourier kernel in the two independent variables then has the rapid decay in the displacements used in \cref{sec:splitting}. For small $\alpha$ the multiplier is positive on the prescribed triples.

\pagebreak[3]
\begin{lemma}\label{prop:angular-concentration}
  We have $L_t\asymp\sqrt{V_\alpha}$. Let $(f,g_1)$ be a sequence of maximizing pairs for the offset $t$ as $\alpha\to0$. Then $\norm{f}_\infty\le C/\sqrt{V_\alpha}$ and, after passage to a subsequence, there are lines $e_\alpha$ such that the $L^2$ norm of $f$ beyond angular distance $R\alpha$ from $e_\alpha$ is $O_N(R^{-N})$ for each $N\ge1$.

  For every other offset $t'$, there are unit functions $f'$ supported in $\calH_{t'}$ and concentrating about the same lines $e_\alpha$ such that $J_{t'}(f',f',g_1)=L_{t'}(1-o(1))$. Conversely, if functions $f'$ supported in $\calH_{t'}$ are bounded in $L^2$ uniformly in $\alpha$ and satisfy $J_{t'}(f',f',g_1)\ge L_{t'}(1-o(1))$, then the squared $L^2$ norm of $f'$ within angular distance $o(1)$ of $e_\alpha$ is at least $1-o(1)$, even if the full norm of $f'$ exceeds one.
\end{lemma}

\begin{proof}
  \emph{Bounds on the supremum.} Maximizing \cref{eq:pair-cubic} over $g_1$ gives the $L^2$ norm of
  \begin{equation*}
    D_f(z)=\mathbf{1}_{\calL}(z)
    \int m_t(\xi,-\xi-z,z) f(\xi) f(-\xi-z)\,d\bar{\xi}.
  \end{equation*}
  For the lower bound, take $f$ to be the normalized indicator of two opposite high-frequency caps of angular radius a large multiple of $\alpha$. Take $g_1$ to be the normalized indicator of the intersection of $\calL$ with a slab of width $C\alpha^2$ about the hyperplane perpendicular to the cap axis. Both supports have volume comparable to $V_\alpha$. In one of the two caps, choose two smaller caps with angular radii a small multiple of $u\alpha$ and with centers at the middle radius and at chord distance $b'\alpha$ from one another. For a sufficiently large fixed slab constant and small $\alpha$, all differences between vectors in the two smaller caps belong to the support of $g_1$. Integrating over their product, with one cap reflected through the origin, gives $L_t\ge c\sqrt{V_\alpha}$.

  For the upper bound, partition the space of lines into cells of diameter $O(\alpha)$ about a separated $\alpha$-mesh. The disjoint balls estimate gives bounded overlap for any fixed enlargement of the cells. Write $D_f=\sum D_i$ according to the cell of the line through $\xi$, and choose a unit representative $e_i$ of the central line of each cell. The line through $-\xi-z$ lies in a fixed enlargement of the same cell as the line through $\xi$. Moreover, $2\xi\cdot z=\pointnorm{\xi+z}^2-\pointnorm{\xi}^2-\pointnorm{z}^2=O(\alpha^2)$. These observations and the Cauchy--Schwarz inequality give
  \begin{equation}\label{eq:slab-bounds}
    \begin{split}
      \abs{D_i}&\le C m_i,\qquad m_i=\int_{\text{enlarged cell }i}\abs{f}^2\,d\bar{\xi},
      \qquad \sum m_i\le C\norm{f}_2^2,\\
      \supp D_i&\subset S_i
      =\{z\in\calL:\abs{z\cdot e_i}\le C\alpha^2\},\\
      \abs{S_i\cap S_j}&\le C V_\alpha\min(1,\alpha/\dist(e_i,e_j)).
    \end{split}
  \end{equation}
  For the last bound, use the two projections onto $e_i$ and $e_j$ as coordinates in their plane. The Jacobian is the sine of the angle between the lines, and the remaining coordinates range over intervals of length $O(\alpha)$. For lines at distance at most $\alpha$, including coincident lines, we use the bound $CV_\alpha$ on the volume of a single slab in $\calL$. Thus $\norm{D_f}\le C\sqrt{V_\alpha}\norm{f}^2$. Polarization gives the corresponding trilinear bound. The same argument with multiplier one bounds the integral of the product of the absolute values.

  \emph{Concentration about a line.} Fix a maximizing pair. In the expansion of $\norm{D_f}^2/V_\alpha$, the pairs of cells at distances exceeding $R_0\alpha$ contribute at most $C/R_0$ by \cref{eq:slab-bounds}. For the remaining pairs, the sum is bounded by a constant times the largest mass, that is, squared $L^2$ norm, of $f$ in an angular ball of radius $(R_0+C)\alpha$. Since $L_t^2/V_\alpha$ is bounded below, we can fix $R_0$ and choose a line $e_\alpha$ so that this ball about $e_\alpha$ carries a fixed positive fraction of the mass. Pass to a subsequence along which the masses in the balls of radii $R\alpha$ about $e_\alpha$ converge for every positive integer $R$. Write $A>0$ for the increasing limit of these limiting masses as $R\to\infty$.

  We claim that $A=1$. Choose $R\to\infty$ sufficiently slowly along the subsequence that $R\alpha\to0$ and the masses in the balls of radii $R\alpha$ and $2R\alpha$ both tend to $A$. Removing the intervening annulus changes $D_f$ by $o(\sqrt{V_\alpha})$ in $L^2$ by \cref{eq:slab-bounds}. The inner and outer parts cannot interact, since the two high-frequency lines in a contributing pair are within $C\alpha$ of one another. The inner product of the two separate outputs is $O(V_\alpha/R)$ by \cref{eq:slab-bounds}. Each output has norm at most $L_t$ times the squared norm of its input. Squaring the norm of the sum and dividing by $L_t^2$ gives $1\le A^2+(1-A)^2$. Since $A>0$, it follows that $A=1$.

  \emph{The shared low-frequency input.} Equality in the Cauchy--Schwarz inequality at a maximizing pair gives $\overline{g_1}=D_f/L_t$. We show that the norm of $g_1$ in $S_i$ tends uniformly to zero as $R=\dist(e_i,e_\alpha)/\alpha$ tends to infinity. First restrict $f$ to the ball of radius $K\alpha$ about $e_\alpha$ for a large fixed $K$. Since $A=1$, the normalized error can be made arbitrarily small by the trilinear bound. For each remaining cell $j$ and $R>K+C+1$, \cref{eq:slab-bounds} gives
  \begin{equation*}
    \norm{D_j}_{L^2(S_i)}
    \le C m_j\sqrt{V_\alpha/(R-K-C)}.
  \end{equation*}
  Summing in $j$ and dividing by $L_t$ proves the assertion, which holds for any fixed slab constant.

  Consider now any $L^2$-bounded input supported in $\calH_{t'}$. The contribution to \cref{eq:pair-cubic} against $g_1$ from pairs with either high-frequency line at distance more than $R\alpha$ from $e_\alpha$ is $o_R(1)\sqrt{V_\alpha}$. In such a pair both lines are at distance more than $(R-C)\alpha$ from $e_\alpha$, so we can apply \cref{eq:slab-bounds} and the Cauchy--Schwarz inequality on the corresponding slabs, where the norm of $g_1$ is small. The remaining contribution is bounded by $L_{t'}$ times the squared norm of the part of the input within distance $R\alpha$ of $e_\alpha$. Letting $R\to\infty$ slowly enough that $R\alpha\to0$ gives the last assertion of the lemma.

  \emph{Decay away from the line.} To obtain the stronger bound for a maximizer, we use the Euler equation
  \begin{equation}\label{eq:euler-equation}
    L_t\overline{f(\xi)}
    =\mathbf{1}_{\calH_t}(\xi)
    \int m_t(\xi,\eta,-\xi-\eta) f(\eta)g_1(-\xi-\eta)\,d\bar{\eta}.
  \end{equation}
  This follows by varying $f$ in the real subspace of functions with conjugate symmetry, since the gradient has the same symmetry. The Cauchy--Schwarz inequality gives the stated $L^\infty$ bound even for complex-valued Fourier transforms. On a cell, the integral is bounded by $C$ times the norm of $f$ on the enlarged cell times the norm of $g_1$ on its slab. Each cell in $\calH_t$ has volume $O(V_\alpha)$. Squaring and summing, we use bounded overlap and $L_t^2\ge cV_\alpha$. Writing $b_R$ for the norm of $f$ beyond angular distance $R\alpha$, we obtain
  \begin{equation*}
    b_R\le C b_{R-C'}\sup_{i\text{ beyond }R-C'}
    \norm{g_1}_{L^2(S_i)}.
  \end{equation*}
  For all sufficiently large $R$, the factor multiplying $b_{R-C'}$ is less than $1/2$ by the slab estimate. Iteration gives exponential decay, which implies the claimed bounds for every $N$.

  \emph{Changing the offset.} Fix a unit representative $e$ of $e_\alpha$ and restrict $f$ to the two opposite caps of radius $R\alpha$. Translate the positive cap by $(t'-t)\alpha^2 e$ and the negative cap by the opposite vector, retaining only the part in $\calH_{t'}$. For fixed $R$, the change in length differs from $(t'-t)\alpha^2$ by $O_R(\alpha^4)$. The portions lost through either boundary have volume $O_R(V_\alpha\alpha^2)$. By the $L^\infty$ bound on $f$ and its concentration about $e_\alpha$, the total norm lost tends to zero as $\alpha\to0$ and then $R\to\infty$.

  Only opposite caps can interact. The translations preserve conjugate symmetry and the sum of the two high-frequency vectors. The multiplier changes by $o(1)$ uniformly, since the limiting function is the same for all offsets. Taking $R\to\infty$ sufficiently slowly and normalizing the translated input, we obtain the value $L_t+o(\sqrt{V_\alpha})$ against the original $g_1$ by the absolute value bound following \cref{eq:slab-bounds}. Interchanging the roles of the annuli gives $L_{t'}=L_t+o(\sqrt{V_\alpha})$. Since there are only finitely many offsets, we may use the same subsequence for all of them.
\end{proof}

\subsection{Identifying the lines by their mutual distances}\label{sec:identifying-lines}

\begin{stepproof}[Proof of \cref{prop:pointwise-matching}, first part]
  We first choose the lines to be marked at $x$. Take a countable dense set of lines in $T_xX$ with all pairwise distances distinct, using the chord distance
  \begin{equation*}
    b_{ij}=\min\{\pointnorm{v_i-v_j}, \pointnorm{v_i+v_j}\}
  \end{equation*}
  for unit representatives $v_i$ and $v_j$. To make this choice, take a countable basis of open sets in the space of lines and choose one line in each set in succession. At each step the forbidden equalities cut out finitely many proper hyperplane sections of the unit sphere. Join every pair of lines at distance less than $1/2$ by an edge. The resulting graph is connected, since we can follow a continuous path in the space of lines by a chain of nearby vertices.

\subsubsection*{Determination by the edge lengths.}
  Suppose a collection of lines in another $n$-dimensional Euclidean space realizes the same distances on all edges. We show that one linear isometry carries the original lines to the corresponding lines of this collection. Fix an open ball of diameter less than $1/2$ in the original space of lines. All pairs of vertices in this ball are joined. In each collection, fix a unit representative of one such vertex and choose the other representatives within distance $1/2$ of it. All pairwise scalar products are then positive and equal to $1-b_{ij}^2/2$. Thus the two Gram matrices agree. The original representatives span $T_xX$ by density, so a linear isometry realizes the correspondence on the ball.

  On overlapping balls the isometries agree on a dense set of lines in the overlap. The composition of one with the inverse of the other therefore fixes an open set of lines, so it is scalar and the isometries agree up to sign. Since the space of lines is connected, the assertion follows for the entire graph.

  We now fix a finite connected subgraph. Its edge lengths are bounded away from zero and separated from one another. We need these bounds only for the chosen subgraph, which we can enlarge after passing to the limits in $h$ and $\alpha$.

\subsection{Arranging the intervals}\label{sec:arranging-intervals}

  To each vertex we assign one main high-frequency label and one low-frequency label as in \cref{eq:annuli}. We also assign to the vertex one additional high-frequency label for each propagation time on the list. The low-frequency label at that vertex is shared by all its high-frequency labels. For each edge $ij$ we take a further low-frequency label centered near $b_{ij}$. We will use \cref{eq:cubic-inequality} for two types of triples.
  \begin{itemize}
    \item Two copies of a high label and the shared low label at its vertex.
    \item The two main high labels on an edge, together with the low label of that edge.
  \end{itemize}

  All labels occur in the same perturbation~\labelcref{eq:trial-metrics}. To apply \cref{item:comparison-cubic} of \cref{prop:comparison} to a selected triple $J$, we must separate it from every other triple $J'$ with $s_{J'}\le s_J$. We arrange that the minimum of $\calU$ over the intervals of $J$ exceeds the maximum over the intervals of each such $J'$. We can then place $q_*^2/4$ in the gap.

  Assign distinct positive integers $T_j$ to the high labels so that the sums $T_j+T_k$ are distinct for distinct unordered pairs, allowing repetitions. Powers of five suffice. In \cref{eq:annuli} we use offsets $t_j=\delta T_j$ with $\delta>0$ small. For the shared low labels we choose distinct $1<b'_i<2$ before choosing $\delta$. The edge labels will have centers $b_{ij}+O(\alpha)$ and widths equal to a small fixed multiple of $\alpha^2$.

  Two high frequencies $q_1,q_2$ and one low frequency $l$ are the side lengths of an acute triangle, since $\abs{q_1^2-q_2^2}<l^2$ and $l^2<q_1^2+q_2^2$ for sufficiently small parameters. At $q_j=1+t_j\alpha^2$ and $l=b'\alpha$, its squared circumradius satisfies
  \begin{equation}\label{eq:circumradius}
    U=\frac{1}{4}+\alpha^2\left(\frac{t_1+t_2}{4}+\frac{(b')^2}{16}
    +\frac{(t_1-t_2)^2}{4(b')^2}\right)+O(\alpha^4).
  \end{equation}
  Indeed, the squared height over the side of length $l$ is $(q_1^2+q_2^2)/2-l^2/4-(q_1^2-q_2^2)^2/(4l^2)$, and $U$ is $q_1^2q_2^2$ divided by four times that squared height. For $l$ near any of the finitely many positive edge lengths, $U$ at $q_1=q_2=1$ is $1/(4-l^2)$. The partial derivatives in $q_1$ and $q_2$ there are equal and strictly positive.

  Thus $U$ increases first with the center of the low label and then, for each low label, with $T_j+T_k$. In \cref{eq:circumradius} we can take $\delta$ so small that the quadratic term in the offsets cannot reverse any of the strict inequalities given by the linear term for fixed $b'$. We then choose $w$, $u$, and the constants in the edge widths sufficiently small that the separations hold throughout all the intervals with buffers. The separations are at least $c_0\alpha^2$ for some $c_0>0$. By taking $\delta$ small enough at the outset, we can also ensure that the smallest $U$ exceeds one quarter of the square of the largest endpoint of a high label by at least $c_0\alpha^2$, decreasing $c_0$ if necessary. These choices work uniformly for the indicated shifts of the edge centers.

  The exponents $s_J$ of these triples have the same ordering. Indeed, the sum of the two high centers is $2+O(\alpha^2)$, whereas distinct low centers are separated by at least a constant times $\alpha$. For a fixed low center the sum of the high centers decides both orders. For three high labels $s_J$ is close to three and exceeds all the selected exponents. For a triple with at most one high label, the two smaller lengths are bounded by $.65$. By monotonicity of $\calU$ we may replace them by $.65$ and the largest length by the largest endpoint of a high label. The resulting triangle is obtuse, so its largest side is a diameter of the smallest enclosing disk. Thus the value of $\calU$ for such a triple is strictly below the value of $U$ for every selected triple.

  For each selected triple $J$, take the test~\labelcref{eq:local-test} with $\chi$ supported a small multiple of $\alpha^2$ below the value of $U$ at the centers of its labels, above the maximum of $\calU$ over the labels of each competing triple $J'$, and above one quarter of the square of every label endpoint. Shrinking the widths first if needed, we have $\phi''(U)=2$ and $\phi'(U)=O(\alpha^2)$ throughout the selected triple. The remaining terms inside the parentheses in \cref{eq:cubic-multiplier} are of smaller order.

  For a shared low label, the height formula gives $B_\triangle/\alpha=\pointnorm{z}/\alpha+o(1)$, where $z$ is the low-frequency vector. Multiplying \cref{eq:cubic-multiplier} by $\alpha$ therefore gives a multiplier of the form used in \cref{eq:pair-cubic}, with limiting function a positive constant times $1/(\pointnorm{z}/\alpha)$, independent of the high offset. For an edge triple the unscaled multiplier is positive and bounded above and below by fixed positive constants. Thus the cubic comparisons of \cref{prop:comparison} apply simultaneously to all the selected triples.

\subsection{Choosing the trial functions}\label{sec:trial-fields}

  At each vertex choose a maximizing pair $(f,g_1)$ in the Fourier variables of \cref{eq:pair-cubic} for the main high label and the shared low label. By \cref{prop:concentration}, we may take $f$ and $g_1$ themselves to be nonnegative. By \cref{prop:angular-concentration}, we can pass to a common subsequence as $\alpha\to0$ and rotate each pair so that the line of concentration is spanned by the prescribed $v_i$. For the additional high labels, translate the high-frequency Fourier profiles as in the proof of that lemma. Their values against the same low-frequency input are $L_{t'}(1-o(1))$ for the respective offsets $t'$.

  We can now specify the low label on each edge $ij$. Choose unit representatives with $\pointnorm{v_i-v_j}=b_{ij}$ separately for each edge. For sufficiently large fixed $R$, the main high-frequency inputs at $i$ and $j$ have a fixed positive fraction of their squared norms on the caps of radius $R\alpha$ about $v_i$ and $-v_j$, respectively, by conjugate symmetry and concentration. By \cref{prop:angular-concentration}, their $L^\infty$ norms are at most $C/\sqrt{V_\alpha}$, so each has $L^1$ norm at least $c\sqrt{V_\alpha}$ on the corresponding cap.

  For a pair of arguments in these caps, the length of their sum is $b_{ij}+O(\alpha)$. Cover this range by at most $C/\alpha$ intervals of the assigned width. For at least one interval, the integral of the product of the two transforms over pairs with sum of length in the interval is at least $cV_\alpha\alpha$. Use this interval as the edge label and take the Fourier transform for that label to be the normalized indicator of its annulus. Its value there is comparable to $1/\alpha$. By nonnegativity and the lower bound on the multiplier, the Euclidean cubic for the edge triple is at least $cV_\alpha$. The edge choices do not affect the maximizations with the shared low labels.

  Place the inverse Fourier transforms of all the chosen frequency profiles at $x$ in a common orthonormal normal chart by \cref{eq:placed-profile}. Project them to their exact spectral intervals and normalize. This preserves the strong rescaled limits at fixed $\alpha$.

  We modify the function for each additional high label. From now on, $t$ denotes the propagation time associated with this label. In place of the unit function $u_h$ just constructed, we use in \cref{eq:trial-metrics} the linear combination
  \begin{equation}\label{eq:three-translates}
    V_t=\sum_{j=-1}^1 p_j U_{jt}^g u_h,\qquad
    p_0=1,\quad p_1=p_{-1}=\sqrt{7}/8.
  \end{equation}
  The function $V_t$ is real by conjugate symmetry and has frequencies in the same interval. Choose a smooth cutoff $\zeta$ equal to one on this interval and supported in a slightly larger positive interval. Then $U_s^g u_h=U_s^g\zeta(Q_g)u_h$. For $s=\pm t$, the kernel of $U_s^g\zeta(Q_g)$ is $O(h^N)$ for every $N$ away from distance $\abs{s}$ by \cref{sec:half-wave}. Since $u_h$ is concentrated at $x$ on the scale $h$, both translated terms have norm $o(1)$ on each ball of radius $Rh$ about $x$ for fixed $R$.

  The shared low-frequency input has a strong profile. By the Hilbert--Schmidt argument in the proof of \cref{prop:concentration}, the replacement of $u_h$ by $V_t$ therefore leaves the limiting local cubic unchanged. The propagation measurements involve all three terms. The coefficient $\sqrt{7}/8$ will cancel a fourth-order curvature term in \cref{sec:reading-curvature}.

\subsection{The recovered point and lines}\label{sec:recovered-lines}

  For each additional high label associated with time $t$, we prescribe \cref{eq:propagation} at all times $kt$ with $1\le k\le N=\lceil\abs{\log t}^2\rceil$. These are finitely many measurements of the same function. We take $t$ small enough that $2(N+1)t$ lies in the common short time interval, as in \cref{sec:three-translates}.

  With $\alpha$ and the time list fixed, apply \cref{prop:comparison} and pass to a common subsequence as $h\to0$. We call the resulting functions on $Y$ the \emph{recovered functions}. At each vertex, the bounds~\labelcref{eq:norms-localization,eq:cubic-inequality} and \cref{prop:concentration} show that the two recovered functions of the main pair have strong rescaled profiles about the same sequence of centers on $Y$. This sequence may depend on the vertex. The two profiles form an exact Euclidean maximizing pair.

  The bounds~\labelcref{eq:cubic-inequality} for the edge triples force the centers of all main pairs to be within $O_\alpha(h)$ of one another. Otherwise, along a subsequence the rescaled distance between the centers for the two vertices of some edge would tend to infinity. By the displacement decay in \cref{eq:cubic-kernel}, the two concentrated high-frequency functions would give a vanishing cubic even against a bounded low-frequency function, contradicting the positive lower bound. By connectedness and passage to a further subsequence, all centers converge to a single point $y_\alpha$.

  We may now use common chart centers and frames for all profiles. Indeed, Taylor expansion of the transition maps between the normal charts on bounded rescaled regions and approximation in norm show that the separate rescalings differ in the limit by translations and orthogonal frame changes. Translations multiply Fourier transforms by phases.

  Next let $\alpha\to0$ along the sequence chosen above. Apply \cref{prop:angular-concentration} to the recovered pairs and pass to limits of points and lines in local orthonormal frames. We claim that the limiting lines realize the prescribed chord distances. If this fails on an edge, take sufficiently small fixed angular neighborhoods of its two limiting lines. For small $\alpha$, no pair of high-frequency vectors from these neighborhoods can have sum of length in the edge interval.

  The low-frequency profile for this edge in the common chart has norm at most one and Fourier support in the corresponding annulus, even if it is only a weak limit. The cubic converges to the corresponding Euclidean form by strong convergence of the two high-frequency profiles. The contribution with either high-frequency vector outside its angular neighborhood is smaller than every power of $\alpha$ by \cref{prop:angular-concentration}, since the trilinear integral is bounded uniformly for a bounded multiplier by the Cauchy--Schwarz inequality and the bounded momentum support. This contradicts the lower bound $cV_\alpha=c\alpha^{n+1}$ and \cref{eq:cubic-inequality}. Thus at one point $y\in Y$ the limiting lines, represented by unit vectors $\bar{v}_i$, have all the required edge distances for this finite graph.

  Fix an additional high label at vertex $i$ and write $W$ for the recovered function of this label. At fixed $\alpha$ take a weak profile $F_\alpha$ of $W$ about the centers of its shared low-frequency input. By \cref{eq:cubic-inequality} and \cref{prop:concentration}, the value of the rescaled cubic against the strong low-frequency profile is at least $L_{t'}(1-o(1))$ as $\alpha\to0$, where $t'$ is the offset of the label. The low-frequency profile belongs to an exact maximizing pair for the main label. By \cref{prop:angular-concentration}, there are pairs of opposite caps $A_\alpha$ shrinking to the line of $\bar{v}_i$ such that
  \begin{equation*}
    \int_{A_\alpha}\abs{\widehat{F}_\alpha(\xi)}^2\,d\bar{\xi}
    \ge 1-o(1).
  \end{equation*}
  This is an absolute lower bound. The full squared norm of $F_\alpha$ may exceed one. It follows that there is a real unit function $e_h$ with frequencies in the additional label, concentrated on the scale $h$ at fixed $\alpha$, such that
  \begin{equation}\label{eq:central-component}
    \liminf_{\alpha\to0}\liminf_{h\to0}
    \re\inner{W}{e_h}\ge 1.
  \end{equation}
  To construct $e_h$, normalize $\mathbf{1}_{A_\alpha}\widehat{F}_\alpha$ to unit norm and take its inverse Fourier transform, which is real by conjugate symmetry. Place it at the centers used for $F_\alpha$ by \cref{eq:placed-profile}, project to the exact interval, and normalize again. By the approximation argument in \cref{sec:splitting}, the projection preserves the strong profile. Thus at fixed $\alpha$ the pairing with $W$ tends to $\norm{\mathbf{1}_{A_\alpha}\widehat{F}_\alpha}_2$, which gives \cref{eq:central-component}.

  In the successive limits, $u_h$ and $e_h$ each have a fixed limiting base point and frequency line, with frequencies tending to one. In each case the two orientations have equal mass by conjugate symmetry. The main high-frequency functions already have these properties, with norms tending to one on both manifolds. By displacement decay and norm approximation, the pairing of a compact symbol with a strong profile converges to its Euclidean Fourier pairing with the symbol frozen at the center. Applying \cref{eq:curvature-inequality} to the main high-frequency functions therefore gives
  \begin{equation}\label{eq:marked-curvature}
    C_b(y,\bar{v}_i)\le C_g(x,v_i).
  \end{equation}
  Here we identify vectors and covectors by the metric in \cref{eq:segment-symbols}. The point $y$ and the lines may depend on the finite graph and the time list, but the same lines work for every time on the list. We continue the proof in \cref{sec:curvature}.
\end{stepproof}

\section{Matching curvature tensors}\label{sec:curvature}

We complete the proof of \cref{prop:pointwise-matching}. For each additional high-frequency label, \cref{eq:central-component} gives a lower bound for the component of the recovered function $W$ along the unit function $e_h$. This constraint leaves the rest of $W$ undetermined. We combine the wave measurements into a positive quadratic form on $L^2$ for which the prescribed linear combination of three translates of $e_h$ is nearly minimizing under this constraint. This gives an inequality for each marked line. In \cref{sec:one-identification,sec:reading-curvature} we pass to all directions and recover the tensor identities~\labelcref{eq:matching}.

For a unit tangent vector $z=(x,v)$ on either manifold, let $\gamma_z$ be the geodesic with initial data $z$, parametrized by signed arclength. Along this geodesic set
\begin{align*}
  R_z(s)&=\Riem(\,\cdot\,,\dot{\gamma}_z(s))\dot{\gamma}_z(s)
  \bigr|_{\dot{\gamma}_z(s)^\perp},\\
  r_z(s)&=\trace R_z(s),\qquad C_z(s)=S(\gamma_z(s))-r_z(s).
\end{align*}
Choose a parallel orthonormal frame normal to the geodesic. Our curvature convention is that the Jacobi equation in this frame is $J''+R_z J=0$. Let $J_z(s,u)$ be the matrix solution evaluated at $u$ with initial value zero and initial derivative $\mathrm{Id}$ at $s$. The weight in \cref{eq:segment-symbols} for the segment from $\gamma_z(s)$ to $\gamma_z(u)$ is
\begin{equation}\label{eq:jacobi-weight}
  a_z(s,u)=\det\!\left(\frac{J_z(s,u)}{u-s}\right)^{-1/2},
  \qquad a_z(s,s)=1.
\end{equation}
Indeed, the matrix $J_z(s,u)/(u-s)$ represents the differential of the exponential map in the normal directions. Its determinant is positive for the short segments under consideration. The Wronskian of the solutions from the two ends gives $J_z(s,u)=-J_z(u,s)^{\mathsf{T}}$, so the weight is symmetric.

\subsection{An inequality for three translates}\label{sec:three-translates}

At each vertex of the finite graph in \cref{sec:marking} we compare $z=(x,v_i)$ and $\bar{z}=(y,\bar{v}_i)$. Extend the sequence $p$ of \cref{eq:three-translates} by zero and denote its trigonometric polynomial by the same letter. The polynomial and the Fourier coefficients $d_k$ of its reciprocal are
\begin{equation*}
  p(\theta)=1+\frac{\sqrt{7}}{4}\cos\theta>0,\qquad
  d_k=\frac{4}{3}(-1/\sqrt{7})^{\abs{k}}.
\end{equation*}
The formula for $d_k$ holds since the convolution of the sequences $d$ and $p$ is $e_0$, the unit sequence at index zero. For a time $t$ on the list, let $N=\lceil\abs{\log t}^2\rceil$ as in \cref{sec:recovered-lines} and put
\begin{equation*}
  w_k=\frac{d_k}{1+r_z(0)(kt)^2/12}\quad(\abs{k}\le N),
  \qquad w_k=0\quad(\abs{k}>N).
\end{equation*}
We use the value $r_z(0)$ on $X$ for both metrics. The denominator cancels the second-order term of \cref{eq:jacobi-weight} along the geodesic on $X$.

To explain the choice of the reciprocal, first omit the curvature correction and truncation. On real $\ell^2(\Z)$ consider the operator with matrix $T_0(i,j)=d_{i-j}$. Fourier series give $T_0\ge(\max p)^{-1}\mathrm{Id}$ and $T_0p=e_0$. For any sequence $u$ with $u_0\ge1$,
\begin{equation*}
  u^{\mathsf{T}}T_0u-p^{\mathsf{T}}T_0p
  =2(u_0-1)+(u-p)^{\mathsf{T}}T_0(u-p)\ge0.
\end{equation*}
Thus $p$ minimizes the quadratic form under the single constraint $u_0\ge1$. If we replace $T_0$ by a uniformly positive self-adjoint operator $T$, completing the square shows that the form can fall below its value at $p$ by at most a constant times $\norm{Tp-e_0}_{\ell^2}^2$. We apply this argument in $L^2$, where \cref{eq:central-component} plays the role of the constraint on $u_0$.

Put $C_*=C_z(0)$. For each of the two values $\lambda=0,t$, define
\begin{align*}
  T_z(i,j)&=w_{i-j}a_z(it,jt)
  +\lambda\delta_{ij}\bigl(C_z(it)-C_*\bigr),\\
  Q_z&=p^{\mathsf{T}}T_z p,\qquad E_z=\norm{T_z p-e_0}_{\ell^2}.
\end{align*}
Define $T_{\bar{z}}$, $Q_{\bar{z}}$, and $E_{\bar{z}}$ in the same way, keeping $C_*$ and the coefficients $w_k$ fixed. Only indices from $-N-1$ to $N+1$ are needed. Choose $t_0>0$ so small that $2(N+1)t$ lies in the common short time interval whenever $0<t<t_0$. This is possible since $t(1+\abs{\log t}^2)\to0$. For each $t$ on the list, we prescribed \cref{eq:propagation} for all times $kt$, $1\le k\le N$, on the additional labels for $t$ before applying \cref{prop:comparison} in \cref{sec:recovered-lines}. Thus all these comparisons use the same functions.

\begin{lemma}\label{prop:three-translates}
  Let $K_0=2\max_\theta p(\theta)$. For each vertex, each time $t$ on the list, and $\lambda\in\{0,t\}$, we have
  \begin{equation}\label{eq:translates-inequality}
    Q_{\bar{z}}\le Q_z+K_0 E_{\bar{z}}^2.
  \end{equation}
\end{lemma}

\begin{proof}
  \emph{The positive quadratic form.} Fix a smooth frequency cutoff $\chi$ equal to one near frequency one and supported in $\ointerval{.8}{1.2}$. Write $\re_{\mathrm{op}}A=(A+A^*)/2$. For both $g$ and $\beta$ define the operator
  \begin{equation}\label{eq:positive-operator}
    \begin{split}
      \calT={}&\sum_k w_k U_{kt}
      +\re_{\mathrm{op}}\sum_k w_k U_{kt}
      \Op_h(\chi(a_{kt}-1))\\
      &+\lambda\bigl(\re_{\mathrm{op}}
      \Op_h(\chi C)-C_*\mathrm{Id}\bigr).
    \end{split}
  \end{equation}
  The first term in \cref{eq:positive-operator} differs in operator norm from $1/p(t\sqrt{\Delta})$ by $O(t^2)$, since the $d_k$ decay exponentially. The second term is $O(t^2)$ by unitarity, the same summability, and the bound $a_s-1=O(s^2)$ in fixed symbol norms from \cref{eq:jacobi-weight}. The last term is $O(\lambda)$. Since $1/p\ge 2/K_0$, it follows that $\calT\ge K_0^{-1}\mathrm{Id}$ on all of $L^2$ for sufficiently small $t$ and then sufficiently small $h$ along the sequence in \cref{prop:comparison}. We may decrease $t_0$ using only the two limiting metrics. The bound is independent of the number and spacing of the labels.

  Let $V_t$ and $W$ be the functions in \cref{eq:three-translates,eq:central-component}. By \cref{eq:norms-localization,eq:propagation,eq:curvature-inequality},
  \begin{equation*}
    \limsup_{\alpha\to0}\limsup_{h\to0}
    \bigl(\inner{W}{\calT_\beta W}-
    \inner{V_t}{\calT_g V_t}\bigr)\le0.
  \end{equation*}
  Indeed, for $k\ne0$ we use the real parts in \cref{eq:propagation} and the adjoint relation for opposite times proved below. We may enlarge the cutoffs to $\chi$ by \cref{eq:norms-localization} and the operator norm bounds. The terms with $k=0$ and the constant terms are controlled by the norm identity. For the symbol $C$ we use \cref{eq:curvature-inequality} with $\delta\to0$ as $\alpha\to0$, recalling that $\lambda\ge0$. Both choices of $\lambda$ use the same functions.

  \emph{Transport of the translates.} Set $P_h=\sum_{j=-1}^1 p_j U_{jt}^\beta e_h$. We claim that in the successive limits $h\to0$ and $\alpha\to0$,
  \begin{equation}\label{eq:translate-limits}
    \begin{array}{ll}
      \inner{V_t}{\calT_g V_t}\longrightarrow Q_z,
      &\inner{P_h}{\calT_\beta P_h}\longrightarrow Q_{\bar{z}},\\
      \inner{P_h}{e_h}\longrightarrow1,
      &\norm{\calT_\beta P_h-e_h}^2\longrightarrow E_{\bar{z}}^2.
    \end{array}
  \end{equation}
  Let $G^s$ be the geodesic flow on nonzero cotangent vectors, parametrized by arclength and preserving the covector length. For compactly supported symbols $A$ on a buffered positive frequency band we have
  \begin{equation}\label{eq:transport}
    U_s^*\Op_h(A)U_s
    =\Op_h(A\circ G^s)+O(h).
  \end{equation}
  Indeed, in $U_s=e^{-isQ/h}$ we may replace $Q$ by a smooth compactly supported function of $P$ equal to the square root on a larger annulus. The two groups agree on the band. By the product formula in \cref{sec:plane-waves}, the commutator with a symbol is $h/i$ times the Poisson bracket at principal order, with remainder $O(h^2)$. In the derivative of $U_\sigma^*\Op_h(A\circ G^{s-\sigma})U_\sigma$ the terms of order zero cancel. Integration in $\sigma$ and unitarity give \cref{eq:transport}. Transport preserves the length cutoff. In particular, by symmetry in \cref{eq:jacobi-weight}, the adjoint of the weighted positive-time measurement is the negative-time measurement up to $O(h)$.

  We now use \cref{eq:transport} to move the symbols back to the untranslated function, which is $u_h$ on $X$ and $e_h$ on $Y$. Fix one orientation of its limiting frequency line. Acting on the translate of index $j$ by $U_{kt}$ with weight $a_{kt}$ gives the translate of index $i=j+k$ with weight $a_z(jt,it)$, or the corresponding weight for $\bar{z}$. The adjoint term gives the same weight. The diagonal contributes $\lambda(C_z(jt)-C_*)$.

  Distinct translates are asymptotically orthogonal. Indeed, after \cref{eq:transport} their inner product involves a single nonzero short translation of a function concentrated on the scale $h$. By \cref{sec:half-wave}, the translated function has negligible norm near the original center. Operators with compact symbols preserve concentration about that point by the decay of their kernels in the displacement.

  For a fixed index $i$, we add the symbols before squaring. Their pairings with the untranslated function are given by the Fourier integrals with symbols frozen at the center, as after \cref{eq:central-component}. The coefficients are precisely those of $T_zp$ and $T_{\bar{z}}p$. Reversing the orientation of the line replaces each geodesic time by its negative. Since $p_j=p_{-j}$ and $w_k=w_{-k}$, this amounts to reversing the indices and leaves $Q_z$, $Q_{\bar{z}}$, and $E_{\bar{z}}$ unchanged. This proves \cref{eq:translate-limits}.

  \emph{The lower bound.} Expanding about $P_h$, using $\calT_\beta\ge K_0^{-1}\mathrm{Id}$, and completing the square, we obtain
  \begin{align*}
    \inner{W}{\calT_\beta W}
    \ge{}&\inner{P_h}{\calT_\beta P_h}
    +2\re\inner{W-P_h}{e_h}\\
    &-K_0\norm{\calT_\beta P_h-e_h}^2.
  \end{align*}
  By \cref{eq:central-component,eq:translate-limits}, the middle term on the right has nonnegative lower limit. Combining this lower bound with the upper bound for $\inner{W}{\calT_\beta W}$ obtained above gives \cref{eq:translates-inequality}. The fact that the error is quadratic in $E_{\bar{z}}$ will be essential in the fourth-order comparison.
\end{proof}

\subsection{One identification for all directions}\label{sec:one-identification}

\begin{proof}[Proof of \cref{prop:pointwise-matching}, continued]
  We exhaust the graph of \cref{sec:identifying-lines} by an increasing sequence of finite connected subgraphs. At the $j$th stage take the first $j$ terms of a fixed sequence of times $t\downarrow0$ in $\ointerval{0}{t_0}$. By \cref{sec:recovered-lines} and \cref{prop:three-translates}, we have a point $y\in Y$ and lines at $y$ realizing the edge distances in this subgraph and satisfying \cref{eq:marked-curvature,eq:translates-inequality} at every vertex for the chosen times and both values of $\lambda$.

  A line together with its base point belongs to the compact space of unit tangent vectors of $Y$ modulo reversal. The conditions that the base points agree, that the edge distances have their prescribed values, and that the inequalities hold are closed. For \cref{eq:translates-inequality} this follows from reversal invariance and the fixed matrix size at each fixed time. We may therefore extract a diagonal subsequence converging at every vertex. Each fixed condition involves only finitely many vertices and holds eventually, so it passes to the limit.

  We have thus realized the entire graph at a single point $y$. By \cref{sec:identifying-lines}, one linear isometry $O\colon T_xX\to T_yY$ carries all the prescribed lines to the corresponding lines at $y$. By density and continuity, the inequalities hold in every direction along the time sequence. Only points and lines enter this compactness argument. The functions and spectral tests may depend on the finite subgraph and the time list.

\subsection{Reading curvature from the inequalities}\label{sec:reading-curvature}

  Fix a unit vector $v\in T_xX$ and set $z=(x,v)$ and $\bar{z}=(y,Ov)$, keeping $y$ and $O$ fixed. We first use the second-order terms of \cref{eq:translates-inequality} with $\lambda=0$ to compare the Ricci tensors. Once these tensors agree, we can use the fourth-order terms to compare the quartic forms $B_g$ and $B_b$.

  Recall that for a unit vector $v$ we have
  \begin{equation*}
    B_g(v)=r_z''(0)=(\nabla^2_{v,v}\Ric_g)(v,v)
  \end{equation*}
  and that $B_g$ extends by homogeneity to a quartic form. In this calculation only, $\Delta$ denotes the value on $Y$ minus the value on $X$ at the indicated directions. Suppressing the subscript $z$ and differentiating the Jacobi equation successively, we obtain
  \begin{equation*}
    \frac{J(s,s+u)}{u}=\mathrm{Id}-\frac{u^2}{6} R(s)-\frac{u^3}{12}R'(s)
    +u^4\left(\frac{R(s)^2}{120}-\frac{R''(s)}{40}\right)+O(u^5).
  \end{equation*}
  To compute \cref{eq:jacobi-weight}, we take the trace of the matrix logarithm, multiply by $-1/2$, and exponentiate. With $k=i-j$ and $l=i+j$, expanding also the starting point about zero gives
  \begin{equation}\label{eq:weight-expansion}
    \begin{split}
      a_z(it,jt)={}&1+\frac{r k^2}{12}t^2+\frac{r' l k^2}{24}t^3\\
      &+\left[r''\left(\frac{l^2k^2}{96}+\frac{k^4}{480}\right)
        +\left(\frac{\trace(R^2)}{360}
      +\frac{r^2}{288}\right)k^4\right]t^4\\
      &+O\!\left((\abs{i}+\abs{j})^5t^5\right)
    \end{split}
  \end{equation}
  with all coefficients evaluated at zero. For example, before expanding the starting point, the coefficient of $r''(s)$ at order four is $1/80$.

  For $i,j\in\{-1,0,1\}$ put $A_{ij}=p_i d_{i-j}p_j$. Only pairs with distinct indices contribute to the difference of the weights. The four ordered pairs involving zero and one nonzero entry have total weight $-2/3$, with $k^2=l^2=1$. The two ordered pairs of opposite nonzero entries have total weight $1/24$, with $k^2=4$ and $l=0$. Hence
  \begin{equation*}
    \sum A_{ij} k^2=-1/2,\qquad \sum A_{ij} k^2l^2=-2/3,\qquad
    \sum A_{ij} k^4=0.
  \end{equation*}
  The vanishing fourth moment explains the choice of coefficient in \cref{eq:three-translates}. It cancels the terms involving $\trace(R^2)$ and $r^2$ in \cref{eq:weight-expansion}, as well as the additional fourth-order term from the denominator in $w_k$. For $\lambda=0$ we obtain
  \begin{equation}\label{eq:quadratic-difference}
    \begin{split}
      Q_{\bar{z}}-Q_z
      &=-\frac{\Delta r}{24}t^2-\frac{\Delta B(v)}{144}t^4+O(t^6),\\
      E_{\bar{z}}&\le C_0\bigl(\abs{\Delta r}t^2+t^3\bigr).
    \end{split}
  \end{equation}
  To obtain the first remainder, expand one order further by smoothness. The odd terms through order five vanish in $Q$ by simultaneous reversal of the indices. For the second estimate, the constant term of $T_{\bar{z}}p$ is the convolution of $d$ and $p$ up to truncation, and the denominator in $w_k$ cancels the part of the second-order term involving $r_z(0)$. Thus the remaining second-order term is proportional to $\Delta r$. Exponential decay of $d_k$ bounds the sums with any fixed polynomial weights in the indices. With our choice of $N$, the truncation errors in these sums and in the vector norm are smaller than any power of $t$. All constants are uniform on the two unit tangent bundles.

\subsubsection*{Equality of the Ricci tensors.}
  Take $\lambda=0$ in \cref{eq:translates-inequality}. Since $E_{\bar{z}}^2=O(t^4)$, dividing by $t^2$ and passing to the limit gives $\Delta r(v)\ge0$ for every $v$. Averaging over the unit sphere gives $\Delta S/n\ge0$. On the other hand, averaging \cref{eq:marked-curvature} gives $(1-1/n)\Delta S\le0$. Thus $\Delta S=0$. The difference of the two Ricci tensors is positive semidefinite and has trace zero, so it vanishes.

\subsubsection*{Two inequalities for derivatives.}
  With equality of the Ricci tensors, \cref{eq:quadratic-difference} gives $E_{\bar{z}}^2=O(t^6)$, still with $\lambda=0$. Dividing by $t^4$ and passing to the limit gives $\Delta B(v)\ge0$ for every $v$.

  Next take $\lambda=t$. The values $C_z(0)$ and $C_{\bar{z}}(0)$ now agree, so the additional diagonal entries at the three indices of $p$ are $t\,O(t)$ on both sides. Consequently $E_{\bar{z}}^2=O(t^4)$. The diagonal contribution to $Q_{\bar{z}}-Q_z$ is
  \begin{equation*}
    t\sum_j p_j^2\Delta C(jt)
    =\frac{t^3}{2}\sum_j j^2p_j^2\Delta C''(0)+O(t^5),
    \qquad \sum_j j^2p_j^2=7/32.
  \end{equation*}
  The remaining difference is $O(t^4)$ by \cref{eq:quadratic-difference}. Subtracting $Q_z$ from both sides of \cref{eq:translates-inequality}, dividing by $t^3$, and passing to the limit gives $\Delta C''(0)\le0$.

\subsubsection*{Averaging a second time.}
  On the unit sphere of directions, $C''(0)=\nabla^2S(v,v)-B(v)$. The spherical averages of $\Delta B$ and $\Delta C''$ are
  \begin{equation*}
    \frac{2}{n(n+2)}\Delta\trace\nabla^2S,\qquad
    \frac{1}{n+2}\Delta\trace\nabla^2S,
  \end{equation*}
  respectively. Indeed, by rotational symmetry and double trace, each of the three pairings in the fourth spherical moment has coefficient $1/(n(n+2))$. For $\nabla_i\nabla_j\Ric_{kl}$, the pairing of $i$ with $j$ gives the trace of the scalar curvature Hessian. Each of the other pairings gives half this trace by the contracted Bianchi identity, without commuting derivatives. This yields the first average. Subtracting it from the average of the difference of the Hessians gives the second.

  The first average is nonnegative and the second is nonpositive. Since both are positive multiples of the same difference, they vanish. Neither integrand changes sign, so continuity gives equality in every direction. We obtain equality of $B$ on the unit sphere and hence everywhere by homogeneity. Since $C''(0)=\nabla^2S(v,v)-B(v)$, polarization now gives equality of the scalar curvature Hessians. Together with equality of the Ricci tensors this proves \cref{eq:matching}. The point $x$ was arbitrary, and the neighborhood hypothesis~\labelcref{eq:neighborhood} keeps $b$ fixed as $x$ varies.
\end{proof}

\section{From pointwise matching to global isometry}\label{sec:global-isometry}

In this \namecref{sec:global-isometry} we prove \cref{prop:isometry-criterion}. Fix a conformal class $[g_0]$ on $X$. We construct three residual sets of metrics in this class, one in each subsection. Let $g$ belong to their intersection. Suppose that $(Y,b)$ has the same volume as $(X,g)$ and that for every $x\in X$ there are $y\in Y$ and a linear isometry $O\colon T_xX\to T_yY$ satisfying \cref{eq:matching}. We impose no genericity condition on $b$.

For metrics in the first set, we can choose $y=F(x)$ and $O$ smoothly on open patches whose union is dense in $X$. For metrics in the second set, we show that $dF$ is a scalar multiple of $O$. We then show that each $F$ is a local isometry. For metrics in the third set, an embedding of $X$ in a Euclidean space gives a single map in the reverse direction, from $Y$ to $X$.

\subsection{Local branches}\label{sec:local-branches}

\begin{stepproof}[Proof of \cref{prop:isometry-criterion}, first part]
  Let $\Lambda_g\colon X\to\R^n$ send a point to the ordered eigenvalues of its Ricci endomorphism. Define $\Lambda_b\colon Y\to\R^n$ in the same way. Fix a countable dense set of points of $X$. At each of these points require that the Ricci eigenvalues be simple, that $d\Lambda_g$ be invertible, and that the restriction of $\nabla^2 S_g$ to $\ker dS_g$ not be proportional to the restricted metric. Since $S_g$ is the sum of the eigenvalues, invertibility implies $dS_g\ne0$. All three conditions then hold on a dense open subset of $X$.

  We show that at each fixed point these conditions define an open dense subset of $[g_0]$. Openness follows by continuity on the simple eigenvalue locus. For density, consider changes $e^{2u}g$ with $u$ and its first derivatives zero at the point. In orthonormal coordinates the change in the Ricci tensor due to the second derivatives of $u$ is
  \begin{equation*}
    -(n-2)u_{ij}-\delta_{ij}\sum_a u_{aa},
  \end{equation*}
  by the conformal change of connection. Since $n\ge3$, this linear map is onto the space of symmetric matrices. Thus we can arrange for the eigenvalues to be simple.

  Choose an orthonormal eigenframe. The third derivatives of $u$ vary the $k$th coordinate derivatives of the eigenvalues by the same map restricted to diagonal entries. For fixed $k$ it sends $(u_{iik})_{i=1}^n$ to $(-(n-2)u_{iik}-\sum_a u_{aak})_{i=1}^n$. It acts by $-(n-2)$ on vectors of sum zero and by $-2(n-1)$ on constant vectors, so it is invertible. The $n^2$ entries $u_{iik}$, with $1\le i,k\le n$, can be prescribed independently in a symmetric cubic. Hence an arbitrarily small perturbation makes $d\Lambda_g$ invertible.

  The contribution of the fourth derivatives of $u$ to the scalar curvature Hessian is $-2(n-1)\sum_a u_{aaij}$. This map is onto the symmetric matrices, as one sees by taking fourth powers of linear forms. Since $\dim\ker dS_g\ge2$, we can arrange the last condition by an arbitrarily small change of these derivatives. Polynomials multiplied by a smooth cutoff realize the prescribed jets. Intersecting the open dense sets over the fixed countable set of points gives the first residual set.

  On the resulting dense open part of $X$, the points $x$ for which $\Lambda_g(x)$ is a regular value of $\Lambda_b$ form a dense open subset. Indeed, $\Lambda_g$ is locally invertible there, and the critical values of $\Lambda_b$ on the simple eigenvalue locus have measure zero by Sard's theorem. For tuples with distinct entries, compactness of $Y$ allows us to work in a neighborhood in $\R^n$ whose preimage stays away from points of repeated eigenvalues. Each regular value there has only finitely many preimages, and locally all preimages are given by finitely many smooth inverse branches.

  Near each of the points $x$, composing these branches with $\Lambda_g$ gives finitely many possible local diffeomorphisms $F$ from $X$ to $Y$. For each $F$, the sign choices for the ordered orthonormal eigenframes give finitely many possible smooth orthogonal identifications $O$ over $F$. For each pair $(F,O)$ the set on which all the identities in \cref{eq:matching} hold is relatively closed. These sets cover a neighborhood of $x$ by hypothesis, so the union of their interiors is dense there. We call such an interior, with the corresponding $F$ and $O$, a \emph{matching patch}.
\end{stepproof}

\subsection{The differential on a matching patch}\label{sec:differential}

On each matching patch we have two maps from $T_xX$ to $T_{F(x)}Y$. The inverse branch of the eigenvalue tuple map gives $dF$, whereas the identification of eigenframes gives $O$. If the pullbacks by $dF$ and $O$ send a covector line to different lines, the two sides of the quartic equation $B_g=O^*B_b$ respond independently to variation in that covector direction. By differentiating the equation, we will then obtain more independent equations than there are free derivatives of the target metric.

\begin{lemma}\label{prop:differential}
  There is a residual set of metrics $g\in[g_0]$, independent of $(Y,b)$, such that on every matching patch of \cref{sec:local-branches} we have
  \begin{equation}\label{eq:differential}
    dF=c_0 O
  \end{equation}
  for a nonzero real scalar $c_0$ that may depend on the point.
\end{lemma}

\begin{proof}
  Write $g=e^{2u}g_0$. It suffices to exclude a failure of \cref{eq:differential} at each point $x$ of the countable dense set fixed in \cref{sec:local-branches}, since a failure on a matching patch would persist on an open subset. We show that such a failure constrains the derivatives of $u$ at $x$ even when $b$ varies arbitrarily.

  \emph{Choice of coordinates.} Suppose \cref{eq:differential} fails at $x$ and write $A=dF_x$. Choose a covector $\xi$ at $x$ such that, with $\theta=(A^{-1})^*\xi$, the covector $\eta=O^*\theta$ is not parallel to $\xi$. This is possible since a linear map preserving every line is scalar. Fix coordinates at $x$. Near $F(x)$ choose coordinates $y$ centered there and orthonormal at the origin such that
  \begin{equation*}
    \theta\text{ is proportional to }dy^1,\qquad
    b=(dy^1)^2+\sum_{i,j=2}^n b_{ij}\,dy^i dy^j.
  \end{equation*}
  To obtain such coordinates, take a local hypersurface with conormal $\theta$ and use signed distance along the unit normal geodesics. Their velocity stays perpendicular to the level hypersurfaces by the first variation of length. In these coordinates the target metric has $m=n(n-1)/2$ unknown coefficient functions.

  No separate variables are needed for the derivatives of $F$ and $O$. The identity $\Lambda_b\circ F=\Lambda_g$ gives $A=(d\Lambda_b)^{-1}d\Lambda_g$, and the ordered eigenframes and signs determine $O$. The derivatives of $F$ and $O$ of order $j\ge1$ therefore involve metric derivatives of order at most $j+2$. These formulas extend smoothly to jets with different eigenvalue tuples. To see this, solve formally
  \begin{equation*}
    \Lambda_b(F(x+z))=\Lambda_g(x+z)-\Lambda_g(x)+\Lambda_b(0),
    \qquad F(x)=0,
  \end{equation*}
  and identify the ordered eigenframes with the chosen signs.

  \emph{Independence of the principal symbols.} Consider the equations $B_g=O^*B_b$ and their derivatives of order $j$. They are affine in the derivatives of order $j+4$ of the $m+1$ functions $u$ and $b_{ij}$. The highest-order part uses only the fourth-order symbols of $B$, with the $j$ derivative arguments on the target side transformed by $A$. Terms involving derivatives of $O$ or higher derivatives of $F$ use only lower orders.

  First consider the undifferentiated quartic equation, so $j=0$. Evaluate the fourth-order symbols on $\xi^{\otimes4}$ and $\theta^{\otimes4}$ on the source and target sides, respectively. The $m$ columns from $b$ are independent quartics of the form
  \begin{equation}\label{eq:quartic-form}
    \eta(v)^2 D(Ov,Ov).
  \end{equation}
  Indeed, the two derivatives of the Ricci tensor give the factor $\eta(v)^2$. In the Ricci variation $D$, the second normal derivatives in the Ricci formula give a transverse block equal to the variation of the transverse metric multiplied by $-\pointnorm{\theta}^2/2$. This proves independence of the $m$ columns. The additional column from $u$ is
  \begin{equation*}
    -\xi(v)^2\bigl((n-2)\xi(v)^2+\pointnorm{\xi}^2 \pointnorm{v}^2\bigr)
  \end{equation*}
  by the conformal formula in \cref{sec:local-branches}. It is nonzero at some $v\in\ker\eta$, where all quartics of the form~\labelcref{eq:quartic-form} vanish. We can therefore select $m+1$ scalar components of the equations with invertible symbol matrix at $\xi$.

  \emph{Higher derivatives.} We now differentiate the quartic equation $j$ times. To count the independent equations at order $j+4$, freeze the lower derivatives and use a basis of $T_xX$ whose first dual covector is $\xi$, and its image by $A$ for the derivative directions on $Y$. The first dual covector there is $\theta$. These changes of basis apply only to the highest symmetric derivatives. The coefficient functions $b_{ij}$ are still those in the coordinates chosen above.

  Consider the derivatives of the selected equations corresponding to a multi-index $\gamma$ of order $j$ in this basis. The coefficient matrix on the $m+1$ derivatives of multi-index $\gamma+4e_1$ is the invertible symbol matrix just obtained. Every other derivative of order $j+4$ in these rows has fewer than $\gamma_1+4$ differentiations in direction one. Thus, in increasing order of $\gamma_1$, the selected columns form a block triangular matrix with invertible diagonal blocks. This proves independence for each $j$. Since each successive order introduces new highest derivatives, the equations through any fixed order are independent.

  \emph{Dimension count.} Let $A_L=\binom{n+L}{n}$ be the number of derivatives of a scalar function through order $L$, including its value. Take $L$ large enough that
  \begin{equation*}
    \underbrace{(m+1)A_L}_{\text{independent equations}}
    >\underbrace{m A_{L+4}}_{\text{target coefficients}}.
  \end{equation*}
  This is possible since $A_{L+4}/A_L\to1$. The target count allows for every choice of base point and coordinates of the above form. Each choice supplies a jet of the $m$ functions at the origin. No other quantity in the equations depends on the choice, apart from the finite choices of frame signs.

  Near any failure of \cref{eq:differential}, the selected equations cut out a smooth submanifold in the space of jets of order $L+4$ of the $m+1$ functions. The displayed inequality makes its dimension strictly less than $A_{L+4}$, the dimension of the jet space of $u$ alone. By second countability, countably many choices of local eigenframes and neighborhoods suffice.

  Exhaust each submanifold by compact pieces and project each piece to the jet of $u$. Its image has measure zero by Sard's theorem and is therefore nowhere dense by compactness. Avoiding one such image at the fixed point is an open dense condition on $u$, since small perturbations by polynomials times cutoffs realize arbitrarily small changes of its jet. Intersecting over the countable collection of pieces and points proves the lemma.
\end{proof}

\subsection{From patches to a global map}\label{sec:global-map}

\begin{proof}[Proof of \cref{prop:isometry-criterion}, continued]
  \emph{Local isometries.} On each matching patch, \cref{prop:differential} gives $F^*b=e^{2v}g$ with $v=\log\abs{c_0}$. By \cref{eq:matching}, we have $S_b\circ F=S_g$. Pulling back the scalar curvature Hessian by $dF=c_0O$ gives $F^*\nabla_b^2 S_b=e^{2v}\nabla_g^2 S_g$. The conformal change of connection therefore gives
  \begin{equation*}
    (1-e^{2v})\nabla^2 S_g
    =dv\otimes dS_g+dS_g\otimes dv-\inner{dv}{dS_g} g.
  \end{equation*}
  On $\ker dS_g$ the right side is a scalar multiple of the restricted metric. The condition on the Hessian in \cref{sec:local-branches} forces $v=0$ throughout the patch. Thus there are local isometries on a dense open subset of $X$.

  \emph{A generic embedding.} A point of $X$ could still have several images from different patches. To construct a single map in the reverse direction, we impose one more generic condition on $g$. We require that
  \begin{equation*}
    I_g=(S_g,\Delta_g S_g,\dots,\Delta_g^{2n}S_g)\colon
    X\longrightarrow\R^{2n+1}
  \end{equation*}
  be an embedding. At any point, the values and first derivatives of these components vary independently under conformal changes of the metric. Indeed, the principal variation of component $j$ in the derivatives of $u$ of order $2j+2$ is $2(n-1)\Delta^{j+1}u$, and at the next order its differential varies by the differential of this expression. Both maps are onto, as can be seen by taking powers of linear forms. We can therefore prescribe the variations in increasing order. At two distinct points the values can be varied independently, using functions $u$ with disjoint supports.

  We give the finite-dimensional argument for genericity. By compactness, finitely many smooth functions suffice as conformal variations to make the map to the first jet of $I_g$ at each point a submersion in the parameters. Likewise, on any compact set of pairs a fixed positive distance away from the diagonal, finitely many variations suffice for the two values. These ranks persist on smaller parameter balls.

  Apply Sard's theorem to the projections onto the parameter space from the preimages of the differential rank strata and the equal-value locus. The strata of rank less than $n$ have codimension at least $n+2$, and the equal-value locus has codimension $2n+1$. These codimensions exceed the respective domain dimensions $n$ and $2n$. Hence arbitrarily small perturbations avoid the bad ranks on $X$ and the equalities on the chosen compact set of pairs. These conditions are open by compactness. Exhaust the complement of the diagonal by countably many such compact sets and use the Baire category theorem. An injective immersion of the compact manifold $X$ is an embedding, and this condition is open. This gives the third residual set.

  \emph{The global map.} Let $Z$ be the closure in $Y$ of the union of the images of the local isometries. On each image $I_b(F(x))=I_g(x)$, since the components of $I_g$ are preserved by local isometries. As $I_g(X)$ is closed, $I_b(Z)\subset I_g(X)$. The map
  \begin{equation*}
    f=I_g^{-1}\circ I_b\colon Z\longrightarrow X
  \end{equation*}
  is therefore well-defined. It is onto since $f(Z)$ is compact and includes the dense union of the original patches. Extend $f$ smoothly to a neighborhood of $Z$ by tubular projection onto $I_g(X)$. On every image patch this extension is the local inverse of $F$. By continuity its differential is isometric at every point of $Z$. Consequently
  \begin{equation*}
    \vol(X)\le \vol(Z).
  \end{equation*}
  To see this, cover $Z$ by finitely many domains of injectivity for the extension, partition $Z$ into disjoint Borel pieces in these domains, and apply change of variables, allowing overlaps of their images.

  Since $Z$ is closed and the total volumes agree, $Z=Y$. The map $f\colon Y\to X$ is a surjective local isometry and hence a finite covering. Equality of volumes gives one sheet, so $f$ is an isometry. The intersection of the residual sets in \crefrange{sec:local-branches}{sec:global-map} depends only on the conformal class $[g_0]$, not on $(Y,b)$. This proves \cref{prop:isometry-criterion}.
\end{proof}

It remains to establish the heat bounds in \cref{prop:heat-bounds} and the simultaneous measurements in \cref{prop:comparison}, including the kernel estimates used in \mbox{\crefrange{sec:concentration}{sec:curvature}}.

\section{Local spectral traces and frequency exclusion}\label{sec:traces}

We begin the proof of \cref{prop:comparison} by studying how the choice of a spectral test restricts the momenta that contribute to a trace. We first expand the trace in the metric perturbation. For each Taylor coefficient, we then obtain an expansion in powers of $h$. The dependence on the test is given by the variance formula in \cref{prop:variance}.

In \cref{sec:measurements}, we use this formula to compute the quadratic and cubic measurements and to prove \cref{prop:heat-bounds}. We apply the resulting estimates to the unknown perturbation in \cref{sec:perturbation} and treat the wave measurements in \cref{sec:waves}.

\subsection{Background metrics and the two expansions}\label{sec:background-metrics}

Let $\beta=\beta_h$ be a background metric on either manifold and write $P=h^2\Delta_\beta$ and $Q=\sqrt{P}$. On tensor bundles we use the rough Laplacian $\nabla^*\nabla$ when indicated. Throughout \crefrange{sec:traces}{sec:waves} we assume uniform ellipticity relative to a fixed smooth metric.

In \cref{eq:trial-metrics}, the scalar parameter multiplying $V_h$ is $\tau=h^M$. Along the sequence in \cref{prop:comparison} the backgrounds converge smoothly as $M\to\infty$, which suffices for estimates of fixed order. Some errors, however, must remain small after division by $h^{3M}$. For these we need estimates of increasing order as $M$ increases. We use the bounds
\begin{equation}\label{eq:metric-bounds}
  \norm{\beta}_{C^j}\le C_{M,j}h^{-\rho(j-4)_+},
  \qquad \rho=1/4.
\end{equation}
Here $(j-4)_+=\max\{j-4,0\}$. In \cref{sec:smoothing} we obtain \cref{eq:metric-bounds} by smoothing the isospectral partner. We call an error \emph{rapid} if, for any prescribed $L$, we can bound it by $O_M(h^L)$ using finitely many of the bounds in \cref{eq:metric-bounds} and finitely many seminorms of the test. The constants may depend on $L$. For a truncated expansion we choose the truncation order after fixing $L$.

For fixed Taylor degree and fixed remainder order in $h$, we can take $\rho=0$ in \cref{eq:metric-bounds} with uniform constants along a smoothly converging sequence. The same estimates hold uniformly under just the finite set of derivative bounds used in their proofs. For tests in a fixed compact energy range, we can choose the required orders of metric derivatives independently of the values of the test seminorms. These seminorms enter the constants in the estimates. We distinguish these two uses of \cref{eq:metric-bounds} in \cref{sec:taylor}.

All coordinate estimates are made on compact subsets of charts in a fixed finite cover, with room for slightly larger cutoffs. The metrics sufficiently close to a given smooth metric admit normal balls of a common positive radius. Indeed, under uniform ellipticity and uniform $C^2$ bounds, the geodesic equation and its first variation give uniform $C^1$ control of the exponential maps for short vectors. In coordinates, the derivative with respect to the initial vector is uniformly close to the identity on sufficiently small balls. Integration along line segments gives injectivity there. We shrink the balls once more to accommodate the distance cutoffs.

\subsection{From a scalar function to a spectral test}\label{sec:spectral-tests}

For $\sigma>0$ define the fractional integral
\begin{equation*}
  I^\sigma F(x)=\frac{1}{\Gamma(\sigma)}
  \int_x^\infty(u-x)^{\sigma-1}F(u)\,du.
\end{equation*}
Recall that $\nu=n/2$. Given $\phi\in \Cc[\big]{\rinterval{0}{\infty}}$, we define the spectral test
\begin{equation}\label{eq:spectral-test}
  \calT_\phi=(4\pi)^\nu h^n\Tr F(P),
  \qquad F=I^{l-\nu}(-\partial)^l\phi,\quad l>\nu,
\end{equation}
where $l$ is an integer. Then $F$ is smooth and compactly supported on the half-line. The beta integral and integration by parts give $I^\nu F=\phi$. This choice accounts for the radial integration in the $n$ momentum variables. If $\phi$ agrees with a polynomial near infinity, we subtract the polynomial, apply \cref{eq:spectral-test} to the compactly supported part, and use linearity together with the rule
\begin{equation*}
  \calT_{x^m}=(-1)^m m!h^{2m} I_m.
\end{equation*}
For a functional of the metric, the superscript $[k]$ denotes the coefficient of $t^k$ in its Taylor expansion along $\beta+tV$, including the factorial denominator. With several arguments we use the symmetric polarization of this coefficient. In particular, the trilinear form of \cref{sec:local-cubic} is
\begin{equation}\label{eq:cubic-form}
  \calV_\phi^\beta(f_1,f_2,f_3)=
  -h^{n/2}\calT_\phi^{[3]}(f_1\beta,f_2\beta,f_3\beta).
\end{equation}

\subsection{The variance formula}\label{sec:proof-variance}

Each Taylor coefficient can be expressed in terms of cyclic products of heat operators and differential operators, as in \cref{eq:cyclic-heat-trace} below. We call the heat factors the \emph{legs} of the cycle and the differential insertions its \emph{vertices}. At each vertex the momentum changes by the sum of the momenta of the plane wave inputs there.

The next lemma shows that the test function is evaluated at a weighted variance of the successive momenta. This will give the frequency thresholds of \cref{sec:local-cubic}.

\begin{lemma}\label{prop:variance}
  Fix the Taylor degree of $\calT_\phi$ and consider inputs $e^{i x\cdot\theta_j/h}B_j(x)$ in a common chart, with bounded scaled momenta $\theta_j$ and smooth amplitudes $B_j$. Fix a vertex of the trace at $x$ and factor out the product of the exponentials at $x$. Alternatively, one may leave one input at $x$ unexpanded and transfer all derivatives from it by integration by parts. The momentum assigned to this input is then minus the sum of the others.

  The resulting Taylor coefficient is an integral in $x$ whose integrand admits a full expansion in powers of $h$. Each term depends on $\phi$ through expressions of the form
  \begin{equation}\label{eq:variance}
    \int_\Sigma A(s)\phi^{(j)}(D(s))\,ds,\qquad
    D(s)=\sum s_i\pointnorm{\kappa_i}_\beta^2-
    \pointnorm*{\sum s_i\kappa_i}_\beta^2,\quad j\ge0.
  \end{equation}
  Here $\Sigma$ is the simplex $s_i\ge0$, $\sum s_i=1$, with integration in all but the last coordinate. It may consist of a single point. Starting at the fixed vertex, the shifts $\kappa_i$ are successive partial sums of the changes $\theta_j$ in cyclic order. Consecutive changes may be grouped into one, and shifts may repeat.

  The factors $A(s)$ are polynomial in the momenta and the simplex variables, with coefficients depending smoothly on the jets of the metric and amplitudes at $x$. The coefficient of $h^l$ involves a total of $l$ spatial derivatives of the metric and the amplitudes, including cutoffs. For constant amplitudes the coefficient of $h$ vanishes in normal coordinates at $x$.

  Truncation at sufficiently high order gives a remainder of any prescribed order in $h$, also after any fixed list of differentiations of the coefficients. The constants depend on finitely many $C^k$ norms of the amplitudes being expanded. If one input is left unexpanded, the integrated error is bounded by the pointwise remainder bound times the $L^1$ norm of this input.
\end{lemma}

\begin{proof}
  We first express the Taylor coefficients in terms of heat operators. We then expand a single differentiated heat kernel and integrate in the momentum variable to obtain \cref{eq:variance}.

  \emph{Cyclic heat trace formula.} We conjugate the operators to the fixed space of half-densities, locally $L^2(dx)$. For compactly supported $F$, extend $e^x F(x)$ to a smooth compactly supported function on the line and apply Fourier inversion. It suffices to calculate for $e^{-z x}$, $\re z=1$, with polynomial bounds in $\abs{z}$, and then integrate against a rapidly decreasing scalar weight. An extension of sufficiently high finite regularity suffices for each estimate. For the exponential we have $I^\nu F=z^{-\nu}e^{-zx}$, with the branch on the right half-plane.

  Write $P_{\beta+tV}=P+\sum_{j\ge1}t^j P_j$. Each derivative in $P_j$ carries a factor $h$, and the total order, including derivatives of coefficients, is two. For $k$ insertions of positive degrees $j_1,\dots,j_k$ summing to the Taylor degree, the corresponding contribution to the unnormalized heat trace is
  \begin{equation}\label{eq:cyclic-heat-trace}
    \frac{(-z)^k}{k}\int_{\Sigma_{k-1}}
    \Tr\bigl(P_{j_1} e^{-zs_1P}\cdots
    P_{j_k}e^{-zs_kP}\bigr)\,ds.
  \end{equation}
  We sum over all such ordered compositions. To obtain \cref{eq:cyclic-heat-trace}, iterate Duhamel's formula and combine the two outer time intervals by cyclicity of the trace. Integration over their possible splittings gives a factor equal to their combined length. Averaging over cyclic permutations of the ordered list gives $1/k$, since the lengths sum to one.

  In each product at least one heat factor has time with real part at least $1/k$. It maps Sobolev spaces of negative order to spaces of positive order with trace norm bounded by a fixed power of $h^{-1}$. This follows from the spectral theorem, the min--max principle, and eigenvalue counting for a fixed smooth metric. In the spectral Sobolev norms for the background, the other heat factors are bounded at each fixed order down to time zero. Each insertion loses at most two Sobolev orders.

  These bounds justify the expansion by iteration of the heat difference identity on smooth data, leaving one heat factor for the perturbed metric in the remainder. By equivalence of the Sobolev norms, the longest heat interval in the remainder may correspond to either metric. Through any fixed Taylor degree the coefficients are bounded by a fixed power of $h^{-1}$ times a product of finitely many smooth norms of the inputs, provided the metrics satisfy the requisite finite set of bounds. The remainder satisfies the analogous estimate with the corresponding power of the norm of the change. These losses are independent of the order of the subsequent expansion in $h$. If the test seminorms at fixed orders grow as fixed powers of $h^{-1}$, we increase the losses accordingly. For polynomial tests we use the finite heat expressions derived below.

  The number of derivatives needed for the Taylor expansion can thus be fixed before choosing the accuracy in $h$. We record the bounds through degree 16 because the expansion through degree 15 in \cref{sec:taylor} requires a sixteenth derivative to estimate the remainder. Let $k\leq16$ be the number of insertions in \cref{eq:cyclic-heat-trace}. In ordinary Sobolev norms an insertion maps $H^{-2r}$ to $H^{-2r-2}$, $0\le r\le15$, with norm bounded by $C h^2$ times the product of the $C^{36}$ norms of its metric inputs. This follows by duality from the second-order differential expression, including the derivatives of its coefficients. Starting just after a longest heat interval, the remaining product maps $L^2$ to $H^{-2k}$ with norm bounded by $C h^{2k}$ times these norms. The longest heat factor maps $H^{-2k}$ to $L^2$ with trace norm bounded by
  \begin{equation*}
    C\sum_j (1+\lambda_j)^k e^{-h^2\lambda_j/k}
    \le C' h^{-n-2k},
  \end{equation*}
  where $\lambda_j$ are the unscaled eigenvalues. The powers $h^{2k}$ cancel the loss $h^{-2k}$. The factor $h^n$ in \cref{eq:spectral-test} cancels $h^{-n}$. Fourier inversion needs only the moment of order $k$ of the scalar weight, controlled by eighteen integrations by parts for all $k\le16$. The same estimates along the segment between nearby metrics bound the integral Taylor remainder. All metric bounds used in this argument are of fixed finite order.

  \emph{The differentiated heat equation.} For the expansion in $h$, we avoid composing heat kernels at times approaching zero. At positive Taylor degree, we leave one input $W$ free and first differentiate in its direction, using
  \begin{equation*}
    \partial_W\Tr e^{-zP}
    =-z\Tr\bigl((\partial_W P)e^{-zP}\bigr).
  \end{equation*}
  For the remaining inputs we introduce independent real parameters and take the mixed derivative at zero, extending by complex multilinearity to plane waves. Dividing by the factorial of the total degree gives the polarized coefficient. Thus it suffices to expand a single heat kernel and its derivatives in these parameters. At degree zero we use the heat kernel alone.

  For a subset $A$ of the plane wave inputs, write $\theta_A=\sum_{i\in A}\theta_i$ and let $P_A$ denote the corresponding mixed derivative, with $P_\emptyset=P$. For $0\le t\le1$ we seek the differentiated kernel of $e^{-ztP}$ locally in the form
  \begin{equation*}
    (2\pi h)^{-n}\int e^{i((x-y)\cdot\xi+x\cdot\theta_A)/h}
    \sum_{l\ge0} h^l u_{A,l}(t,x,\xi)\,d\xi.
  \end{equation*}
  The sum denotes an asymptotic expansion, to be truncated at a sufficiently high order. Applying $P_B$ to the plane wave for $A\setminus B$ times an amplitude gives the plane wave for $A$ times $\sum_{j=0}^2 h^j D_{A,B,j}$ acting on the amplitude. Each $D_{A,B,j}$ uses $j$ spatial derivatives distributed among its coefficients and argument, and is homogeneous of degree $2-j$ in $\xi$ and the external momenta. Indeed, each scaled derivative acts either on the plane wave or on a smooth factor. In particular, $D_{A,\emptyset,0}=p_A=\pointnorm{\xi+\theta_A}_\beta^2$.

  The heat equation gives a triangular recursion,
  \begin{equation*}
    (\partial_t+z p_A) u_{A,l}
    =-z\sum_{B\subseteq A}\ \sum_{0\le j\le\min(2,l)}^{\prime}
    D_{A,B,j} u_{A\setminus B,l-j}.
  \end{equation*}
  The prime omits the term with $B=\emptyset$ and $j=0$. The initial value of $u_{\emptyset,0}$ is one, and all other initial values vanish. Integrating with the factor $e^{-(t-t')zp_A}$ from $t'=0$ to $t'=t$ gives a finite sum of terms of the form
  \begin{equation}\label{eq:gaussian-terms}
    (zt)^j\int_\Sigma e^{-zt\sum s_i\pointnorm{\xi+\kappa_i}_\beta^2}
    p_{l,j}(x,s,\xi,\theta)\,ds,
    \qquad \deg_{\xi,\theta}p_{l,j}=2j-l.
  \end{equation}
  Here $p_{l,j}$ is homogeneous in the momenta and involves $l$ spatial derivatives. Each integration adds a time interval with the next cumulative shift, which may repeat the preceding one. A spatial derivative acting on a Gaussian contributes $z$ times the corresponding interval length and a quadratic polynomial. Upon rescaling all intervals by the total time $t$, each time integration contributes a factor $zt$ up to sign, and each differentiation of a Gaussian contributes another $zt$ and a simplex variable. Together with the degrees of the $D_{A,B,j}$, this proves \cref{eq:gaussian-terms} by induction. In the absence of plane waves the shifts vanish and there is a single Gaussian.

  \emph{Taking the trace.} At $t=1$ we include the differentiated insertion $-z\partial_W P$ if present, set $y=x$, and integrate by parts to transfer derivatives from $W$. The same degree count applies. In particular, a derivative falling on the remaining phase introduces the sum of the other momenta. The insertion closes the cycle of shifts, grouping the inputs that differentiated this insertion with the free input.

  We now complete the square in \cref{eq:gaussian-terms}. A centered Gaussian moment of degree $2q$ gives a multiple of $z^{-\nu-q}$, and odd moments vanish. Thus Fourier inversion takes $z^{j-q}z^{-\nu}e^{-zD}$ to $(-1)^{j-q}\phi^{(j-q)}(D)$. Here $j-q\ge0$ since $2q\le2j-l$. The normalization in \cref{eq:spectral-test} makes the leading unshifted term $\phi(0)\,dV_\beta$.

  \emph{Uniform remainder estimates.} Under \cref{eq:metric-bounds} and uniform bounds on the required derivatives of the expanded amplitudes, each term of the form~\labelcref{eq:gaussian-terms} multiplied by $h^l$ is bounded, after $b$ spatial and $q$ momentum derivatives, by
  \begin{equation*}
    C(1+\abs{z})^C h^{(1-\rho)l-\rho b}\langle\xi\rangle^{-l-q}
  \end{equation*}
  for $0\le t\le1$, where $\langle\xi\rangle=(1+\pointnorm{\xi}^2)^{1/2}$. For large $\xi$ the exponential decays as $e^{-ct\pointnorm{\xi}^2}$ since the shifts are bounded and the fractions sum to one. This decay absorbs powers of $t\pointnorm{\xi}^2$. At $t=1$ we obtain arbitrary additional decay.

  We use a partition of unity in the initial position $y$ with larger cutoffs in the output position. The initial data are exact, and the errors from separated cutoffs are rapid by integration by parts in momentum. After truncation before $L$, the residual in the differentiated heat equations consists of the uncanceled terms at orders $l=L,L+1$. The last differential operator has yet to be integrated in time, so the same bounds hold with momentum order $2-l$ in place of $-l$. The residual kernels and any fixed number of their derivatives are therefore $O_M(h^{(1-\rho)L-C})$ times a polynomial in $\abs{z}$, with $C$ independent of $L$ for large $L$. This loss includes derivatives of the plane wave.

  We apply Duhamel's formula with zero initial error, first for $A=\emptyset$ and then in increasing order of $\abs{A}$. Each $P_B$ in these equations loses two Sobolev orders and at most a fixed power of $h^{-1}$. Sobolev embedding gives the claimed bounds for the exact kernel errors, including the derivatives needed before and after the free insertion. The construction is local. For the expansion on a given patch, we need the plane wave representation only on that patch and fixed polynomial bounds on the required smooth norms elsewhere.

  \emph{Polynomial tests.} Consider the normalized heat trace at time $t h^2$ for real $t>0$. With $h$ fixed, substitute $h\sqrt{t}$ for the semiclassical parameter and multiply each plane momentum by $\sqrt{t}$. The external exponentials are unchanged. In the expansion at unit time the factor $h^l$ and the external degree $2(j-q)-l$ together give a factor $t^{j-q}$ multiplying $e^{-tD}$. In the unperturbed trace, only even orders remain at zero external momentum, which gives the heat expansion of \cref{sec:reduction}.

  To extract the coefficient of $t^m$ as $t\downarrow0$, we take more than $2m$ orders, allowing for the fixed losses in the remainder. Multiplying the coefficient by $(-1)^m m!$ gives precisely \cref{eq:variance} for the test $x^m$. Extraction commutes with taking metric Taylor coefficients. Indeed, one can carry out the same construction at nearby metrics, differentiate the residual identity finitely many times, and take sufficiently many terms to absorb the fixed Sobolev losses. Thus the expansion for the polynomial part terminates and obeys the same rule. In particular, the cancellations due to the support of the sum of the compact and polynomial parts hold to all orders.
\end{proof}

\subsubsection*{Frequency thresholds.}
We now apply \cref{prop:variance}. Suppose $\phi$ vanishes near zero and is not identically zero, so that $q_*>0$ by \cref{sec:local-cubic}. The variance $D(s)$ is the minimum over centers of the weighted mean squared distance to the shifts. If the shifts lie in a ball of radius less than $\sqrt{\inf\supp\phi}$ by a fixed margin, every coefficient in the expansion vanishes.

At any fixed Taylor degree this gives a rapid error for the unperturbed value and for terms with at most one unrestricted change and all others sufficiently small. Indeed, starting next to the unrestricted vertex, we obtain a single cluster of shifts by adding the small changes. With two exceptional changes we obtain at most two clusters. If one of these two changes has length below $q_*$ by a fixed margin, a ball centered halfway between the clusters still gives a rapid error.

For three changes summing to zero, the shifts are the vertices of a triangle of side lengths $q_i$. Expanding $D$ gives the expression maximized in the definition of $\calU$ in \cref{sec:local-cubic}. For an acute triangle the circumcenter lies in the convex hull, and its barycentric weights give the squared circumradius as the maximum. For a right or obtuse triangle, the disk with the longest side as diameter includes the triangle, and weights $1/2,1/2$ at the endpoints of that side attain the bound. Grouping changes can only remove vertices. This proves the claimed thresholds, including the two radii in \cref{sec:overview}.

\subsection{From plane waves to operators}\label{sec:plane-waves}

We record the consequences of \cref{prop:variance} and its proof that we will use for frequency cutoffs. For smooth compactly supported $F$, the unperturbed construction gives the full expansion of $F(P)$ on functions or tensors. Its leading symbol is $F(\pointnorm{\xi}^2)$ times the identity. By \cref{eq:gaussian-terms} and Fourier inversion before momentum integration, each coefficient is a combination of derivatives of the multiplier at that energy. All coefficients are therefore supported in the same closed momentum set, and the higher coefficients vanish on open sets where the multiplier is constant. In local frames the connection terms obey the same degree count.

\smallskip
\emph{Composition.} For two symbols with compact momentum support, the principal symbol of the composition is their ordinary product. To see this in the coordinate kernel convention used above, take the Fourier transform of the second symbol $b(x,\xi)$ in $x$, with ordinary dual variable $\eta$. The symbol of the composition is
\begin{equation*}
  \int e^{ix\cdot\eta}a(x,\xi+h\eta)\widehat{b}(\eta,\xi)\,d\bar{\eta}.
\end{equation*}
Taylor expansion gives the terms $(h/i)^{\abs{\alpha}}\partial_\xi^\alpha a\,\partial_x^\alpha b/\alpha!$. For the remainder at order $L$, the factor $\pointnorm{\eta}^L$ requires $L$ spatial derivatives of $b$, plus a fixed number for integrability. This gives a net gain of $h^{(1-\rho)L}$ up to fixed losses under \cref{eq:metric-bounds}. Here the symbols are localized in position, and derivatives of fixed expansion coefficients satisfy the bounds just proved. A differential operator on the left gives a terminating expansion. We handle one on the right by taking adjoints, whose symbols follow from the same Taylor expansion in the other position variable.

\smallskip
\emph{Frequency localization.} A function or tensor with frequencies restricted to a compact set can be represented locally by plane waves with momenta in any slightly larger set, up to rapid errors in fixed smooth norms. To see this, insert a smooth multiplier equal to one on the given set, also when the restriction is an exact spectral projection. Localize in position, take the Fourier transform in scaled variables, and integrate by parts in the output position outside the enlarged set. Each integration gains $h^{1-\rho}$ up to fixed polynomial losses, and iteration gives arbitrary decay at infinity. We take the patches small enough to preserve the momentum margins throughout each patch. On a compact set of scaled momenta the Fourier $L^1$ norm grows at most polynomially in $h^{-1}$ for inputs with polynomial $L^2$ bounds. Thus the frequency exclusions following \cref{prop:variance} apply with one unrestricted input. When all inputs are restricted, integration by parts in the base point also allows us to restrict their total momentum to an arbitrarily small fixed neighborhood of zero.

To track the derivative losses, write a restricted input as a smooth compactly supported spectral multiplier applied to itself. For any prescribed order the representation by plane waves and its error use only the $L^2$ norm of this input. High derivatives fall on the smoothed metric, the cutoffs, and the explicit phases. For an unrestricted input we first differentiate the trace in that direction, as in \cref{sec:proof-variance}. Integration by parts on the diagonal transfers at most two derivatives to the differentiated heat kernel. The Sobolev loss in Duhamel's formula depends on the number of insertions and the requested output derivatives. Increasing the truncation order $L$ in \cref{eq:gaussian-terms} improves the residual without increasing the number of derivatives required of the unrestricted input.

\smallskip
\emph{Quadratic and cubic forms.} For the quadratic form we apply \cref{eq:variance} with the output vertex free and then compose with a compact spectral cutoff on the input. This gives an expansion in operator norm. Indeed, by integration by parts in momentum a smooth symbol with compact momentum support gives a kernel $h^{-n}k(x,(y-x)/h)$ with arbitrary fixed decay in the displacement. The row and column integral bounds give a bounded operator norm. We take sufficiently many terms to absorb the absolute errors.

For the cubic form, two plane waves and a free input give \cref{eq:cubic-kernel}, also for tensor inputs. To compose with the last cutoff we apply its kernel to the product exponential times its coefficient, expanding the coefficient by Taylor's formula. This evaluates the third symbol at the opposite total momentum and involves its derivatives at higher orders. Fourier inversion in both momenta gives the same decay in the displacements. The leading term depends on the metric at $x$ and on the chosen filters. Thus in orthonormal normal coordinates the rescaled kernels have the convergence on bounded sets asserted in \cref{sec:local-cubic}. Their uniform decay gives the trilinear bound there.

\smallskip
\emph{Change of coordinates.} The same calculus applies to the quantization in \cref{eq:segment-symbols}, with parallel transport to the base point for tensor arguments. To pass to a coordinate kernel we first make the dual linear substitution in momentum. Successive orders follow by Taylor expansion of the coordinate and frame changes in the displacement, with powers of displacement giving momentum derivatives. At the center of a normal chart the quadratic correction to the exponential map and the first derivatives of parallel transport and density all vanish. Hence compact symbols built algebraically from the metric and momentum with radial cutoffs have no correction of order $h$ there. The same holds for their adjoints and compositions by the first-order product formula. We will use this observation to compute differences to second order without choosing a global coordinate convention.

\section{Quadratic and cubic measurements}\label{sec:measurements}

We now compute the coefficients of the local spectral tests that enter \cref{prop:comparison}. The quadratic form on tensor perturbations serves two purposes. It yields the heat bounds in \cref{prop:heat-bounds} and allows us to isolate the scalar component of the perturbation in \cref{sec:scalar-field}. For conformal perturbations we also need the cubic multiplier in \cref{eq:cubic-multiplier} and the curvature term of the quadratic form. All these calculations are independent of the later choice of trial functions.

\subsection{The transverse trace and trace-free part}\label{sec:tensor-components}

Let $\theta$ be a nonzero scaled momentum in $T_x^*X$ or $T_x^*Y$. Put $\lambda=\pointnorm{\theta}^2$ and let $E=\ker\theta$ be the transverse hyperplane in the tangent space. We use $\beta$ to identify vectors and covectors. Recall that $d=n-1$ and $a=n/2-1$. For a symmetric covariant two-tensor $W$, put
\begin{equation*}
  S_0=W|_{E\times E},\qquad p=\trace_E S_0,\qquad
  T=S_0-p\,\beta|_E/d,
\end{equation*}
extending $T$ by zero on the normal line. A tensor with $S_0=0$ has the form $\theta\otimes v+v\otimes\theta$ for a covector $v$. We call such a tensor a \emph{potential tensor} at $\theta$, since it belongs to the range of the symbol of the map taking a vector field to the Lie derivative of the metric. Put $c=a/d=(n-2)/(2(n-1))$ and define
\begin{equation*}
  \calA f(\lambda)=\int_0^1 f(s(1-s)\lambda)\,ds,\qquad
  H=\calA\phi,\qquad K=\lambda^2 H''-cH.
\end{equation*}

\begin{lemma}\label{prop:quadratic-form}
  Let $\phi$ be real and vanish near zero. Let $B_\phi$ be the formally self-adjoint operator on smooth tensors representing $\calT_\phi^{[2]}$ in the $L^2(\beta)$ pairing. Its principal quadratic symbol is
  \begin{equation}\label{eq:quadratic-symbol}
    \tfrac{1}{4} H\pointnorm{T}^2+\tfrac{1}{2} K\abs{p}^2.
  \end{equation}
  On a compact annulus of positive frequencies, let $\calP_0$ and $\calD$ denote the quantizations of $W\mapsto p$ and $W\mapsto T$, respectively, with a smooth compact cutoff equal to one on a larger annulus. On the given annulus,
  \begin{equation}\label{eq:quadratic-operator}
    B_\phi=\tfrac{1}{4}\calD^* H(P)\calD+
    \tfrac{1}{2}\calP_0^* K(P)\calP_0
    +h^2\calE_\phi.
  \end{equation}
  Only the values of the two multipliers on a buffer of the annulus are needed. After compact frequency cutoffs the remainder $\calE_\phi$ admits a bounded expansion in operator norm.
\end{lemma}

\begin{proof}
  Write $B_\phi(U,V)$ for the bilinear pairing and $\calL_X$ for the Lie derivative along a vector field $X$. Differentiation of the pullback invariance of $\calT_\phi$ gives the exact identities
  \begin{equation}\label{eq:gauge-identities}
    \begin{split}
      2 B_\phi(\calL_X\beta,W)&=-\calT_\phi^{[1]}(\calL_X W),\\
      3\calT_\phi^{[3]}(\calL_X\beta,U,V)
      &=-B_\phi(\calL_X U,V)-B_\phi(\calL_X V,U).
    \end{split}
  \end{equation}
  By \cref{prop:variance}, the first variation is rapid, since the variance is zero. Take $X$ and $W$ with opposite plane wave factors and arbitrary smooth localized amplitudes, multiplying $X$ by an additional factor $h$. The first identity then shows that the principal quadratic symbol vanishes when one input is potential. The second identity gives the same conclusion for the cubic when the other two frequencies are strictly below $q_*$. Indeed, each quadratic form on the right has an unchanged input below the threshold. The identities~\labelcref{eq:gauge-identities} hold for any smooth spectral trace, with its corresponding quadratic form.

  In computing the quadratic symbol we may therefore replace $W$ by $S_0$ extended by zero. The first insertion between momenta $\xi$ and $\xi+\theta$, with coefficients frozen in the half-density representation, has matrix element
  \begin{equation*}
    -W(\xi+\theta,\xi)-\lambda\trace W/4.
  \end{equation*}
  The first term comes from the variation of the inverse metric in the energy. The volume and density factors give the trace times $(\xi+\theta)\cdot\xi/2-(\pointnorm{\xi}^2+\pointnorm{\xi+\theta}^2)/4$. The term with a single insertion of degree two vanishes at principal order by zero variance. In \cref{eq:cyclic-heat-trace} with two insertions, the translation to the Gaussian mean is parallel to $\theta$ and thus leaves the transverse contraction unchanged. Averaging the product against the centered Gaussian with covariance $1/(2z)$ and including the factor $z^2/2$ gives
  \begin{equation*}
    \tfrac{1}{4}\pointnorm{S_0}^2+
    \bigl(\tfrac{1}{8}+\tfrac{1}{8} z\lambda+\tfrac{1}{32}z^2\lambda^2\bigr)\abs{p}^2.
  \end{equation*}
  Thus the coefficient of $\abs{p}^2$ in addition to the transverse norm term is $H/8-\lambda\calA\phi'/8+\lambda^2\calA\phi''/32$. We use the Abel formula
  \begin{equation}\label{eq:abel-formula}
    H(4u)=\frac{1}{2\sqrt{u}}\int_0^u\frac{\phi(v)}{\sqrt{u-v}}\,dv
    \quad\Longrightarrow\quad
    \calA\phi'=4H'+2H/\lambda
  \end{equation}
  where the derivative identity follows by shifting the integration variable and using $\phi(0)=0$. Applying the identity once more, now using $\phi'(0)=0$, reduces the coefficient to $\lambda^2 H''/2-H/4$. Splitting off the transverse trace proves \cref{eq:quadratic-symbol}.

  The two sides of \cref{eq:quadratic-operator} agree at principal order. The coefficient of $h$ in their difference is therefore independent of the choice of coordinates. It vanishes in normal coordinates by the first-order calculation at the end of \cref{sec:plane-waves}.
\end{proof}

\subsection{Heat invariants and Sobolev norms in the divergence gauge}\label{sec:proof-heat-bounds}

\begin{proof}[Proof of \cref{prop:heat-bounds}]
  Formula~\labelcref{eq:quadratic-symbol} holds at principal order also for $\phi(u)=u^m$, $m\ge2$. Indeed, in the first identity in \cref{eq:gauge-identities}, the two plane wave factors cancel in the Lie derivative and the first variation on the resulting smooth amplitude carries a factor $h^{2m}$. The term with a single insertion still vanishes at order zero.

  By \cref{eq:gaussian-terms}, in fixed coordinates $I_m$ is the integral of a sum of differential monomials of total order $2m$ with coefficients depending smoothly on the positive definite metric matrix. We integrate by parts until no derivative has order greater than $m$. Whenever one order exceeds $m$, all the others are at most $m-1$, so each transfer reduces the excess. Derivatives falling on cutoffs may lower the total order.

  For the terms in $(-1)^m m! I_m$ containing two derivatives of order $m$, the principal symbol is given by \cref{eq:quadratic-symbol} with
  \begin{equation*}
    H=\frac{(m!)^2}{(2m+1)!}\lambda^m,
    \qquad K=(m(m-1)-c)H.
  \end{equation*}
  To see this, consider the second Taylor coefficient with opposite plane wave inputs. After multiplication by $h^{2m}$ only terms with all $2m$ derivatives on these inputs contribute at order zero, and their amplitudes are arbitrary. For $m\geq3$ this agrees with the leading terms of the integrated coefficient in van den Berg, Gilkey, and Kirsten~\cite[Theorem~1.8(2)]{BGK-2011}. For a plane wave input the scalar and Ricci curvature symbols have squared norms $\lambda^2\abs{p}^2$ and $\lambda^2(\pointnorm{S_0}^2+\abs{p}^2)/4$, respectively. Substituting these into their formula for the scalar Laplacian gives exactly the two coefficients above.

  The symbol is strictly positive on the transverse block. To obtain positivity on all tensors we add $\norm{\delta_0\gamma}_{H^{m-1}}^2$, which vanishes by \cref{eq:comparison-class}. The divergence symbol is injective on the potential tensors, since its restriction to these tensors is proportional to
  \begin{equation*}
    v\longmapsto\pointnorm{\theta}_{b_0}^2v+\theta\inner{\theta}{v}_{b_0}.
  \end{equation*}
  Thus the combined symbol is uniformly positive on the unit cosphere. We freeze the coefficients on small balls, use a partition of unity by squares and Plancherel's identity, and absorb the variation of the coefficients using \cref{eq:comparison-class}. The localization errors are bounded by $C\norm{\gamma}_{H^{m-1}}\norm{\gamma}_{H^m}$.

  The remaining monomials contain at most one derivative of order $m$. Interpolating from the $L^\infty$ bound on the first derivative, we can bound the $L^{2/\alpha_j}$ norm of a derivative of order $j>1$ by
  \begin{equation*}
    C(1+\norm{\gamma}_{H^m}^{\alpha_j}),
    \qquad \alpha_j=(j-1)/(m-1).
  \end{equation*}
  For a direct proof of this interpolation, let $v$ be a compactly supported coordinate component of the first derivative after localization. Put $p_i=2(m-1)/i$, with $p_0=\infty$, and $a_i=\norm{D^i v}_{p_i}$. For $0<i<m-1$, integrate one derivative by parts in $\int \pointnorm{D^iv}^{p_i}$ and use Hölder. This gives $a_i^2\le C a_{i-1}a_{i+1}$ since $2/p_i=1/p_{i-1}+1/p_{i+1}$. Iteration gives the displayed bound.

  For a monomial with at least three factors of order greater than one, the sum of the corresponding exponents is strictly less than two by the total derivative count. For fewer factors this follows from the absence of a pair of derivatives of order $m$. Hölder's inequality and absorption now give \cref{eq:heat-bounds}. The upper bound requires no divergence term.
\end{proof}

\subsection{Choosing the weights}\label{sec:weights}

For the tests in \cref{eq:local-test}, we have $H\ge0$ and $K\ge(2-c)H$, since $u^2\phi''\ge2\phi$. Given $0<A<B$, choose $\chi$ supported strictly inside $\ointerval{A^2/4}{B^2/4}$. Both weights then dominate a positive multiple of $1+\lambda^2$ for $\sqrt{\lambda}\ge B$.

On a fixed bounded range we may also prescribe any smooth $K$ vanishing near zero. We solve the Euler equation for $H$ with zero initial data near zero and then apply Abel inversion. With $s_\pm=(1\pm\sqrt{1+4c})/2$, we obtain
\begin{equation}\label{eq:abel-inversion}
  \begin{split}
    H(\lambda)&=\int_0^\lambda
    \frac{(\lambda/t)^{s_+}-(\lambda/t)^{s_-}}{s_+-s_-}\,K(t)\,\frac{dt}{t},\\
    \phi(v)&=\frac{2}{\pi}\partial_v\int_0^v
    \frac{\sqrt{u}\,H(4u)}{\sqrt{v-u}}\,du.
  \end{split}
\end{equation}
The second identity follows by composing the half-integral twice, since the integral of $((u-v)(v-t))^{-1/2}$ in $v$ from $t$ to $u$ is $\pi$. This is the Abel inversion used in the companion article. Here the preceding Euler equation accounts for the additional term $-cH$ in the scalar weight.

We cut off $\phi$ beyond the required range. The cutoff preserves the prescribed weight $K$ on the working range but may change it farther out. On the working range, if $K$ is nonnegative, so is $H$, and $H(\lambda)>0$ whenever $K$ is positive somewhere below $\lambda$. If $K$ vanishes through $A^2$, then $\phi$ vanishes through $A^2/4$. Moving derivatives to the numerator in \cref{eq:abel-inversion} also bounds each fixed seminorm of $\phi$ by finitely many seminorms of $K$ on fixed intervals away from zero.

\subsection{Computing the local cubic}\label{sec:computing-cubic}

We derive the multiplier in \cref{eq:cubic-multiplier}, keeping track of the sign in \cref{eq:cubic-inequality}. For a smooth function $G$, write $G[x_1,\dots,x_k]$ for its divided difference, with repeated values defined by continuity. Successive applications of the fundamental theorem of calculus express it as the simplex integral of $G^{(k-1)}(\sum s_i x_i)$. Thus for compactly supported $F$ the cyclic weight in \cref{eq:cyclic-heat-trace} at energies $x_i$ is
\begin{equation*}
  \frac{1}{k} F'[x_1,\dots,x_k].
\end{equation*}
For a list $J$ of at least two nodes, one of which is $x_j$, we can move a factor $x_j$ inside the divided difference by the identity
\begin{equation}\label{eq:node-identity}
  x_j G[J]=(xG(x))[J]-G[J\setminus j].
\end{equation}
Here $J\setminus j$ denotes the list with the $j$th node removed. The identity follows from the node formula at distinct values and continuity at coincidences.

\begin{proof}[Proof of the multiplier formula~\labelcref{eq:cubic-multiplier}]
  For the three changes in \cref{eq:euclidean-cubic}, first take a compactly supported $\phi$ with threshold above all three lengths. The terms with one or two insertions vanish at principal order by the variance bound. For three insertions set $x_j=\pointnorm{\xi+\kappa_j}^2$, where $\xi$ is the internal momentum. By the matrix element computed in the proof of \cref{prop:quadratic-form}, the negative of the conformal insertion between consecutive nodes is $(x_j+x_{j+1})/2+a q_i^2/2$. The three minus signs cancel the sign in \cref{eq:cubic-form}.

  We apply \cref{eq:node-identity} until the three vertex factors have been moved inside the divided difference. Every term in which a node is removed integrates to zero. To see this, stop the calculation of each such term at the first removal. The remaining function has the form $x^l F'$, and the other factors have total momentum degree at most $2(2-l)$. In the two-node derivative the terms $l x^{l-1}F'$ and $x^l F''$ therefore leave only nonnegative derivative orders of $\phi$ after Gaussian integration as in \cref{eq:variance}. The two-node variance is at most $\max_i q_i^2/4$, strictly below $\inf\supp\phi$.

  We are left with $G=L F'$, with $L$ as in \cref{sec:local-cubic}. Integration in the internal momentum gives the simplex integral of $(I^\nu G)''(D)$ with the factor $1/3$.

  The map from the simplex to the triangle of barycenters in the plane of the shifts has area Jacobian $B_\triangle$. On this triangle $D$ equals $U$ minus the squared distance to the circumcenter. By the Gaussian degree count, $(I^\nu G)''$ vanishes below $\inf\supp\phi$. For all contributing values of $D$ the corresponding circles lie entirely inside the triangle. Indeed, the circumcenter is in the interior, and the squared distance from it to the line of side $i$ is $U-q_i^2/4$. This exceeds the squared radius $U-D$ of the circle, since $D\ge\inf\supp\phi>q_i^2/4$. Thus, writing $G_j=(I^\nu(x^j F'))'$, we obtain by integration in polar coordinates the contribution of a monomial $x^j$ in $L$,
  \begin{equation*}
    \frac{\pi}{3B_\triangle}(G_j(U)-G_j(0)).
  \end{equation*}

  The same computation will be useful at quadratic order. Define
  \begin{equation*}
    \calZ f(x)=x f(x)-a\int_0^x f(u)\,du.
  \end{equation*}
  From $I^\nu(xG)=(x+\nu I^1)I^\nu G$ we get
  \begin{equation*}
    G_0=\phi'',\qquad G_{j+1}(x)-G_{j+1}(0)=\calZ G_j(x).
  \end{equation*}
  Here we used $G_{j+1}=xG_j-a I^\nu(x^j F')$. The constants $G_0(0),G_1(0),G_2(0)$ vanish since $I^\nu F'=\phi'$ and $I^\nu(x F')=x\phi'-\nu\phi$. Therefore the multiplier is $\pi/(3B_\triangle)$ times $L(\calZ)\phi''$ evaluated at $U$. To expand it we use
  \begin{align*}
    \calZ^2\phi''&=x^2\phi''-2ax\phi'+\nu a\phi,\\
    \calZ^3\phi''&=x^3\phi''-3ax^2\phi'+3\nu a x\phi
    -\nu(\nu+1)a\int_0^x\phi(u)\,du.
  \end{align*}
  This gives \cref{eq:cubic-multiplier}. The formula extends to tests with polynomial tails, since by \cref{eq:variance} we may cut off the test beyond all relevant variances.
\end{proof}

\subsection{The curvature term in the quadratic form}\label{sec:curvature-term}

To obtain the curvature inequality in \cref{prop:comparison}, we choose $K$ to vanish on the band of interest. For conformal inputs the principal term in \cref{eq:quadratic-operator} then vanishes there, and we need the coefficient of $h^2$. For a nonzero covector $\theta$, write $r=\Ric(\theta^\sharp,\theta^\sharp)/\lambda$ and denote the scalar curvature by $S$. We take $\phi$ compactly supported and vanishing near zero, as obtained from \cref{eq:abel-inversion}.

\begin{lemma}\label{prop:curvature-correction}
  On conformal inputs $v\beta$, consider the operator representing the quadratic form in the scalar $L^2$ pairing on $v$. On a compact band of positive frequencies with a fixed buffer, this operator has the expansion
  \begin{equation}\label{eq:conformal-quadratic}
    \frac{d^2}{2}K(P)+h^2\Op_h(L_\beta)+O(h^3).
  \end{equation}
  Prescribe $K$ as in \cref{sec:weights} on an interval of squared frequencies from zero to a point above the band. Suppose the prescribed weight is nonnegative, has mass $\int K(t)dt/t=1$, and is supported strictly below the squared frequencies of the band. If the squared frequencies in the band and the support of $K$ are within $\delta$ of one, then on the band
  \begin{equation}\label{eq:curvature-symbol}
    L_\beta=\frac{2ad}{3}(S-r)+O(\delta).
  \end{equation}
  The error in \cref{eq:curvature-symbol} is pointwise and independent of the widths of the intervals. In \cref{eq:conformal-quadratic}, we first take $h$ small with the intervals fixed.
\end{lemma}

\begin{proof}
  The conformal variation $(1+t v)\beta$ gives the first insertion on $L^2(dV_\beta)$
  \begin{equation}\label{eq:conformal-insertion}
    -\tfrac{1}{2}(P M_v+M_v P)-\tfrac{a}{2} M_{Pv},
  \end{equation}
  where $M$ denotes multiplication. Conjugation places $(1+t v)^{-\nu/2}$ on both sides of the energy form and $(1+t v)^a$ in the middle. Differentiating and applying the product rule gives \cref{eq:conformal-insertion}. The single insertion of degree two is rapid by zero variance. In the two-insertion term with weight $F'[x_i,x_j]/2$, we use \cref{eq:node-identity} to move each factor $(x_i+x_j)/2$ from \cref{eq:conformal-insertion} inside the divided difference as multiplication by $x$.

  The resulting one-node terms are rapid. An energy factor at the removed node corresponds to $P$ on the other leg and gives at most two derivatives of the diagonal pairing. For $F'(P)$ the scaled diagonal expansion with at most two additional momentum powers involves derivatives at zero of $\phi'$ and possibly $I^1\phi'=-\phi$, by the Gaussian degree count. If an energy factor has already been moved inside the divided difference, we use $I^\nu(xF')=x\phi'-\nu\phi$. All these functions vanish near zero. The same estimates cover derivatives on the inputs.

  Spectral truncation justifies these operations. Indeed, for fixed $h$ at least one node lies in a fixed compact energy range, and the product of a corresponding eigenfunction with a smooth function has spectral tails decaying to all orders.

  \emph{Two multiplication insertions.} Let $G\in \Cc[\big]{\rinterval{0}{\infty}}$ and use its divided difference $G[x_i,x_j]$ as the weight. Including the normalization of \cref{eq:spectral-test} and omitting the factor $1/2$ for now, we obtain the bilinear form with summands
  \begin{equation*}
    (4\pi)^\nu h^n G[x_i,x_j]
    \inner{e_i}{v_1 e_j}\inner{e_j}{v_2 e_i},
  \end{equation*}
  where the $e_i$ form a real orthonormal eigenbasis of $P$. Put $f=(I^\nu G)'$. The difference between the operator representing this bilinear form and $(\calA f)(P)$ starts at order $h^2$, with symbol
  \begin{equation}\label{eq:multiplication-correction}
    -\frac{S}{6}\calA f'
    -\frac{\lambda r}{3}(\calA f)''.
  \end{equation}
  We first derive \cref{eq:multiplication-correction} for the exponential weight $G(x)=e^{-t x}$, $t>0$, and then pass to compactly supported $G$ by Fourier inversion. With the normalization in \cref{eq:spectral-test}, the kernel is $-t$ times the integral over $0<s<1$ of the product of the heat kernels at times $s t h^2$ and $(1-s)t h^2$. In normal coordinates $y=\exp_x(hY)$, write $\Theta$ for the volume density in unscaled coordinates. After we factor out the Euclidean Gaussian, the leading term is $\Theta^{-1/2}$ and the coefficient of the elapsed time has diagonal value $S/6$. Substituting the Gaussian expansion in the heat equation gives the transport coefficients
  \begin{equation*}
    u_0=\Theta^{-1/2},\qquad
    u_j(Z)=-u_0(Z)\int_0^1 w^{j-1}(u_0^{-1}\Delta u_{j-1})(wZ)\,dw.
  \end{equation*}
  The diagonal value follows from $\Theta(Z)=1-\Ric(Z,Z)/6+O(\pointnorm{Z}^3)$ by the Jacobi equation. For elapsed time $\sigma$, truncation after degree $J$ with a cutoff in a normal neighborhood gives a residual bounded in supremum norm by $O(\sigma^{J-\nu})$ plus a rapid error away from the diagonal. Duhamel's formula and heat contraction give an error of order $\sigma^{J+1-\nu}$. In the product of the two kernels it suffices to take $J$ large, since the other heat kernel has bounded mass even as $s$ approaches an endpoint.

  The two leading density factors in the product cancel the volume density. The Gaussian in $Y$ has time $t s(1-s)$ and scalar prefactor $-t^{1-\nu}$. The correction is $h^2 t S/6$ times this leading expression. Since $f=-t^{1-\nu}e^{-tx}$, these terms give $\calA f$ and the first term of \cref{eq:multiplication-correction}. For the single scalar multiplier $(\calA f)(P)$ the factor $\Theta^{1/2}$ remaining after inclusion of the volume density gives the Fourier correction
  \begin{equation*}
    \tfrac{1}{12}\Ric_{ij}\partial_{\theta_i}\partial_{\theta_j}
    (\calA f)(\pointnorm{\theta}^2)
    =\tfrac{S}{6}(\calA f)' + \tfrac{\lambda r}{3}(\calA f)''.
  \end{equation*}
  The heat correction for the single kernel at time $t s(1-s)$ cancels the first summand. Subtracting the remaining term proves \cref{eq:multiplication-correction} for the exponential weight.

  The symbol calculation in \cref{sec:traces}, now with multiplication insertions and one time factor, gives the same coefficients for positive $t$ and expresses them by holomorphic functions for $\re t>0$ with polynomial bounds on $\re t=1$. Hence the identities extend to that line. Fourier inversion proves \cref{eq:multiplication-correction} for compactly supported $G$. On compact bands with a fixed buffer the remainder is $O(h^3)$ in operator norm by the kernel estimates of \cref{sec:plane-waves}.

  \emph{The conformal quadratic form.} We apply \cref{eq:multiplication-correction} with $G(x)=(x+a\lambda/2)^2 F'(x)$. Here $\lambda$ is the squared frequency of the input $v$, and the powers of $\lambda$ come from $P v$ in \cref{eq:conformal-insertion}. We denote the argument of $\calA f$ by $\Lambda$ and differentiate in $\Lambda$ with $\lambda$ fixed. This is justified since the corresponding powers of $P$ commute exactly with the leading multipliers, and in the term of order $h^2$ only their principal values matter. By the calculation in \cref{sec:computing-cubic} we have $f=(\calZ+a\lambda/2)^2\phi''$, so
  \begin{align*}
    f(u;\lambda)&=(u+a\lambda/2)^2\phi''(u)
    -2a(u+a\lambda/2)\phi'(u)+\nu a\,\phi(u),\\
    J(\Lambda,\lambda)&=\calA(f(\cdot\,;\lambda))(\Lambda),
    \qquad J(\lambda,\lambda)=d^2K(\lambda).
  \end{align*}
  The diagonal identity follows from \cref{eq:quadratic-symbol}. Write $H_j=\calA\phi^{(j)}$, so $H_1=4H'+2H/\lambda$ and $H_2=4H_1'+2H_1/\lambda$ by \cref{eq:abel-formula}. Expanding the quadratic in the external variable gives
  \begin{align*}
    J(\Lambda,\lambda)&=d^2 K(\Lambda)
    +(\lambda-\Lambda)T_1(\Lambda)+(\lambda-\Lambda)^2 T_2(\Lambda),\\
    T_1(\lambda)&=ad\,\lambda H_1'(\lambda),\qquad
    T_2(\lambda)=a^2 H_2(\lambda)/4.
  \end{align*}
  Here we used $\calA(u\phi'')(\Lambda)=\Lambda H_1'(\Lambda)$ and $d=2a+1$.

  Now $\calA f'=4J_\Lambda+2J/\Lambda$. Differentiating at fixed $\lambda$, setting $\Lambda=\lambda$, and restoring the factor $1/2$ in \cref{eq:multiplication-correction}, we obtain
  \begin{equation*}
    L_\beta=-\frac{d^2}{6}\bigl((2K'+K/\lambda)S+\lambda K''r\bigr)
    +\frac{T_1}{3}(S-r)+\frac{r}{3}\bigl(T_1+\lambda(T_1'-T_2)\bigr).
  \end{equation*}
  In a gap where $K=0$, substituting $\lambda^2 H''=cH$ gives
  \begin{equation*}
    T_1=2a(dH'-H/\lambda),\qquad
    T_1+\lambda(T_1'-T_2)=a(a+2c)H/\lambda.
  \end{equation*}
  The support of $K$ lies strictly below the squared frequencies in \cref{eq:curvature-symbol}. The first kernel in \cref{eq:abel-inversion} and its derivative in $\lambda$ extend smoothly up to equality of the two arguments, with limiting values zero and one at $(1,1)$, respectively. Hence $(H,H')=(0,1)+O(\delta)$ by the mass normalization. Substitution gives \cref{eq:curvature-symbol}.
\end{proof}

\section{Estimating the unknown metric perturbation}\label{sec:perturbation}

In this section we establish \cref{item:comparison-norms,item:comparison-cubic,item:comparison-curvature} of \cref{prop:comparison}, whose hypotheses we assume throughout. At each $M$ and $h$ we use the same isospectral partner for all the measurements. Whereas the trial perturbation in \cref{eq:trial-metrics} involves only the prescribed bands, an isospectral partner $\gamma$ given by \cref{eq:neighborhood} may have arbitrarily high frequencies. We first estimate the high frequencies of the unknown tensor perturbation. We then extract the scalar functions $w_i$ that we will also use for the propagation identity in \cref{sec:waves}.

The cubic comparison determines the precision we need. Write $E(s)$ for the squared $L^2$ norm above scaled frequency $s$ of the unknown tensor after division by $\tau$, as defined in \cref{eq:tail-norm} below. When the quadratic term on $X$ vanishes, a quadratic error of size $E(s)$ enters the normalized cubic comparison with a factor $h^{n/2}/\tau$. We estimate this error in two stages.
\begin{itemize}
  \item First we prove $E(s)\le\tau h^{-C}$ just above the labels. This recovers the full factor $\tau$ even as $M$ tends to infinity. We may then discard the upper tail in the cubic terms, but we must still account for it in the quadratic terms.
  \item We next use the bound for the cubic terms to obtain $E(s)=O(\tau h^{-n/2})$ at a slightly higher frequency. This gives a bounded error after normalization. For the negative part of the error the lower bound~\labelcref{eq:positive-estimate} gives an additional factor $h^2$, which suffices for \cref{eq:cubic-inequality}.
\end{itemize}

\subsection{Choosing the exponent before the frequency}\label{sec:choosing-exponent}

At step $j$ consider the neighborhood $\calV_j=\{\gamma:\norm{\gamma-b}_{C^j}<2^{-j}\}$ of $b$, using fixed background norms. By \cref{eq:neighborhood} and the definition of the smooth topology, there are an integer $r_j$ and a number $\varepsilon_j>0$ such that, for $g'\in[g]$,
\begin{equation*}
  \norm{g'-g}_{C^{r_j}}<\varepsilon_j
  \quad\Longrightarrow\quad
  \text{there is an isospectral partner of }g'\text{ in }\calV_j\cap\calG.
\end{equation*}
Fix an integer $r_0>n/2$ for Sobolev embedding, independently of $j$, and choose a strictly increasing sequence of even integers $M=M_j>r_j+r_0$. By the fixed spectral supports in \cref{eq:trial-metrics},
\begin{equation*}
  \norm{g_h-g}_{C^{r_j}}\le C_j h^{M-r_j-r_0}.
\end{equation*}
Thus for each fixed $M$ the required comparisons exist for all sufficiently small $h$. For each such $h$ we choose one isospectral partner $\gamma=\gamma_{j,h}\in\calV_j\cap\calG$ of $g_h$.

We may decrease the upper bound on $h$ separately for each $M$. Consequently, in an estimate $C_M h^{a}$ we may absorb $C_M$, or any finite products and sums of such constants, by losing one power of $h$. For example, $C_M h^{M-C}\le \tau h^{-C-1}$ for sufficiently small $h$ at each $M$. When the precise power matters, we use constants uniform for all large $j$. For each fixed derivative order, the choice of $\calV_j$ supplies a uniform bound on the corresponding derivatives of $\gamma$ for all sufficiently large $j$.

Only after obtaining all the estimates do we choose one sufficiently small $h=h_{M_j}$ for each $j$, with $h_{M_j}\downarrow0$. Then $\gamma\to b$ smoothly. We require neither a rate for this convergence nor convergence at fixed $M$.

\subsection{Smoothing in the divergence gauge}\label{sec:smoothing}

The trial metrics have $H^M$ norm bounded by $C_M$, by spectral support, the factor $h^M$, and equivalence of the Sobolev norms for the fixed metric $g$. The upper bound in \cref{eq:heat-bounds} on $X$, equality of the heat invariants, and the lower bound on $Y$ give the same estimate for $\gamma$.

Let $\Pi_0$ denote the fixed $L^2$ projection onto $\ker\delta_0$ on symmetric two-tensors. It is bounded in all Sobolev orders by the formula
\begin{equation*}
  \Pi_0=1-\delta_0^*(\delta_0\delta_0^*)^\dagger\delta_0
\end{equation*}
where the dagger denotes the elliptic inverse on the orthogonal complement of the Killing fields. Set
\begin{equation}\label{eq:metric-decomposition}
  \begin{split}
    \beta&=\Pi_0\chi_0(h^{2\rho}\nabla_0^*\nabla_0)\gamma,\qquad u=\gamma-\beta,\\
    u_<&=\theta_0(Q)u,\qquad W=\tau^{-1}(1-\theta_0(Q))u,\qquad
    \gamma=\beta+u_<+\tau W.
  \end{split}
\end{equation}
Here $\chi_0$ and $\theta_0$ are smooth compactly supported cutoffs equal to one near zero. The rough Laplacian with subscript 0 uses $b_0$, whereas $Q$ uses $\beta$ on symmetric two-tensors. The first cutoff provides a background with controlled derivatives. The second isolates a low-frequency part $u_<$ of the change that may be much larger than $\tau$. For each fixed $M$ we may take the support of $\theta_0$ arbitrarily close to zero.

The order of the projection and the smoothing is important. Since $\Pi_0\gamma=\gamma$, we have $u=\Pi_0(1-\chi_0(h^{2\rho}\nabla_0^*\nabla_0))\gamma$. Estimating the high frequencies before applying the bounded projection gives
\begin{equation*}
  \norm{u}_{H^j}\le C_M h^{\rho(M-j)},\qquad 0\le j\le M.
\end{equation*}
For $q\ge4$ we first apply the smoothing operator from $H^{4+r_0}$ to $H^{q+r_0}$, then the bounded projection at that order, and finally Sobolev embedding. This gives \cref{eq:metric-bounds}. For small $h$, $\beta$ is a metric and satisfies $\delta_0\beta=0$. Along the chosen sequence, smooth convergence to $b$ follows from $\gamma\to b$ and the smoothing estimates at each fixed order. In each required fixed norm we have
\begin{equation*}
  \norm{u_<}_{C^j}\le C_M h^{\rho(M-j-r_0)}
\end{equation*}
by the boundedness of the spectral cutoff in fixed Sobolev norms.

Write $\norm{w}_{s,h}=\norm{(1+P)^{s/2}w}_2$ in the bundle and volume under consideration. For each fixed nonnegative integer $s$, the energy identity and elliptic estimates give uniform equivalence of these norms with the sum of the $L^2$ norms of the coordinate derivatives of orders $j\le s$ weighted by $h^j$. For $s=M$ we estimate $W$ directly, since $M$ increases. Writing $E(t)$ for the squared $L^2$ norm of the tail at frequencies at least $t$, we have
\begin{equation}\label{eq:tail-norm}
  \norm{W}_{M,h}\le C_M,\qquad
  E(t)=\norm{\mathbf{1}_{Q\ge t}W}_2^2.
\end{equation}
Indeed, the terms of $P^{M/2}u$ with $j$ derivatives on $u$ have $L^2$ norm bounded by
\begin{equation*}
  C_M h^{M-\rho(M-j)}\norm{u}_{H^j}\le C_M h^M
\end{equation*}
by \cref{eq:metric-bounds}, including the terms with differentiated connection coefficients. Since $1-\theta_0$ vanishes near zero, the spectral theorem now gives the bound in \cref{eq:tail-norm}. For any spectral portion $W'$ of $W$ above $t$ and fixed $j$, Hölder's inequality in the spectral decomposition gives
\begin{equation}\label{eq:smooth-norms}
  \norm{W'}_{j,h}\le C_M E(t)^{(1-j/M)/2}
  \le C_M h^{-5j}\bigl(E(t)^{1/2}+h^{5M}\bigr).
\end{equation}
For the last inequality we distinguish the two cases according to whether $E(t)^{1/2}$ is above or below $h^{5M}$. Each required fixed smooth norm is bounded by the last parenthesis in \cref{eq:smooth-norms} times $C_M h^{-C}$, with $C$ independent of $M$, even for exact spectral projections. The choice $t=0$ gives the bound for the whole of $W$.

\subsection{Order of choices and Taylor errors}\label{sec:taylor}

Fix the frequency intervals, amplitudes, prescribed tests, propagation times, and frequency margins in \cref{prop:comparison}. For each $M$ we also use a finite list of auxiliary tests, which may depend on $M$. We choose these before fixing the support of $\theta_0$ in \cref{eq:metric-decomposition}. In all frequency exclusions we take the expansions sufficiently far to obtain errors $O_M(h^{10M})$ after the fixed polynomial losses.

We distinguish the two kinds of derivative bounds in \cref{sec:background-metrics}. For each fixed $k$, the condition $\gamma\in\calV_j$ bounds $\norm{\gamma}_{C^k}$ uniformly for all sufficiently large $j$. The same holds for $\beta$ by smoothing. These uniform bounds suffice for the estimates of fixed order and for the choice of the short propagation times. For orders increasing with $M$ we use \cref{eq:metric-bounds} on $\beta$, obtained from \cref{eq:metric-decomposition}. An error $O_M(h^{10M})$ in a frequency exclusion may require increasing the number of derivatives of $\beta$ and the cutoffs. The argument in \cref{sec:plane-waves} requires only fixed derivative orders on an unrestricted input. We give the corresponding argument for a wave trace in \cref{sec:waves}.

We expand the spectral tests through Taylor degree 15 on both sides. By \cref{eq:cyclic-heat-trace} and the remainder estimate in \cref{sec:proof-variance}, the Taylor error is $O_M(h^{4M-C})$, since $16\rho=4$. The polynomial part satisfies the same estimate by its finite differential expression.

We call $\tau W$ and $\tau V_h g$ the \emph{active factors} in the expansions. For the local tests with positive threshold, \cref{prop:variance} gives rapid errors for terms with zero or one active factor, including the background values, provided the support of $\theta_0$ is sufficiently small. This holds even in the presence of factors $u_<$. For a term with exactly two active factors and any number of factors $u_<$, we may restrict both active frequencies to lie above any prescribed $A$ with $0<A<q_*$, up to rapid errors. Indeed, the part with one frequency below $A$ is rapid even when the other input is unrestricted. We impose the exclusions for short waves in \cref{sec:short-segments} as well when choosing $\theta_0$.

For later use we divide by $\tau^2$. For a local test with $q_*>A$, the terms containing two active factors and at least one factor $u_<$ are then bounded by
\begin{equation}\label{eq:taylor-error}
  C_M h^{M/4-C}\bigl(E(A)+h^{10M}\bigr),
\end{equation}
by applying \cref{eq:smooth-norms} to both active inputs. Terms with at least three active factors are bounded by $C_M h^{M-C}$, with an additional factor $h^{M/4}$ for an extra $u_<$ or $h^M$ for a fourth active factor. The constants in the exponents account for the fixed losses in the Taylor coefficients and are independent of $M$.

For a wave measurement we divide only by $\tau^2$ and logarithmic weights. Thus for two active factors accompanied by a low-frequency factor, the bound with $A=0$ suffices. The term with just two active factors will give the segment measurement. For the local cubic we divide once more by $\tau$, so we must first improve the bound on $E(A)$ above the labels.

\subsection{A positive estimate above a chosen frequency}\label{sec:high-frequencies}

\begin{lemma}\label{prop:high-frequencies}
  Fix $0<A<B$ above the low-frequency cutoff. Let $\phi$ have threshold $q_*>A$ and agree near infinity with a quadratic polynomial of positive leading coefficient. Suppose both weights $H$ and $K$ are nonnegative everywhere and strictly positive for $\sqrt{\lambda}\ge B$. For instance, one may take \cref{eq:local-test} with $\chi$ supported strictly between $A^2/4$ and $B^2/4$. For any such test we have
  \begin{equation}\label{eq:positive-estimate}
    B_\phi(W,W)\ge c_1 E(B)-C_M h^2 E(A)-O_M(h^{4M}),
    \qquad c_1>0.
  \end{equation}
  For fixed tests, $c_1$ and the coefficient of $h^2 E(A)$ may be chosen uniformly for all sufficiently large $j$.
\end{lemma}

\begin{proof}
  \emph{Bounded frequencies.} First consider a symmetric two-tensor $w$ with frequencies above $A$. As in the proof of \cref{prop:heat-bounds}, we add a squared divergence norm and set
  \begin{equation*}
    \calL(w)=B_\phi(w,w)+\norm{h\delta_0 w}_{1,h}^2.
  \end{equation*}
  On a compact range $A\le Q\le2R$, the leading terms in \cref{eq:quadratic-operator} are nonnegative and the error is bounded by $C h^2\norm{w}^2$. Where both weights are positive, the joint symbol of $\calD$, $\calP_0$, and $h\delta_0$ has a smooth left inverse by injectivity of the divergence symbol on potential tensors. Choose a cutoff equal to one from $B$ through $2R$ and supported where both weights are positive. Composing with the left inverse bounds the norm of the localized tensor by $C$ times the sum of the norms of the three outputs with a slightly larger cutoff, plus $Ch\norm{w}$ from the symbol product. Squaring gives
  \begin{equation*}
    \calL(w)\ge c_1\norm{\mathbf{1}_{Q\ge B}w}_2^2-C h^2\norm{w}_2^2
  \end{equation*}
  on the bounded band.

  \emph{Large frequencies.} To remove the upper frequency restriction, split $\phi$ into its quadratic polynomial at infinity and a compactly supported part. The quadratic form for the latter is bounded in absolute value by $C\norm{w}_{1,h}^2$. Indeed, in each nonzero term of the two-node expression at least one node, say $\mu_i$, belongs to the compact support of $F$, and $\abs{F'[\mu_i,\mu_j]}\le C/(1+\mu_j)$ by smoothness and decay of the divided difference. Write $e_i$ for the normalized eigenfunctions with energies $\mu_i$. The sum of the absolute values of these terms is bounded by
  \begin{equation*}
    C h^n\sum_{\mu_i\le C}
    \norm{(1+P)^{-1/2}P_1 e_i}_2^2.
  \end{equation*}
  In the conjugated energy form the first variation has coefficients bounded by $C(\pointnorm{w}+\pointnorm{h\nabla w})$ on the states and their first scaled derivatives. The coefficients of the second variation are bounded by a constant times the square of this expression. Thus both the squared dual energy norm in the sum and the absolute value $\abs{\inner{e_i}{P_2 e_i}}$ of the one-node entry are bounded by
  \begin{equation*}
    C\int(\pointnorm{w}+\pointnorm{h\nabla w})^2(\abs{e_i}+\pointnorm{h\nabla e_i})^2\,dV_\beta.
  \end{equation*}
  The sum of the second factor over this compact range is $O(h^{-n})$ pointwise. To see this, majorize the spectral cutoff by a smooth nonnegative multiplier and use its kernel and the scaled mixed derivatives of its kernel on the diagonal. This proves the claimed bound.

  Write the polynomial part as $a_2 x^2+a_1 x+a_0$ with $a_2>0$. It gives a scaled differential operator of order four. The homogeneous degree-four part of its symbol is $a_2$ times \cref{eq:quadratic-symbol} evaluated at $\phi(x)=x^2$. Adding the divergence square makes this homogeneous part positive definite. Freezing the coefficients and using Plancherel's identity as in the proof of \cref{prop:heat-bounds}, we obtain
  \begin{equation*}
    \calL(w)\ge c_2\norm{w}_{2,h}^2-C\norm{w}_{1,h}^2.
  \end{equation*}
  Indeed, integration by parts bounds the lower-order terms by $C\norm{w}_{1,h}\norm{w}_{2,h}$. The constants depend only on finitely many fixed metric bounds. Above a sufficiently large fixed $R$ this gives a lower bound of $c_2\norm{w}_{2,h}^2/2$.

  \emph{Combining the estimates.} Choose smooth real functions $f,g_1$ of $Q$ satisfying $f^2+g_1^2=1$, with $f=1$ below $R$ and $f=0$ above $2R$, and conversely for $g_1$. For the operator $L$ representing $\calL$,
  \begin{equation*}
    fLf+g_1 Lg_1-L=\tfrac{1}{2}\bigl([f,[L,f]]+[g_1,[L,g_1]]\bigr)
    =O(h^2)_{2\to2}.
  \end{equation*}
  Indeed, with a compact cutoff on the input or output, $L$ admits a full compact symbol expansion by \cref{sec:plane-waves}. Since $f$ is scalar, the first commutator has zero principal symbol and the next gains another order. For $g_1$ we may replace it by $g_1-1$ inside the commutators. This proves the combined lower bound for all $w$ above $A$.

  \emph{Removal of the divergence term.} Finally, take $w=\zeta(Q)W$ for a smooth cutoff $\zeta$ that vanishes near and below $A$ and equals one from some frequency strictly below $q_*$ onwards. The omitted terms of $B_\phi$ are rapid by \cref{prop:variance}. We claim that
  \begin{equation*}
    \norm{h\delta_0\zeta(Q)W}_{1,h}
    \le C_M h E(A)^{1/2}+O_M(h^{5M}).
  \end{equation*}
  In \cref{eq:metric-decomposition} we have $\delta_0u=0$, since $\delta_0\gamma=\delta_0\beta=0$. We commute $h\delta_0$ through $\zeta$, using the corresponding cutoff on one-forms at the output. The difference is localized to compact frequencies and has norm $O(h)$ into each fixed scaled Sobolev space, since the constant parts cancel and the principal symbols commute. By \cref{eq:gaussian-terms} the expansions where the cutoff is constant agree with those of the constant operator. Thus, modulo rapid errors, the difference is supported in an arbitrarily small fixed buffer of the transition. Only the tail above $A$ contributes to the bound, since $u_<$ is separated by a fixed frequency gap and its contribution remains negligible after division by $\tau$. The claimed estimate follows, and squaring it gives \cref{eq:positive-estimate}.
\end{proof}

\subsection{Two estimates above the labels}\label{sec:above-labels}

Choose $b_*$ strictly above the labels and below every prescribed cubic threshold, with $b_*<1.02$. We claim that
\begin{equation}\label{eq:tail-above-labels}
  E(b_*)\le h^{M-C},\qquad E(p_0)=O(1)
\end{equation}
for any required fixed small $p_0>0$, with a constant $C$ independent of $M$.

\begin{proof}[Proof of the estimates~\labelcref{eq:tail-above-labels}]
  We compare the tests~\labelcref{eq:local-test} of \cref{prop:high-frequencies} on the two metrics and divide by $\tau^2$. The quadratic term on $X$ is bounded by the compact frequency estimate of \cref{sec:plane-waves} and is rapid if $A$ is above all labels. By \cref{eq:taylor-error}, the bound for three or more active factors, and \cref{eq:positive-estimate}, we obtain
  \begin{equation*}
    E(B)\le C_M h^2 E(A)+C_M h^{M-C}+C(\phi),
  \end{equation*}
  where the last term is absent if $A$ is above all labels. For $B=p_0$ one fixed transition suffices, since \cref{eq:tail-norm} gives $E(A)\le C_M$ and $h^2 C_M\le h$ for sufficiently small $h$ at each $M$.

  Above the labels we iterate over $M$ adjacent subintervals of a fixed gap ending at $b_*$. The contribution from the initial value contains the factor $h^{2M}$, and the remaining terms are bounded by $C_M h^{M-C}$. Increasing $C$ by one absorbs the combined constant at each $M$ and proves the first estimate in \cref{eq:tail-above-labels}.
\end{proof}

Both estimates hold with slightly decreased endpoints. By \cref{eq:smooth-norms}, terms with any frequency above $b_*$ are now negligible to every fixed order in $h$ in the unscaled quadratic and cubic coefficients. When a comparison is further divided by $\tau$, we must retain the quadratic tail. The following lemma improves the bound for this tail.

\begin{lemma}\label{prop:tail-bound}
  Fix $b_*<s_0<s$. Suppose that for each subinterval $\interval{A}{B}$ of $\interval{s_0}{s}$ with $A<B$ we can choose a fixed test as in \cref{prop:high-frequencies} for which the normalized cubic coefficients satisfy
  \begin{equation*}
    h^{n/2}\left(
      \abs[\big]{\calT_\phi^{[3]}(W,W,W)}
    +\abs[\big]{\calT_\phi^{[3]}(V_h g,V_h g,V_h g)}\right)
    =O(1)
  \end{equation*}
  on the respective backgrounds. Then $E(s)=O(\tau h^{-n/2})$. Only a finite subdivision, chosen in advance, is needed.
\end{lemma}

\begin{proof}
  We again divide by $\tau^2$. The quadratic term on $X$ is rapid. By \cref{eq:taylor-error,eq:tail-above-labels}, a term with two active factors and at least one $u_<$ is bounded by $C_M h^{M/4-C}\tau$, increasing the fixed $C$ if necessary. The same bound holds for terms with three active factors and at least one $u_<$, terms with at least four active factors, and the Taylor error. For large $M$ these are all negligible compared with $\tau h^{-n/2}$. The pure cubic contributes at most $O(\tau h^{-n/2})$ by hypothesis. Thus \cref{eq:positive-estimate} gives
  \begin{equation*}
    E(B)\le C(\phi) h^2 E(A)+C(\phi) \tau h^{-n/2}.
  \end{equation*}
  After $m$ successive intervals the initial term is $O(h^{2m}E(s_0))$, and the sum of all the other terms is $O(\tau h^{-n/2})$. By \cref{eq:tail-above-labels} it suffices to take $2m>C$, where $C$ is the loss in that estimate. These tests are fixed, so their constants are uniform for all large $j$.
\end{proof}

\subsection{Reduction to one scalar function}\label{sec:scalar-field}

We now separate the part of the tensor arising from a change of coordinates. Of the two remaining components, the transverse trace-free part contributes a nonnegative term for positive quadratic weights. The transverse trace will determine a single scalar function for all the measurements.

\begin{stepproof}[Proof of \cref{prop:comparison}, construction of the scalar function]
  Choose $b_*<b_1<b_2<1.02$ strictly below all the prescribed local cubic thresholds. Fix $p_0>0$ much smaller than the lowest label. We choose it small enough that, in each of these cubics, one frequency below $2p_0$ and two at most $b_2$ give a rapid error. Indeed, the shifts then lie within $2p_0$ of two points at distance at most $b_2$, and \cref{prop:variance} applies.

  Put $\wt{W}=\eta(Q_\beta)W$ for a smooth cutoff supported in $\interval{p_0/3}{b_1}$ and equal to one on $\interval{p_0/2}{b_*}$. Its norm is bounded by \cref{eq:tail-above-labels}. In local quadratic tests with threshold above $p_0/2$, we may replace $W$ by $\wt{W}$ up to errors of every fixed order in $h$ by \cref{eq:smooth-norms,eq:tail-above-labels} and \cref{prop:variance}. This substitution is valid for quadratic comparisons after division by $\tau^2$. We retain the original tensor in a quadratic tail that must later be divided by another factor $\tau$.

  \emph{The transverse trace-free component.} We first prove $\norm{\calD\wt{W}}_2=O(h)$. In \cref{eq:abel-inversion} prescribe a fixed smooth nonnegative, nonzero $K$ with compact support in $\ointerval{0}{(p_0/3)^2}$. Then $H(q^2)$ has a positive minimum on $\interval{p_0/3}{b_1}$, which includes $\supp\eta$.

  For this preliminary test the threshold $q_*$ lies below $p_0/3$. We therefore use a separate compact frequency cutoff on $W$, equal to one from some positive frequency below $q_*$ through $b_1$. We preserve the prescribed weight $K$ on a buffer of the squared frequencies of this larger band, as in \cref{sec:weights}. The two exact quadratic forms agree to every fixed order by \cref{eq:taylor-error} and the Taylor bounds. On $X$ the leading terms in \cref{eq:quadratic-operator} vanish since the input is conformal and the support of $K$ misses the labels. On $Y$ both terms are nonnegative on the retained range with a buffer. The lower bound for $H$ thus gives an $O(h)$ bound for the trace-free norm on $\interval{p_0/3}{b_1}$. Commuting the scalar cutoff $\eta(Q_\beta)$ through $\calD$ gives an error of order $h$ by the product formula.

  \emph{Decomposition of the tensor.} We next write
  \begin{equation}\label{eq:scalar-decomposition}
    \wt{W}=R+h\calL_Z\beta,\qquad
    f=\Pi\calP_0 R/d,\qquad R=f\beta+O_{L^2}(h).
  \end{equation}
  Here $\Pi$ is the scalar spectral projection to $\interval{p_0/4}{b_2}$ for $Q_\beta$. The vector field $Z$, the tensor $R$, and the function $f$ are bounded in $L^2$. Both $Z$ and $R$ have frequencies in the interior of this interval up to errors smaller than any prescribed fixed power of $h$, so $\Pi$ changes the result only by such an error.

  To construct the decomposition, first work at the level of principal symbols. Subtract the conformal part with coefficient $p/d$ and the transverse trace-free part $T$ of \cref{sec:tensor-components}. The remaining tensor is potential, so we can solve for the vector in the symbol of $h\calL_Z\beta$. Quantize the resulting three maps with slightly enlarged cutoffs. Adding the three parts back gives the identity to leading order, with an error operator of norm $O(h)$. Apply the same construction to the error and repeat, using buffers inside the indicated interval. The composition formula gives any fixed accuracy, also in fixed smooth norms by taking more terms.

  All maps preserve reality since reversing the momentum conjugates each symbol. The sum of the trace-free parts is $O(h)$ by the initial bound and the successive error bounds. Take $Z$ to be the sum of the vector outputs and set $R=\wt{W}-h\calL_Z\beta$. Applying $\calP_0/d$ to a conformal tensor returns its scalar factor to every fixed order on the buffered band, by parallel transport and the fact that the cutoff is identically one there. Thus the definition of $f$ in \cref{eq:scalar-decomposition} has the claimed accuracy.

  \emph{The common quadratic identity.} For compactly supported tests from \cref{eq:abel-inversion} with threshold above $p_0/2$, write
  \begin{equation*}
    \calQ_\beta(v)=\frac{d^2}{2}\inner{v}{K(P_\beta)v}
    +h^2\inner{v}{\Op_h^\beta(L_\beta)v}.
  \end{equation*}
  Then
  \begin{equation}\label{eq:common-quadratic}
    \calQ_\beta(f)+\frac{1}{4}
    \inner{\calD R}{H(P_\beta)\calD R}
    =\calQ_g(V_h)+O(h^3).
  \end{equation}
  Indeed, the first identity in \cref{eq:gauge-identities} removes the coordinate term in \cref{eq:scalar-decomposition} from the exact quadratic form up to a rapid error. In \cref{eq:quadratic-operator}, the scalar term is exact to the requested order by the definition of $f$. In the $h^2$ remainder we may replace $R$ by $f\beta$ with an error of $O(h^3)$. On this input the remainder gives the curvature term by \cref{eq:conformal-quadratic}, since $\calD(f\beta)=0$. On $X$ we use \cref{eq:conformal-quadratic} directly. By \cref{sec:traces,sec:measurements} the errors are bounded by the stated powers of $h$ times finitely many test seminorms. The spectral and coordinate cutoffs in \cref{eq:scalar-decomposition} are the same for all these tests.

  Since $\calD R=O(h)$, \cref{eq:common-quadratic} gives $\inner{f}{K(P_\beta)f}=\inner{V_h}{K(P_g)V_h}+O(h^2)$ for each fixed weight $K$ that is prescribed as in \cref{sec:weights} and vanishes on $\interval{0}{A^2}$ for some $A>p_0/2$. In particular, $f$ has norm $O(h)$ in any compact gap between or outside the labels in the frequency range $p_0/2<q\le b_2$. To see this, take a nonnegative $K$ equal to one on the squared frequencies in the gap and supported away from the squared frequencies of the labels. For the curvature comparison we will also use the sign of the trace-free term in \cref{eq:common-quadratic}.
\end{stepproof}

\subsection{Norms, localization, and the curvature inequality}\label{sec:norms-curvature}

\begin{stepproof}[Proof of \cref{item:comparison-norms,item:comparison-curvature} of \cref{prop:comparison}]
  Choose fixed smooth cutoffs $\psi_i$ with disjoint supports in arbitrarily small buffers of $I_i$, equal to one near $I_i$, and set
  \begin{equation*}
    w_i=c_i^{-1}\psi_i(Q_\beta)f.
  \end{equation*}
  Applying \cref{eq:common-quadratic} with the squared cutoffs gives the norm equality in \cref{eq:norms-localization}, since $h^2/c_i^2\to0$. For localization take $K(p^2)=\psi_i(p)^2 F_0(p)$, where $F_0$ is smooth, zero on $I_i$, and strictly positive off it. On the compact subset of $\supp\psi_i$ at distance at least $\varepsilon$ from $I_i$, the function $F_0$ has a positive lower bound. Thus one such test works for all $\varepsilon>0$.

  To prove \cref{eq:curvature-inequality}, take $K$ of mass one as in \cref{prop:curvature-correction}, supported immediately below the squared frequencies of the given high label $i$ and above those of all lower labels. Keep its support within $O(\delta)$ of one. In \cref{eq:common-quadratic} the $K$ and $H$ terms on $Y$ are nonnegative on a buffer of the retained frequencies, and the $K$ term on $X$ vanishes. Retaining the two curvature terms and dividing by $h^2$, we use the $O(h)$ bound for the norm of $f$ at frequencies outside the buffered labels in the relevant range. Products of operators on disjoint buffered bands are rapid by \cref{sec:plane-waves}. On bands below the test the whole symbol vanishes by \cref{prop:variance}. We obtain
  \begin{equation}\label{eq:curvature-sum}
    \sum_{j\ge i} c_j^2
    \left(\inner{w_j}{\Op_h^\beta(L_\beta) w_j}
    -\inner{v_{j,h}}{\Op_h^g(L_g)v_{j,h}}\right)
    \le O(h).
  \end{equation}
  Each symbol is understood on its own band. Divide \cref{eq:curvature-sum} by $c_i^2$. All terms with $j>i$ tend to zero since $s_j>s_i$, and $h/c_i^2\to0$. This explains why the logarithmic ordering of the amplitudes in \cref{eq:trial-metrics} suffices.

  On the selected band we apply \cref{eq:curvature-symbol}. For a real smooth symbol a pointwise upper bound on a buffer suffices after passage to the limit in $h$. Indeed, add an arbitrary positive number to this bound, take the square root of the difference from the symbol, and apply the composition formula to obtain the operator bound up to $o(1)$. Applying this argument with either sign, keeping the band and all cutoffs fixed while $h\to0$, gives the asserted uniformity of the $O(\delta)$ error. Division by $2ad/3=(n-2)(n-1)/3>0$ proves \cref{eq:curvature-inequality}.
\end{stepproof}

\subsection{The local cubic inequality}\label{sec:cubic-inequality}

\begin{stepproof}[Proof of \cref{item:comparison-cubic} of \cref{prop:comparison}]
  Take a test~\labelcref{eq:local-test} as in \cref{item:comparison-cubic}. For fixed $s$ strictly between $b_*$ and its threshold $q_*$ we claim that
  \begin{equation}\label{eq:cubic-tail}
    E(s)=O(\tau h^{-n/2}).
  \end{equation}
  We apply \cref{prop:tail-bound} using tests of the form~\labelcref{eq:local-test} in a fixed interval below $s$ and above $b_*$. In the pure cubic term we first discard the tail above $b_*$ by \cref{eq:smooth-norms,eq:tail-above-labels}. If one frequency is sufficiently small and the other two are at most $b_*$, the shifts lie in a disk of radius at most $b_*/2$ plus an arbitrarily small error. The strict frequency margins therefore give a rapid error for this part. On the remaining compact range, \cref{eq:cubic-kernel,eq:tail-above-labels} give a uniform bound for the normalized cubic, also for tensor inputs. This proves \cref{eq:cubic-tail}.

  For the prescribed test, \cref{eq:positive-estimate} with $A=s$ gives the lower bound $-C h^2 E(s)-O_M(h^{4M})$ for $B_\phi(W,W)$. After multiplication by $h^{n/2}/\tau$, the negative error is $O(h^2)$ by \cref{eq:cubic-tail}. The quadratic term on $X$ is rapid. We normalize the cubic as $-h^{n/2}\calT_\phi^{[3]}$, also for tensor inputs, in accordance with \cref{eq:cubic-form}. With this sign the normalized cubic on $Y$ equals the normalized cubic on $X$ plus the normalized quadratic term on $Y$, up to negligible errors. Thus the cubic on $Y$ is bounded below by the one on $X$ up to $O(h^2)$.

  In the cubic on $Y$ we restrict to $\wt{W}$ as in \cref{eq:scalar-decomposition}. The second identity in \cref{eq:gauge-identities} removes the coordinate term since the unchanged input is below the quadratic threshold. We replace $R$ by $f\beta$ with an error of $O(h)$ by \cref{eq:cubic-kernel,eq:scalar-decomposition}. The gap estimate after \cref{eq:common-quadratic} and the exclusion of low frequencies allow us to replace $f$ by $\sum_i c_i w_i$ with an error of the same order.

  We expand the two sums and divide by $\ell^{-s_J}$. The $O(h)$ error tends to zero after this division. With sufficiently small buffers, the contributions of all other triples of exponent at most $s_J$ are rapid by the assumed strict inequalities for $\calU$. Those of larger exponent tend to zero by the boundedness of the forms and the additional logarithmic factors. Dividing by the common number of orderings of $J$ gives \cref{eq:cubic-inequality}.
\end{stepproof}

It remains to prove the propagation identity~\labelcref{eq:propagation} for the same functions $w_i$ and to make the final choice of the sequence $h_{M_j}$. We do this in \cref{sec:waves}.

\section{Short waves and the segment measurement}\label{sec:waves}

We complete the proof of \cref{prop:comparison} by deriving the propagation identity in \cref{item:comparison-propagation} for the functions $w_i$ constructed in \cref{sec:norms-curvature}. The argument rests on the geometry of short closed paths. A sufficiently short geodesic of positive length cannot return to its starting point. With two changes of direction, however, the wave can traverse a segment and return along the same segment. We will identify the contribution of this path to the quadratic Taylor coefficient of a wave trace.

Let $D>0$ be the prescribed propagation time in \cref{eq:propagation} and set $L=2D$. We take $D$ sufficiently short for both limiting metrics. For a smooth function $\omega$ compactly supported in $.49<r<.51$, consider the spectral test
\begin{equation}\label{eq:wave-test}
  \calS_{L,h}(P)=\Tr F_h(P),\qquad
  F_h(\mu)=\pi h^{(n+3)/2}\,
  \frac{\omega(\sqrt{\mu})}{\sqrt{\mu}}\, e^{-iL\sqrt{\mu}/h}.
\end{equation}
We set $F_h=0$ near zero. Since $P=h^2\Delta$, the exponential gives the half-wave $U_L$. Each fixed seminorm of $F_h$ grows at most polynomially in $h^{-1}$, so we may expand through Taylor degree 15. We first restrict the momenta in this expansion, then show that the background value and the terms with at most one active factor are rapid. Together with the Taylor estimates of \cref{sec:taylor}, these exclusions leave only the quadratic term with two active factors. We compute it in \cref{sec:quadratic-kernel,sec:half-wave}.

\subsection{Compact internal momenta}\label{sec:internal-momenta}

In a cyclic product with $k$ insertions, let $\mu_j$ be the energy on the $j$th leg. These energies are the nodes of the divided difference. The scalar weight is $F_h'[\mu_1,\dots,\mu_k]/k$ by \cref{eq:cyclic-heat-trace} and the divided difference formula of \cref{sec:computing-cubic}. By the node formula, including derivatives at coincidences, this weight vanishes unless at least one node lies in the support of the test. The formula holds first for spectral truncations and then by passage to the limit in \cref{eq:cyclic-heat-trace}. Indeed, before Fourier inversion the longest heat factor absorbs the losses in the trace and Sobolev estimates. Taking more Sobolev orders also controls the truncation errors for fixed $h$.

\emph{Restriction of the internal frequencies.} For the coefficients used below, we can insert the same smooth compact cutoff $\Xi(P)$ on every internal leg, with a rapid error. We choose it equal to one for radii at most 5 and zero for radii greater than 6. Here the radius at a node of energy $\mu$ is $\sqrt{\mu}$.

To justify this restriction, first consider a differential insertion in which all momentum changes have bounded radii. For input momenta in a compact ball, the output radius is at most the initial radius plus the sum of the radii of the changes, up to any fixed buffer and a rapid error. Indeed, in the plane wave representations of \cref{sec:plane-waves}, scaled derivatives multiply by momenta or differentiate amplitudes, and products add momenta. An output multiplier equal to one on a buffer of the resulting range acts there as the identity to all orders. Subtracting it from the identity gives the estimate on the unbounded complement. By retaining sufficiently many kernel derivatives we obtain rapid bounds from any fixed negative to any fixed positive Sobolev order.

Partition the radii through 6 into sufficiently short overlapping intervals, with a further unbounded tail. Start at a node in the energy support, with radius at most one. Every other node can be reached along the cycle while avoiding one designated insertion, which may contain the one unrestricted change. In terms with at most one active factor, all remaining changes are small. For the pure quadratic term it suffices that one change have radius at most $b_2<1.02$, with a small buffer. This covers the bands in \cref{sec:scalar-field} and also allows one low frequency paired with an unrestricted change. If both changes occur at a single insertion, we avoid that insertion.

We choose the low-frequency support and the sum of the interval widths and buffers along each path sufficiently small. A tuple reaching beyond radius 5 must then have a forbidden transition with compact input, using transposes if necessary.

We can apply this argument inside the trace by inserting the restrictions in the heat expression before Fourier inversion. At the forbidden transition the localized differential insertion has rapidly decreasing norm between the required Sobolev spaces. The other factors, even an unrestricted insertion, have at most fixed polynomial losses as in \cref{eq:cyclic-heat-trace}. Tuples with no node meeting the support of the test vanish after inversion. This proves the claimed restriction without requiring absolute summability of the oscillatory divided differences over unbounded energies.

\emph{Restriction of the propagation times.} On this compact range we apply Fourier inversion in energy, writing the dual time as $t/h$ and changing the energy variable to $r^2$. This gives
\begin{equation*}
  F_h(\mu)=h^{(n+1)/2}\int_{\R}\int_0^\infty
  e^{i(t(r^2-\mu)-rL)/h}\omega(r)\,dr\,dt.
\end{equation*}
Choose a smooth function $\eta\ge0$ equal to one near $L$ and supported in a small compact interval of positive lengths. We may insert $\eta(2rt)$ under the integral with a rapid error in any fixed number of energy derivatives. Indeed, on the omitted part with $r\in\supp\omega$ we have $\abs{2rt-L}\ge c(1+\abs{t})$, so integration by parts in $r$ gives arbitrary powers of $h$ and integrable decay in $t$. By the simplex formula these estimates also bound the divided differences and absorb the fixed polynomial losses from the ranks and insertions. The cyclic products therefore have legs
\begin{equation*}
  \Xi(P)e^{-it_j P/h},\qquad t_j=s_jt,
\end{equation*}
with scalar factor $h^{(n+1)/2}(-it/h)^k\eta(2rt)e^{i(tr^2-rL)/h}\omega(r)/k$ before integration in $t$, $r$, and the simplex variables. For the background value we use a single propagator with compact momentum support.

\subsection{Stationary paths and vanishing propagation times}\label{sec:short-segments}

We first obtain uniform estimates for the propagator under \cref{eq:metric-bounds}. In fixed coordinate patches with room for short rays, the propagator with compact momentum support has phase
\begin{equation*}
  \varphi(s,x,\xi)-y\cdot\xi,\qquad
  \partial_s\varphi+\pointnorm{\partial_x\varphi}_\beta^2=0,\qquad
  \varphi(0,x,\xi)=x\cdot\xi
\end{equation*}
with prefactor $(2\pi h)^{-n}$ and amplitudes compactly supported in momentum. For the local construction see Zworski~\cite[Theorem~10.4 and Lemma~10.5]{Z-2012}. The upper bound on the time depends on the momentum radius, a finite atlas, and low-order bounds on the metric. We cut off the principal Hamiltonian beyond the relevant rays, which lie in a fixed compact set by conservation of energy.

Derivatives of the flow of order $j\ge1$ are bounded by $C_{M,j}h^{-\rho(j-1)}$. At first order this follows from the low-order bounds. At higher order, an $l$th derivative of the vector field is $O_M(h^{-\rho(l-1)})$ and the product of $l$ flow derivatives of total order $j$ is $O_M(h^{-\rho(j-l)})$ in the induction. The bound follows from the differentiated equation and Gronwall's inequality. By uniform invertibility the inverse initial-position map satisfies the same bounds. The endpoint formulas for the action give a bound of $C_{M,j}h^{-\rho(j-2)}$ for phase derivatives of order $j\ge2$.

The amplitude at order $l$ with $j$ derivatives is bounded by $C_{M,l,j}h^{-\rho(2l+j)}$. Indeed, the leading transport equation uses at most second derivatives of the phase and first derivatives of the metric, and each higher source differentiates the preceding amplitude at most twice. Integration along the flow gives the bounds successively from the compact initial symbol obtained in \cref{sec:plane-waves}. These estimates include the time endpoints. Outside the propagated support the phase is nonstationary. Since $1-2\rho>0$, truncation at sufficiently high order makes the residual in the equation smaller than any prescribed power of $h$. Duhamel's formula and unitarity give a loss of $h^{-1}$. Applying powers of $1+P$, the evolution equation, and Sobolev embedding gives the error estimates for any fixed number of derivatives of the exact kernel.

\smallskip
\emph{Stationarity at the vertices.} We call a vertex \emph{constrained} if all its inputs are restricted in frequency. At such a vertex we use plane waves and impose stationarity in its position. For an unrestricted input we fix its vertex and use the polynomial derivative bounds of \cref{sec:perturbation}. The $t_j$ are independent nonnegative variables with sum in a compact positive interval. Both in the interior and on the faces of the region $t_j\ge0$, stationarity in momentum describes the geodesic legs. A leg of zero duration has equal endpoints and still carries a momentum. Stationarity in each positive time gives energy $r^2$ and hence length $2rt_j$. At a constrained vertex, the momentum jump is prescribed by the total plane wave momentum change there. For consecutive legs of zero duration the jumps add at a common point.

To classify the possible stationary paths, let all but one or two of the momentum changes tend to zero. We call the remaining changes exceptional.
\begin{enumerate}
  \item With at most one exceptional change, stationarity is impossible. In the limit, the legs join at the other vertices to form a geodesic of positive length returning to its base point inside the normal radius. This argument also applies to the background value.
  \item With two exceptional changes the only possible limit is a segment traversed in both directions. The momentum jump at each turn has length $2r$. In the pure quadratic term this excludes a compact frequency band disjoint from $2\supp\omega$ in either input. In particular, a sufficiently low frequency in one input gives a rapid error even when the other input is unrestricted.
\end{enumerate}

By compactness these strict exclusions persist for sufficiently small changes at fixed Taylor degree, including on faces with collapsed legs. At each excluded point some derivative in momentum, constrained position, or a positive time is bounded away from zero. We use this derivative on a neighborhood, keeping the time positive in the last case. A finite cover and integration by parts give rapid errors, since the preceding estimates bound the losses from coefficient and phase derivatives by $O_M(h^{-2\rho})$ per integration. We need no integration by parts through a time endpoint or in an unrestricted position.

In the pure quadratic term, the contribution of a single second-order insertion is rapid, since both changes occur at one vertex and a stationary path would require a short geodesic loop. It remains to evaluate the term with two first-order insertions. Even with both positions fixed, stationarity in momentum and positive times forces a retraced segment with both times positive and the positions separated, since $2rt$ is near $L>0$.

\subsection{The quadratic kernel}\label{sec:quadratic-kernel}

For the remaining terms, estimates of fixed order on smoothly converging backgrounds suffice. Write $d_0=d_\beta(x,y)$ and $j(x,y)=\Theta_y(\exp_y^{-1}x)^{-1/2}$. For positive $s$ bounded away from zero, the leading term of the Schrödinger kernel with respect to Riemannian volume, where $\Xi$ is one on the ray, is
\begin{equation*}
  (4\pi i h s)^{-n/2} j(x,y)e^{i d_0^2/(4sh)}.
\end{equation*}
Indeed, stationarity in momentum selects the unique segment and gives the displayed action. After factoring out $s^{-n/2}$, the polar expression for the Laplacian in the transport equation shows that the derivative of the leading amplitude along the ray is $-(\partial_s\log\Theta_y)/2$ times the amplitude. Its normalization as $s\to0$ with initial velocity fixed is the flat Gaussian constant, since the momentum Hessian divided by $s$ tends to $-2\beta^{-1}$. The initial cutoff is evaluated at the momentum corresponding to this velocity. On compact sets about these rays, after factoring out the phase, we obtain remainder estimates of any prescribed fixed order in smooth norms.

For the two first-order insertions we change variables from $t,s_1$ to $t_1=s_1t$ and $t_2=(1-s_1)t$. The measure $t^2\,dt\,ds_1$ becomes $t\,dt_1\,dt_2$. Apart from $-rL$, the phase is
\begin{equation*}
  \sum_{j=1}^2\left(t_j r^2+\frac{d_0^2}{4t_j}\right).
\end{equation*}
Each stationary time is $d_0/(2r)$, giving phase $r d_0$ and second derivative $4r^3/d_0$. Each time integration therefore contributes $(2\pi i h d_0/(4r^3))^{1/2}$. We transfer derivatives from the tensor inputs by integration by parts in their positions. To leading order we evaluate each vertex on the plane momenta of the two legs, since derivatives on smooth amplitudes or on a previous phase gradient contribute an extra factor $h$.

At either endpoint the momenta satisfy $\xi+\theta=-\xi$ and $\pointnorm{\xi}=r$. The first variation computed in the proof of \cref{prop:quadratic-form} gives
\begin{equation*}
  -W(\xi+\theta,\xi)-\pointnorm{\theta}^2\trace W/4
  =-r^2\trace_{\xi^\perp}W.
\end{equation*}
The kernel therefore pairs the two transverse traces. At the stationary times the remaining factor $t$ is $d_0/r$. Multiplying the two time factors gives $2\pi i h d_0/(4r^3)$. Combining these factors with the cyclic factor $-1/(2h^2)$, the two Schrödinger kernels, the vertex factor $r^4$, and the Fourier normalization $h^{(n+1)/2}$ gives the scalar kernel
\begin{equation}\label{eq:segment-kernel}
  \begin{split}
    &h^{-(n+1)/2}\int e^{ir(2d_0-L)/h}
    c_n d_0^{2-n}r^n j(x,y)^2\eta(2d_0)\omega(r)\,dr,\\
    &\qquad c_n=-\frac{\pi i}{4} 2^n(4\pi i)^{-n}.
  \end{split}
\end{equation}
The remainder consists of terms with an extra factor $h$ and smooth compactly supported amplitudes bounded in any fixed number of derivatives, together with kernel errors of arbitrarily high order.

\subsection{Comparison with the half-wave and the operator norm bound}\label{sec:half-wave}

We compare \cref{eq:segment-kernel} with the kernel of $U_D\zeta(Q)$ for a smooth cutoff $\zeta$ with compact support in positive frequencies near one. Its leading term is
\begin{equation}\label{eq:half-wave-kernel}
  \begin{split}
    &h^{-(n+1)/2}\int e^{ip(d_0-D)/h}
    c'_n p^{(n-1)/2}d_0^{-(n-1)/2}j(x,y)\zeta(p)\,dp,\\
    &\qquad c'_n=(2\pi)^{-(n+1)/2}e^{-i\pi(n-1)/4}.
  \end{split}
\end{equation}
To check the normalization, let $\Xi$ be one on a buffer of the required energies. By Fourier inversion,
\begin{equation*}
  U_D\zeta(Q)=\frac{1}{2\pi h}\int
  e^{i(s\mu-D\sqrt{\mu})/h}\zeta(\sqrt{\mu})\,\Xi(P)e^{-isP/h}
  \,ds\,d\mu.
\end{equation*}
Nonstationarity in $\mu$ restricts $s$ to a neighborhood of $D/(2\sqrt{\mu})$ up to integrable rapid tails. Using the Schrödinger kernel of \cref{sec:quadratic-kernel}, we apply stationary phase in $s$ at $s=d_0/(2\sqrt{\mu})$ with second derivative $4\mu^{3/2}/d_0$. Changing to $\mu=p^2$ gives \cref{eq:half-wave-kernel}. Only a small neighborhood of $d_0=D$ contributes. In particular, at fixed nonzero short time the kernel is rapid away from that distance, as used in \cref{sec:marking,sec:curvature}.

\emph{The operator norm.} An operator of the form~\labelcref{eq:half-wave-kernel} with arbitrary smooth compactly supported amplitude in $x,y,p$, with $p>0$ and $d_0$ near $D$, has bounded $L^2$ operator norm at fixed $D$. Indeed, in the composition of its adjoint with the operator the phase is
\begin{equation*}
  -p(d(y,x)-D)+p'(d(y,x')-D).
\end{equation*}
Stationarity in $p,p',y$ requires $d(y,x)=d(y,x')=D$ and equal scaled gradients at $y$, hence $x=x'$. Away from the diagonal the result is rapid. Near the diagonal we use $y=\exp_x(s\theta)$. The stationary equations in $s,p$ give $s=D$ and $p=p'\partial_s d(y,x')$, with absolute Hessian determinant one and signature zero. Stationary phase gives a factor $2\pi h$ and remaining phase $p'(d(\exp_x(D\theta),x')-D)$.

In local coordinates, write this phase as a linear form in $x-x'$ with momentum given by the mean derivative. At the diagonal the momentum is $p'\theta^\flat$, a regular change of variables. This gives a kernel with prefactor $h^{-n}$ and compact symbol, hence a bounded operator norm as in \cref{sec:plane-waves}, also for bundle factors. Thus an extra factor $h$ in the amplitude gives an error $O(h)$ in norm. Two amplitudes that agree at $d_0=D$ give operators differing by $O(h)$ as well, since we can integrate the factor $d_0-D$ by parts in $p$. This proves the required boundedness of \cref{eq:segment-kernel} with $D=L/2$.

\emph{Composition at the endpoints.} Composing these kernels on either side with an operator having compact symbol evaluates the symbol at the endpoint covector up to $O(h)$ in norm. To see this, insert the scaled displacement kernel of the symbol. Taylor expansion of the distance phase leaves the endpoint linear term with remainder $O(h)$ times polynomial displacement weights, which are absorbed by the rapid kernel decay. After factoring out the main phase, Taylor expansion of the differentiated phase differences gives the same smooth bounds for derivatives of the amplitude error. The input covector is the negative derivative of the phase in the input position. Hence the transverse traces in \cref{eq:segment-kernel} can be replaced to leading order by $\calP_0$ applied to the two tensors.

\subsection{Recovering the segment measurement}\label{sec:recovering-segment}

\begin{proof}[Conclusion of the proof of \cref{prop:comparison}]
  \emph{Propagation (\cref{item:comparison-propagation}).} For the label $I_i$ in \cref{eq:propagation}, choose $\zeta$ equal to one near $I_i$ and supported in a slightly larger region disjoint from the other labels, on which $\psi_i=1$. Set
  \begin{equation*}
    \omega(r)=\frac{2^{(n+1)/2}c'_n}{d^2 c_n}
    D^{(n-3)/2}r^{-(n+1)/2}\zeta(2r).
  \end{equation*}
  With $p=2r$ in \cref{eq:segment-kernel}, after normalizing each transverse trace by $d=n-1$, the scalar coefficient at $d_0=D$ equals that in \cref{eq:half-wave-kernel} times one additional factor $j(x,y)$. By \cref{eq:segment-symbols} and the symmetry in \cref{eq:jacobi-weight}, this factor is precisely $a_D$ at the initial direction of the segment.

  We compare \cref{eq:wave-test} on $g_h$ and $\gamma$ and divide by $\tau^2c_i^2$. The background values and all terms with at most one active factor are rapid by \cref{sec:short-segments}. Terms with three or more active factors, terms with two such factors and an extra $u_<$, and the Taylor remainder are negligible by the estimates following \cref{eq:taylor-error}.

  In the pure quadratic term we restrict to $\wt{W}$ by \cref{eq:smooth-norms,eq:tail-above-labels} and the exclusion of low frequencies. The first identity in \cref{eq:gauge-identities} removes the coordinate term in \cref{eq:scalar-decomposition}, since the first variation of the wave test is rapid. By \cref{sec:half-wave} we may replace the two normalized transverse traces on $R$ by $\calP_0 R/d$. This gives $f$ by \cref{eq:scalar-decomposition}, up to a negligible projection error.

  Since $2\supp\omega$ lies in the region where $\psi_i=1$, we may insert the scalar cutoff $\psi_i(Q)$ on each input. Indeed, by \cref{sec:half-wave} the endpoint covectors in \cref{eq:segment-kernel} have length $2r$, so each cutoff acts as the identity there up to $O(h)$ in norm. The two scalar inputs on $Y$ are now $c_i w_i$. On $X$ they are $c_i v_{i,h}$. Since the inputs are bounded in $L^2$, these replacements give errors $O(h)$, which remain negligible after division by $c_i^2$. Finally, we may drop the extra cutoff $\zeta$ by \cref{eq:norms-localization}. This proves \cref{eq:propagation}.

  \emph{The common sequence.} At each step $j$ of \cref{sec:choosing-exponent}, choose one $h=h_{M_j}$ sufficiently small for all the prescribed measurements and the finitely many auxiliary estimates used to prove them. We can take $h_{M_j}\downarrow0$ and absorb the constants depending on $M_j$ as in that section. The backgrounds $\beta$ then converge smoothly to $b$. The functions $w_i$ of \cref{sec:norms-curvature} give \cref{eq:norms-localization,eq:cubic-inequality,eq:propagation,eq:curvature-inequality} on this same sequence.
\end{proof}

This completes the proof of \cref{prop:main}. To summarize, \cref{sec:proof-heat-bounds} establishes \cref{prop:heat-bounds}. Applying \cref{prop:comparison} as in \crefrange{sec:concentration}{sec:curvature} gives \cref{prop:pointwise-matching}. The proof of \cref{prop:isometry-criterion} is given in \cref{sec:global-isometry}, and \cref{sec:proof-main} combines these results.

\AtNextBibliography{\emergencystretch=1em}
\printbibliography

@incollection {MR2389636,
    AUTHOR = {Gilkey, P.},
     TITLE = {The spectral geometry of operators of {D}irac and {L}aplace
              type},
 BOOKTITLE = {Handbook of global analysis},
     PAGES = {289--326, 1212},
 PUBLISHER = {Elsevier Sci. B. V., Amsterdam},
      YEAR = {2008},
      ISBN = {978-0-444-52833-9},
   MRCLASS = {58J50 (35P05 58J20 58J35 58J37 58J53)},
  MRNUMBER = {2389636},
MRREVIEWER = {Ivan\ G.\ Avramidi},
       DOI = {10.1016/B978-044452833-9.50006-1},
       URL = {https://doi.org/10.1016/B978-044452833-9.50006-1},
}

@article{GS-2003,
      title={Isospectral potentials and conformally equivalent isospectral metrics on spheres, balls and {L}ie groups},
      author={Gordon, Carolyn S. and Schueth, Dorothee},
      journal={J. Geom. Anal.},
      volume={13},
      number={2},
      year={2003},
      pages={301--328},
      doi={10.1007/BF02930699},
      ids={GS03},
}

@article{PK-2017,
      title={A convexity result in the spectral geometry of conformally equivalent metrics on surfaces},
      author={Panine, Mikhail and Kempf, Achim},
      journal={Int. J. Geom. Methods Mod. Phys.},
      volume={14},
      number={11},
      year={2017},
      eid={1750157},
      doi={10.1142/S0219887817501572},
}

@article{BGK-2011,
      title={Growth of heat trace and heat content asymptotic coefficients},
      author={van den Berg, M. and Gilkey, Peter and Kirsten, K.},
      journal={J. Funct. Anal.},
      volume={261},
      number={8},
      year={2011},
      pages={2293--2322},
      doi={10.1016/j.jfa.2011.06.008},
}

@book{Z-2012,
      title={Semiclassical analysis},
      author={Zworski, Maciej},
      series={Graduate Studies in Mathematics},
      volume={138},
      publisher={American Mathematical Society, Providence, RI},
      year={2012},
      isbn={978-0-8218-8320-4},
      doi={10.1090/gsm/138},
}

@misc{OSY-2026,
      title={One can hear the shape of a generic closed surface},
      author={Oksanen, Lauri and Salo, Mikko and Ylinen, Lauri},
      year={2026},
      howpublished={Hexagon preprint, hexagon:2612.06799v1},
      url={https://hexagonmath.org/2612.06799v1},
}

@article{Kac66,
  author = {Kac, M.},
  title = {Can one hear the shape of a drum?},
  journal = {Amer. Math. Monthly},
  volume = {73},
  number = {4, part II},
  year = {1966},
  pages = {1--23},
}

@article{Kuw80,
  author = {Kuwabara, R.},
  title = {On the characterization of flat metrics by the spectrum},
  journal = {Comment. Math. Helv.},
  volume = {55},
  year = {1980},
  pages = {427--444},
  addendum = {Correction: 56 (1981), pp. 196--197},
}

@article{Mil64,
  author = {Milnor, J.},
  title = {Eigenvalues of the {Laplace} operator on certain manifolds},
  journal = {Proc. Natl. Acad. Sci. USA},
  volume = {51},
  year = {1964},
  pages = {542},
}

@article{Sha09,
  author = {Sharafutdinov, V. A.},
  title = {Local audibility of a hyperbolic metric},
  journal = {Siberian Math. J.},
  volume = {50},
  year = {2009},
  pages = {929--944},
}

@article{Tan73,
  author = {Tanno, S.},
  title = {Eigenvalues of the {Laplacian} of {Riemannian} manifolds},
  journal = {Tohoku Math. J. (2)},
  volume = {25},
  year = {1973},
  pages = {391--403},
}

@article{Tan80,
  author = {Tanno, S.},
  title = {A characterization of the canonical spheres by the spectrum},
  journal = {Math. Z.},
  volume = {175},
  year = {1980},
  pages = {267--274},
}

@article{BG90,
  author = {Brooks, R. and Gordon, C.},
  title = {Isospectral families of conformally equivalent {Riemannian} metrics},
  journal = {Bull. Amer. Math. Soc. (N.S.)},
  volume = {23},
  year = {1990},
  pages = {433--436},
}

@article{OPS88,
  author = {Osgood, B. and Phillips, R. and Sarnak, P.},
  title = {Compact isospectral sets of surfaces},
  journal = {J. Funct. Anal.},
  volume = {80},
  year = {1988},
  pages = {212--234},
}

@misc{LWZ26,
  author = {Li, Y. and Wu, Y. and Zhou, J.},
  title = {Shortest closed geodesics on three-dimensional isospectral manifolds},
  year = {2026},
  eprint = {2609.28380},
  archivePrefix = {arXiv},
  primaryClass = {math.DG},
}

@misc{OSY26Lean,
  author = {Oksanen, L. and Salo, M. and Ylinen, L.},
  title = {{Lean} 4 formalization of the generic spectral determination of closed surfaces},
  year = {2026},
  url = {https://github.com/l-oksanen/hear-surface},
}

@article{Zel92,
  author = {Zelditch, S.},
  title = {Isospectrality in the {FIO} category},
  journal = {J. Differential Geom.},
  volume = {35},
  number = {3},
  year = {1992},
  pages = {689--710},
  doi = {10.4310/jdg/1214448263},
}

\end{document}